\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,mathrsfs}
\usepackage[letterpaper,textwidth=5.82in,textheight=8.83in,centering]{geometry}
\usepackage{microtype,needspace}
\usepackage[unicode,colorlinks,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdfauthor={Rui Lv},pdftitle={Sigma-2 Theory Spectra and Uniformly Definable Reals in Models of Determinacy}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\numberwithin{equation}{section}
\newcommand{\K}{\mathscr K}
\newcommand{\ZF}{\mathsf{ZF}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\DC}{\mathsf{DC}}
\newcommand{\AD}{\mathsf{AD}}
\newcommand{\ADR}{\mathsf{AD}_{\mathbb R}}
\newcommand{\R}{\mathbb R}
\newcommand{\Pow}{\mathcal P}
\newcommand{\bS}{\boldsymbol{\Sigma}}
\newcommand{\bD}{\boldsymbol{\Delta}}
\DeclareMathOperator{\Det}{Det}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\crit}{crit}
\DeclareMathOperator{\Ord}{Ord}
\begin{document}
\begingroup\bibliofont\fontencoding{OT1}\selectfont\endgroup
\title[Theory spectra and uniformly definable reals]{$\Sigma_2$ Theory Spectra and Uniformly Definable Reals in Models of Determinacy}
\author{Rui Lv}
\address{College of Science, Xihua University}
\email{lvr@xhu.edu.cn}
\begin{abstract}
By comparing least witness ranks, we prove that any set of
parameter-free $\Sigma_2$ theories of transitive models of $\ZF$
forms a tree under inclusion and that every chain is a countable
well-order.

Working in $\ZFC$, we consider transitive class models
containing all ordinals and definable from set parameters.
Reals can code such models via coherent tables of formula values.
For any effectively axiomatized extension of $\ZF+\DC$ with a
coded model and lightface $\Delta^1_2$ determinacy in all its
models, we show that a real
is lightface $\Delta^1_3$ precisely when one parameter-free
formula defines it in every model, coded or not.

Assume a proper class of supercompact cardinals and certain
canonical model results of the Berkeley Inner Model Theory Group,
including their use in specified transitive targets. For a
particular effective extension of $\ZF+\DC+\ADR$, we construct
two computable lists of pairs of mutually exclusive parameter-free
$\Sigma_2$ sentences. Each pair of binary answer sequences is realized
by a single coded model. We prove that the first list induces a partial
map from coded theories onto Cantor space with no Borel right
inverse. In each fiber the order types of nonempty chains are
exactly the nonzero countable ordinals. We realize each type
in every fiber by a perfect family of strictly increasing
chains, with points on distinct chains incomparable. Through each
coded theory we construct a perfect antichain of coded theories
in any prescribed neighborhood.
\end{abstract}

\maketitle
\section{Introduction}

If the complete theories of two structures in the same language are comparable
by inclusion, they are equal. Each theory contains either a given sentence or its
negation. This argument breaks down for the parameter-free
$\Sigma_2$ fragment, since the negation of a $\Sigma_2$ sentence
need not itself be $\Sigma_2$ in form. Consider
transitive models of $\ZF+\DC+\AD$ that contain all ordinals
and are definable from set parameters in a single ambient
universe. Which linear orders occur as chains of their
parameter-free $\Sigma_2$ theories under inclusion?

Every such chain is a countable well-order. We prove this
restriction for all transitive models of $\ZF$. For the converse
we fix one extension of $\ZF+\DC+\AD$ and make the additional
assumptions stated below. We construct two computable lists of
questions, each indexed by $\omega$. Fix any binary sequence of
answers to the first list. For each nonzero countable ordinal,
we find a chain of that type among the theories giving those answers.

Each question on either list offers two mutually exclusive
$\Sigma_2$ sentences, one for each possible bit. We prove that every pair of binary sequences
can be realized in full by a single model. With the first
sequence fixed, we use the even bits of the second to code the
order of a chain and the odd bits to distinguish chains of that
type. In the family we construct, any two theories on distinct
chains are incomparable.

The answers to these questions vary with the model. Consider all the
models in the opening paragraph that satisfy the fixed theory.
Which reals admit a single parameter-free formula that defines
their bits in every such model? Under the same assumptions we show that these are exactly the lightface
$\Delta^1_3$ reals. We place no bound on the complexity of the
formula, yet a $\Sigma_2$ formula always suffices.

\Needspace{6\baselineskip}
\subsection{The main results}
Let $T$ be any effectively axiomatized extension of $\ZF+\DC$. A \emph{candidate}
for $T$ is a transitive class $X$ that contains all ordinals,
satisfies $T$ and is definable in the ambient universe $V$ from
a set parameter. We write $\K_T$ for these candidates. Statements
about all of them are read schematically, for each definition
of a class, as~in~Section~\ref{sec:setting}.

For $X\in\K_T$ let $t_X$ consist of the indices of the true
parameter-free $\Sigma_2$ sentences of $X$ in a fixed effective
enumeration. We use an existential block followed by a universal
block and a bounded matrix. Either block may be empty.
We view $t_X$ as a point of
$2^\omega$, so a basic neighborhood specifies the truth values of finitely many
sentences in~the~enumeration.

The \emph{full spectrum} consists of all these theories.
In Section~\ref{sec:codes} we decode certain reals as candidates
by interpreting coherent tables of formula values along the
ordinals. We call these candidates \emph{coded}. Their theories
form the \emph{coded spectrum} $S_T$, a subset of $2^\omega$
defined in $V$. We do not assume that every theory in the full
spectrum has a coded representative.

Call a list of questions as above a \emph{column}. For each
$n\in\omega$ it specifies a pair of parameter-free $\Sigma_2$
sentences, one for $0$ and one for $1$. We require that no candidate satisfy
both, but we allow both to be false. A theory
\emph{reads} $r\in 2^\omega$ in that column if, for every $n$,
it contains the index of the sentence for $r(n)$. If two
theories read different reals in the same column, a bit at
which they differ gives
a sentence in each theory that is absent from the other.

For Theorems A--D we take $T=T_*$ as in
Definition~\ref{def:star}. To $\ZF+\DC+\ADR$, where $\ADR$
asserts determinacy for games on the reals, $T_*$ adds three
axioms concerning Boolean representations of families of sets
of ordinals, fine ultrafilters on countable samples and
unboundedly many critical points of rank embeddings.

For all four theorems we assume that $V$ satisfies $\ZFC$ with
a proper class of supercompact cardinals. We also assume the
canonical model results of the Berkeley Inner Model Theory
Group \cite{BIMT} listed in Section~\ref{sec:inputs}, including
their use in the transitive targets specified there. The general
results in Sections~\ref{sec:uniform}--\ref{sec:chains} have
their own hypotheses and do not require these canonical model
results.

\begin{mainthm}[Uniform definitions]\label{main:a}
A real $a\subseteq\omega$ is lightface $\Delta^1_3$ if and only if
there is a parameter-free first-order formula $F(v)$ such that
\[
       X\models F(\bar k)\quad\Longleftrightarrow\quad k\in a
            \qquad(X\in\K_{T_*},\ k\in\omega).
\]
For each such $a$, there is a parameter-free $\Sigma_2$ formula
that works for $a$ in every candidate for $T_*$ and another
that works for $\omega\setminus a$ in every such candidate.
\end{mainthm}

The complexity of $F$ in the equivalence is unrestricted. The
requirement that one formula work in all candidates has a
consequence for their common theory: no uniformly definable
real records exactly the indices of the $\Sigma_2$ sentences
true in every candidate (Corollary~\ref{cor:common}).

\begin{mainthm}[Joint realization]\label{main:b}
There are two fixed computable columns of parameter-free
$\Sigma_2$ sentences with the following property. For every
pair $r,s\in 2^\omega$ there is a coded candidate for $T_*$
whose theory reads $r$ in the first column and $s$ in the
second. Moreover,~$|S_{T_*}|=2^{\aleph_0}$.
\end{mainthm}

\begin{mainthm}[Local antichains]\label{main:c}
For every $t\in S_{T_*}$ and every basic neighborhood $U$ of $t$,
there is a continuous injection $2^\omega\to S_{T_*}\cap U$ whose
image is an antichain under inclusion and contains $t$.
\end{mainthm}

\Needspace{11\baselineskip}

Use the two columns constructed in \eqref{eq:tests} for
Theorem~\ref{main:b}. Write $S_{T_*}[r]$ for the theories in
$S_{T_*}$ that read $r$ in the first column. To represent a
chain of countable order type $\lambda$ in this fiber, fix a
copy of $\lambda$ on a set $I\subseteq\omega$ and list the
theories in that order. A \emph{perfect family} of such chains
is the image of a continuous injection from $2^\omega$ into
$(S_{T_*}[r])^I$ with the product topology.

\begin{mainthm}[Chains in a fixed fiber]\label{main:d}
For every $r\in 2^\omega$ and every $0<\lambda<\omega_1^V$,
there is a perfect family of chains of order type $\lambda$
in $S_{T_*}[r]$. Each chain is strictly increasing under
inclusion. Every theory on one chain is incomparable with
every theory on any other chain in the family.
\end{mainthm}

To bound the order types of chains, we use only transitivity
and $\ZF$. Put the sentences in a fixed normal form. In each
model, order the true sentences by the least ranks of their witnesses, allowing ties.
Lemma~\ref{lem:compare} expresses strict and weak rank comparisons
by parameter-free $\Sigma_2$ sentences. The sentence on the left
must have a witness; on the right, a missing witness counts as
rank $\infty$.

Suppose $t_X\subsetneq t_Y$. From the enumeration take a sentence true in $X$
and another true in $Y$ but false in $X$. In $X$ the first sentence has a witness and the second has none,
so the strict comparison holds. The comparison is a parameter-free
$\Sigma_2$ sentence, so its index belongs to $t_X$ and hence to $t_Y$. Thus all the old
sentences precede all the new ones in $Y$, and the comparisons
among the old sentences, including ties, are preserved. The set $t_X$ is the union of a proper initial segment of the
rank classes in $t_Y$. Any two predecessors of $t_Y$ are
therefore comparable. The order type of the rank classes
depends only on the theory, since the theory records the
comparisons. This order type strictly increases along any chain. The strict
predecessors of each theory in the full spectrum are well-ordered
by inclusion, and even chains without an upper bound are
countable well-orders
(Proposition~\ref{prop:order}). The proof counts the successor steps by
the new indices they add. Together with Theorem~\ref{main:d},
this gives the exact list of order types of nonempty chains in
each $S_{T_*}[r]$: the nonzero countable ordinals
(Corollary~\ref{cor:types}).

Theorem~\ref{main:c} gives the cardinality assertion in
Theorem~\ref{main:b} as soon as we have one coded candidate.
For this, a single transitive set model of $T_*$ of measurable
height in $V$ suffices (Proposition~\ref{prop:one}). The proof
of Theorem~\ref{thm:instance} supplies such a model.
Cardinality alone does not imply joint realization. A set of continuum many pairs
of reals can meet every basic open set and still omit every
pair whose first coordinate is constantly one (see the example
after Theorem~\ref{thm:joint}). In Theorem~\ref{main:b} the
map sending a coded theory that answers both lists to its two
readings is onto $2^\omega\times 2^\omega$.

To pass from Theorem~\ref{main:b} to the chains in
Theorem~\ref{main:d}, we use an additional feature of the
realization. By Theorem~\ref{thm:joint} we can realize each pair
in a coded model satisfying the reflection statement $Q_{T_*}$
of Definition~\ref{def:reflect}. That model has arbitrarily high $\Sigma_1$-correct rank segments
satisfying $T_*$. For each such segment supplied by $Q_{T_*}$,
the model contains a real code for a candidate agreeing with
the segment on every parameter-free sentence. When the even bits of the second
real code a nonempty well-order, the proof of
Theorem~\ref{thm:chain} uses these ranks to form a chain
of that type retaining both readings.

Can we choose a theory in $S_{T_*}[r]$ as a Borel function of
$r$? We show that every theory in this fiber computes $r^\#$.
Since $r^\#\notin L[r]$ by Solovay's theorem
\cite[Theorem~8H.6]{Mos}, no theory in the fiber belongs to
$L[r]$. Proposition~\ref{prop:selection} uses this obstruction
to rule out a Borel choice on all of $2^\omega$, even if we
ask only for the theory. On some perfect set of first
coordinates, however, we can choose both a theory and a code
for a witnessing model continuously
(Section~\ref{sec:selection}).

In Theorem~\ref{main:c} we can also fix the first uncountable
ordinal of a witnessing model. Suppose $t=t_X$ for a coded
candidate $X$, and put $\delta=\omega_1^X$. As the proof of
Corollary~\ref{cor:height} shows, $\delta$ is countable in $V$.
In every neighborhood of $t$ there is a perfect antichain
through $t$ in which each theory has a coded representative
with first uncountable ordinal $\delta$. The corollary uses
determinacy of $\bD^1_2$ games in the candidates and projective
determinacy in $V$. The former follows from $\ADR$ in each
candidate. For the latter we use $\ADR$ in the canonical model of
Section~\ref{sec:application}. It has the same reals as $V$,
so the two universes agree on projective payoffs, plays and
strategies for games on the integers.

\subsection{Related questions}
Carl and Schlicht \cite[Definitions~2 and~9]{CS} distinguish
uniqueness of a transitive class model from uniqueness up to
elementary equivalence. In their definition of theory-canonicity,
$\ZFC$ must prove agreement on each sentence for each pair
of definitions of the models in question. Existence of a
model is required in $V$. Our question concerns the inclusion
order on theories actually realized in one universe. Proper
inclusion is possible only because we work with a fragment
that is not closed under~negation.

The definition of divergence uses a different inclusion order,
that on families of sets of reals. Two transitive models
of $\AD^+$ are called divergent if both contain all ordinals
and all reals but neither contains every set of reals in the
other \cite{Sarg}. In comparing theories we do not require
the two models to have the same reals.

In the proof of \cite[Theorem~24]{HS}, Hamkins and Solberg
distinguish the first-order theories of the first $\beta$
inaccessible ranks by forcing different patterns of the
generalized continuum hypothesis. They assume that $\beta$ is
an ordinal below $(2^{\aleph_0})^+$ and that there are at least
$\beta$ inaccessible cardinals. In the construction of the chains in
Theorem~\ref{main:d}, each rank must satisfy every parameter-free
$\Sigma_2$ sentence true at any earlier rank in the chain.

Hamkins and Woodin
\cite[Main Theorem]{HW} give a $\Sigma_2$ definition of a
universal finite set. If a countable model $M$ of $\ZFC$
regards $z\in M$ as a finite superset of that set, then the
same formula defines $z$ in some top-extension of $M$. In every
transitive model of $\ZFC$ the formula defines the empty set
\cite[Main Theorem~(2)]{HW}. They also show that the $\Sigma_2$
theory of an $\omega$-standard model of $\ZFC$ can be enlarged
consistently with $\ZFC$ \cite[Corollary~5]{HW}. This consistency
statement does not require a transitive model of the larger
theory.

In Theorems~\ref{main:b} and~\ref{main:d} neither an extension
of a given countable model nor a change of ambient universe
is part of the realization statement. Each rank segment we use
to obtain strict inclusion comes with a real code for a proper
class model with the same parameter-free first-order theory
(Definition~\ref{def:reflect} and Theorem~\ref{thm:decode}).

The choice of model matters in questions of definability.
Under projective determinacy, Kechris
\cite[Theorem~3.2]{Kec} shows that four is the least $n$ for
which every real is lightface $\Delta^1_n$ in \emph{some}
countable transitive model of $\ZFC$ containing it. His proof
uses a basis argument for the upper bound and rules out three
by a game in which every winning strategy for the first player
would compute a fixed real coding a countable model. In
Theorem~\ref{main:a} we ask for one formula that works in
\emph{every} candidate, each of which contains all ordinals.

A different quantifier occurs in the characterization of
$Q_{2n+1}$ by Martin and Solovay \cite[Theorem~2.1]{Kec}.
Under projective determinacy, for $n\ge 1$, a real belongs to
$Q_{2n+1}$ if and only if there is a countable ordinal
$\xi$ such that the real is $\Delta^1_{2n+1}$ relative to every
real coding $\xi$. To keep the first uncountable ordinal fixed
in Section~\ref{sec:height}, we use an argument from Kechris's
proof with $n=1$.

Chan, M\"uller, Schlutzenberg and Siskind consider definitions
relative to each member of a set of reals. Under their
determinacy hypotheses they give two sufficient conditions for
membership in $Q_3$. In the first, $H$ is a specific
countable set of ordinal parameters and $X$ is a nonempty
$\Sigma^1_3(H)$ set of reals. A real $a$ belongs to $Q_3$ if,
for each $y\in X$, it has a $\Sigma^1_3$ definition from $y$
and parameters in $H$ \cite[Theorem~3.4 and Corollary~3.5]{CMSS}.
If $X$ is nonempty and lightface $\Sigma^1_3$, they allow
ordinal parameters below $u_\omega$, the supremum of the first
$\omega$ uniform indiscernibles: it suffices that $a$ be
$\Sigma^1_3(\{y\}\cup u_\omega)$ for each $y\in X$
\cite[Theorem~4.4]{CMSS}.

In the same setting they identify $Q_3$ with the intersection
of the
$\Sigma^1_3$-elementary substructures of the reals
\cite[Theorem~4.2]{CMSS}. The definitions in the two sufficient conditions may depend
on $y$. In Theorem~\ref{main:a} we fix a single formula before
varying the transitive class model. Membership in every model does not by itself specify
such a formula.

\subsection{Outline of the proofs}
Theorems~\ref{main:a} and~\ref{main:c} both use the decoding
theorem (Theorem~\ref{thm:decode}). Validity of a code is
lightface $\Pi^1_2$. The table for the empty tuple of ordinals
records the truth value of every parameter-free first-order
sentence. For each bit of a proposed uniform definition we
can therefore ask two lightface $\Sigma^1_3$ questions: does
some valid code give the answer zero, and does some valid
code give the answer one? Uniformity rules out two positive
answers, and the existence of a code rules out two negative
answers.

For the converse in Theorem~\ref{main:a}, fix lightface
$\Pi^1_3$ definitions of the two bit values of a lightface
$\Delta^1_3$ real. For each bit we construct a game between
players $0$ and $1$ (Section~\ref{sec:uniform}). If the bit is
$i$, player $i$ can win by playing a counterexample to the
$\Pi^1_3$ condition for $1-i$. A candidate need not contain this counterexample, but in every
candidate determinacy gives one of the players a winning strategy. For a given
strategy the assertion that it wins is $\Pi^1_2$. By Shoenfield
absoluteness \cite[Theorem~8F.10(i)]{Mos}, a strategy that
wins in a candidate still wins in $V$. Thus the same test for
the winner gives the bit in~every~candidate.

For Theorem~\ref{main:c}, consider the answers of a coded
model of $T_*$ to the lightface $\Sigma^1_3$ sentences.
Disagreement on one such sentence gives incomparable theories:
both the sentence and its negation have $\Sigma_2$ translations
(Section~\ref{sec:setting}). By Lemma~\ref{lem:high} each
answer sequence computes every lightface $\Delta^1_3$ real
but is not itself lightface $\Delta^1_3$. Fix finitely many bits of the theory and finitely many bits
of the answer sequence. If any answer sequence is still
possible, infinitely many are.

We adapt the game in the hint to Martin's effective perfect
set theorem \cite[Exercise~6E.5]{Mos} to construct perfect
sets of theories with distinct answer sequences and a
continuous choice of witnessing codes on each set. To get an
antichain through a prescribed theory $t$, we place these
sets in shrinking neighborhoods of $t$. At each step a new
bit of disagreement separates the current set from $t$ and
from all subsequent sets (see the proof of
Theorem~\ref{thm:local}).

The construction for Theorem~\ref{main:b} applies to a
general $T$. We work in a transitive universe $N$ of
$\ZF+\DC$ containing all ordinals. Suppose that in $N$ there
is a diagram over each rank $N_\alpha$ for $\alpha\ge\omega$.
A diagram for $T$ names every member of the rank and singles
out an increasing sequence of ordinals by constants
$c_0,c_1,\ldots$ (Section~\ref{sec:base}). For a fixed rank $D=N_\alpha$
we choose a diagram over $D$ in which the value of $c_0$ is
as small as possible. The resulting class $Y$ satisfies $T$ and has the
same rank $D$ at height $\alpha$, but in $Y$ there is no diagram over $D$
(Proposition~\ref{prop:min}).

Choose $D$ to be $\Sigma_2$-correct in $N$, with
$\alpha>\omega_1^N$. Then $\alpha$ is the \emph{first failure}
in $Y$: every earlier rank from $\omega$ on has a diagram
there. In $Y$ we recover the index of $D$ among the
$\Sigma_2$-correct ranks of $N$ above $\omega_1^N$ as the order
type of the corresponding ranks computed \emph{inside} $D$
(Lemma~\ref{lem:place}). We choose this index to encode two
definitions from ordinal parameters, taking it large enough
that both definitions refer to ranks below $\alpha$. This realizes any pair
of reals ordinal definable in $N$ via the two columns of
Section~\ref{sec:columns}. We compress the diagram to
a real code, preserving the sentence answers, including the
two readings and $Q_T$, without having to preserve the
height of the first failure (Proposition~\ref{prop:compress}).

Now suppose that $N$ satisfies determinacy for $\bD^1_2$ games.
In $N$, consider the pairs of reals for which no single valid
code gives both readings and affirms both the existence of
a first failure and $Q_T$. These pairs form a lightface $\Pi^1_3$ set in $N$
(see \eqref{eq:H}). If nonempty, this set,
viewed as lightface $\Sigma^1_4$, would have a lightface
$\Delta^1_4$ member by the basis theorem
\cite[Theorem~6C.6]{Mos} in $N$. Both coordinates would then
be ordinal definable in $N$, a contradiction.

For Theorem~\ref{main:d}, take a coded model supplied by this
argument for $T_*$, realizing both readings and satisfying
$Q_{T_*}$. Let $\alpha$ be its first failure.
Let $\lambda$ be the order type coded by the even bits of the
second real. In this model take the first $\lambda$ reflecting
ranks above $\alpha+\omega$. Their
$\Sigma_1$-correctness preserves true $\Sigma_2$ sentences as
we move up the chain. To make the inclusions strict,
Lemma~\ref{lem:position} uses the integer label at position
$i$ to ask whether the coded order \emph{through} that label
embeds into the earlier reflecting ranks above $\alpha+\omega$.
The source has type $i+1$. At position $i$ the target has
type $i$; at every later position the embedding exists. The
codes supplied by $Q_{T_*}$ preserve both the inclusions and
these differences.

For a perfect family, fix the first real and the order code
in $N$. Each choice of the odd bits of the second real in $N$
admits an array of codes witnessing a chain there. The relation
we use checks the codes, the column readings, the inclusions
and the answers to the endpoint tests. By determinacy for
$\bS^1_2$ games in $N$, case~2 of Lemma~\ref{lem:game} applies.
The same winning strategy works in $V$ with the fixed real
parameters, giving a continuous family of arrays with distinct
sequences of odd bits. If two such sequences differ at $n$, the mutually
exclusive sentences for bit $2n+1$ of the second real make
every theory on one chain incomparable with every theory on
the other.

Section~\ref{sec:application} verifies the hypotheses of these
constructions for $T_*$. To supply diagrams over every rank
from $\omega$ on, we apply Theorem~\ref{thm:supply}. The
canonical model $N$ is closed under countable sequences in $V$
by \cite[Proposition~2.4]{BIMT}. We prove that in $N$ the weak
L\"owenheim--Skolem property holds at unboundedly many cardinals
and that $N_\kappa$ satisfies $T_*$ for unboundedly many
$\kappa$ measurable in $V$. Since $N$ has all the reals of
$V$, the realization theorem covers every pair of reals in $V$.

Two appendices enter this verification.
Appendix~\ref{app:class} works in $\ZF+\DC+\AD$ with additional
hypotheses on fine ultrafilters. It gives Boolean representations
for families of subsets of an ordinal in a relative constructible
hierarchy with an ultrafilter predicate. Appendix~\ref{app:comparison} compares
$N$ with the model obtained by repeating the construction in
the targets of elementary embeddings. This gives the small
elementary substructures and the rank embeddings needed in $N$.

Section~\ref{sec:scope} asks whether every theory in the full
spectrum has a coded representative. Proposition~\ref{prop:full}
gives an affirmative answer for $T_*$ under an additional
reflection hypothesis in $V$. For $\ZF+\DC+\AD$ we can
instead assume that there are arbitrarily large measurable
cardinals in $V$ and restrict the candidates. If the membership predicate $x\in X$ is
$\Sigma_1$-definable in $V$ from a set parameter, then $t_X$
has a coded representative (Proposition~\ref{prop:domain}). We leave open the question for $T_*$ under the
assumptions of Section~\ref{sec:inputs} alone.

\section{Universes and their theories}\label{sec:setting}

\subsection{Two kinds of parameters}
We work in an ambient universe $V$ of $\ZFC$. Whenever we reason inside a transitive model of
$\ZF+\DC$, we say so explicitly. Write $X_\alpha=V_\alpha^X$ and
$\R^X=\Pow(\omega)^X$. We identify a real with its characteristic
function. Sequences of integers are coded by their graphs, and
$x\oplus y$ has even bits from $x$ and odd bits from $y$.

Fix a computably enumerable theory $T$ in the language of membership
extending $\ZF+\DC$. The program enumerating the axioms is part of
the specification of $T$. A \emph{candidate} for $T$ is a transitive
class $X$ containing all ordinals, definable in $V$ by a first-order
formula with a set parameter, such that $X\models T$. We denote
these candidates by $\K_T$. For a fixed definition of $X$, satisfaction
means relativization, one standard formula at a time. We use the same
convention for elementary embeddings of definable classes.

Fix an effective enumeration $(\varphi_e:e\in\omega)$ of the
parameter-free $\Sigma_2$ sentences. Here and below we use finite
prenex blocks $\exists\vec u\,\forall\vec v$ followed by a bounded
matrix; either block may be empty. Even in weak structures we use this syntax without closing
the fragment under bounded quantification. The comparisons in
Section~\ref{sec:order} have this form. Set
\[
                 t_X=\{e\in\omega:X\models\varphi_e\}.
\]
For a fixed definition of $X$, one formula tests membership in
$t_X$ uniformly in $e$. If the two blocks of $\varphi_e$ have lengths $m$ and $n$,
quantify existentially over $m$-tuples from $X$ and universally
over $n$-tuples from $X$. Evaluate the bounded
matrix by set satisfaction in any nonempty transitive set
containing all the entries; bounded absoluteness makes the choice immaterial.
Separation in $V$ now gives $t_X$. We compare these sets by
inclusion. The topology is inherited from $2^\omega$. A basic
neighborhood specifies a yes or no answer at each of finitely
many indices.

Write $\mathfrak S(T)$ for the full spectrum of the $t_X$.
We read assertions about all candidates schematically, one
instance for each class definition. Any witness required to be
uniform must work in every instance. To form the full spectrum
as a set, one may work in a metatheory with satisfaction for
$V$ and separation for formulas using that predicate. One can
then separate from $2^\omega$ the theories of classes given by a
formula and a set parameter, using satisfaction to check
transitivity, inclusion of all ordinals and the relativized
axioms of $T$. The coded spectrum $S_T$
of Section~\ref{sec:codes} is a set defined by a
single formula in $V$. We do not assume that it exhausts
$\mathfrak S(T)$.

\begin{definition}\label{def:read}
A real $a$ is \emph{uniformly definable} in $\K_T$ if there is a
parameter-free first-order formula $F(v)$ such that
\begin{equation}\label{eq:read}
    \forall X\in\K_T\ \forall k\in\omega\quad
       \bigl(X\models F(\bar k)\ \longleftrightarrow\ k\in a\bigr).
\end{equation}
The numeral $\bar k$ abbreviates a definition of the $k$th finite
ordinal. There is no complexity bound on $F$.
\end{definition}

The parameter defining $X$ belongs to the description of the model.
Neither $F$ nor any $\varphi_e$ may use it as a parameter.
If $F$ uniformly defines $a$, separation on $\omega$ in
each $X$ gives $a\in\R^X$. Membership alone does not specify a formula witnessing
\eqref{eq:read}.

\subsection{The projective and set-theoretic hierarchies}
Lightface $\Sigma^1_n,\Pi^1_n,\Delta^1_n$ refer to second-order
arithmetic without real parameters; boldface allows real parameters.
A real $a$ is lightface $\Delta^1_n$ if
$\{k\in\omega:a(k)=1\}$ is lightface $\Delta^1_n$.
Write $\Det(\Gamma)$ for the assertion that every game of
length $\omega$ on the integers with payoff in $\Gamma$ is
determined. In particular, two lightface $\Sigma^1_2$ formulas
that define complementary payoffs in the universe in question
give a game covered by $\Det(\Delta^1_2)$.
$\ADR$ denotes determinacy of games on the reals. It implies
ordinary determinacy. Encode each integer move $n$ by the real $\{n\}$. On coded plays the
original payoff applies. Whoever makes the first invalid move
loses. Decode a winning strategy for the game on reals,
using $0$ for any invalid reply. Against an opponent playing coded integers, the winning
strategy cannot make the first invalid move. Thus the decoded
strategy never needs the default in an actual play.

Over $\ZF$ we can translate a sentence of second-order
arithmetic and its negation \emph{separately} into $\Sigma_2$
sentences.
For example, given a recursive tree $U$ on the integers, we can
ask whether some real codes a branch of $U$ or whether no real
does. In either case supply, in the existential
block, $\omega$, graphs for addition and multiplication, and a
set $R$. Bounded tests identify $\omega$ as the least nonzero
limit ordinal, check the domains, values and recursion equations
of the two operations, and require $x\subseteq\omega$ for every
$x\in R$. The universal block supplies the remaining domain check:
\[
                 \forall w\;(w\subseteq\omega\ \longrightarrow\ w\in R).
\] Replace number quantifiers by quantifiers
over $\omega$ and real quantifiers by quantifiers over $R$.
The branch test for the fixed recursive tree is arithmetical,
so both questions now have bounded matrices. This effective
procedure applies separately to any second-order sentence and
to its negation, irrespective of the number of alternations.
For free variables we also check that the assigned values
belong to $\omega$ or to $R$, according to the sort of the variable. Thus if two models disagree on a parameter-free
projective sentence, the two translations witness failure of
inclusion in opposite directions.

\subsection{A theory of determinacy}\label{sec:star}
Theorems A--D use the theory $T_*$ defined below. Each model computes its own
powersets and interprets all completeness requirements internally.
In Section~\ref{sec:inputs} we verify the representation and
measure axioms for the canonical model. For a set $A$ and an ordinal $\eta$, write
\[
 \begin{aligned}
 C_\eta&=\Pow(\eta),\qquad [A]^{\le\omega}=\{s\subseteq A:s\text{ injects into }\omega\},\\
 B_\eta&=\{U:U\text{ is a countably complete proper ultrafilter on }\eta\}.
 \end{aligned}
\]
A Boolean expression in variables $x_1,\ldots,x_n$ ranging over
$C_\eta$ is a rooted graph whose nodes form a set of ordinals.
The relation ``is a child of'' is well-founded. Leaves are truth
constants or tests $x_i\in U$ with $U\in B_\eta$. The only operations
are complement, with a single child, and disjunction, with a
well-ordered set of children.
The empty disjunction~is~false.

\begin{definition}\label{def:star}
Let $T_*$ consist of $\ZF+\DC+\ADR$ and the following assertions.
\begin{enumerate}
\item[\textup{(R)}] For every ordinal $\eta$ and every $A\subseteq C_\eta$
there is a Boolean expression in one variable whose root is
true at $x\in C_\eta$ exactly when $x\in A$.
\item[\textup{(F)}] For every ordinal $\eta$ there is a fine, countably complete
proper ultrafilter $\mu$ on $[C_\eta]^{\le\omega}$ such that for every
family $(A_x:x\in C_\eta)$ of members of $\mu$,
\[
             \{s\in[C_\eta]^{\le\omega}:\forall x\in s\ (s\in A_x)\}\in\mu.
\]
Fineness means that $\{s\in[C_\eta]^{\le\omega}:x\in s\}$
belongs to $\mu$ for every $x\in C_\eta$.
\item[\textup{(J)}] Unboundedly many uncountable cardinals $\delta$
satisfy $J(\delta)$. Here $J(\delta)$ asserts that for every
ordinal $\beta>\delta+\omega$ there
are a transitive set $D$ and an elementary embedding
\[
       k:V_\beta\longrightarrow D,\qquad V_\beta\subseteq D,\qquad
       \crit(k)=\delta,\qquad k(\delta)>\beta .
\]
\end{enumerate}
\end{definition}

Condition (J) does not require $D$ to be a rank of the universe. The
existence of a measure in (F) is tested separately in each
model. Evaluation of a
well-founded graph and satisfaction for set structures are
first-order notions. Thus $\ADR$, (R), (F) and (J) each add
one sentence in the language of membership to $\ZF+\DC$,
so $T_*$ is effectively axiomatized. The coding and reflection conditions introduced below are not
part of the definition of $T_*$.

\section{Real codes for class models}\label{sec:codes}

Return to an arbitrary effectively axiomatized extension $T$ of
$\ZF+\DC$. A single real codes a sequence of tables, one for
each finite length. The table for length $n$ records the truth values of
formulas on increasing $n$-tuples of distinguished ordinals.
Extending a tuple preserves the answers already recorded. For constructions from indiscernibles,
compare the Ehrenfeucht--Mostowski theorem as presented in
\cite[Theorem~8H.2]{Mos} and
conditions (R3)--(R5) for Silver's remarkable characters in
\cite[Section~8H]{Mos}. We do not assume that the models have
definable Skolem functions. Instead, whenever a table declares an existential formula true,
some formal address in the same table must name a witness.
In Section~\ref{sec:base} this condition allows us to label
addresses by elements of a set that need not be well-orderable.

\subsection{Tables on finite orders}
For each $n<\omega$ use the addresses
\[
           c_i\quad(i<n),\qquad u_{s,m}\quad(s\subseteq n,\ m\in\omega).
\]
Their supports are $\{i\}$ and $s$, respectively. Distinct
addresses may name the same object. An increasing injection
$h:n\to n'$ sends $c_i$ to $c_{h(i)}$ and $u_{s,m}$ to
$u_{h[s],m}$.
A real $b$ codes tables $b_n$ of zeros and ones, indexed
by pure formulas and assignments of addresses to their free variables.
Use fixed recursive codings throughout. The table at $n=0$ still has
all the addresses $u_{\varnothing,m}$.

\Needspace{7\baselineskip}
\begin{definition}\label{def:good}
Write $G_T(b)$ if the following conditions hold. Statements
about the ordinals and ranks denoted by addresses stand for
affirmative answers to fixed formulas in the tables.
\begin{enumerate}
\item Equality is an equivalence relation and membership respects
equality. Answers obey substitution and the compositional clauses
for truth. In particular, a table declares an existential formula true
exactly when some address \emph{in that table} witnesses it.
All axioms of $T$ receive affirmative answers. Increasing injections
preserve all answers.
\item The $c_i$ are strictly increasing ordinals. For each address
$v$, if $i$ is later than every position in its support, then
$\rank(v)<c_i$. The next requirement applies whenever $\rank(v)<c_i$,
even if the support of $v$ extends past $i$. Replace the positions
strictly after $i$ in the support by any increasing sequence
of the same length strictly after $i$. The resulting address
must be equal to $v$ in the table. Compare the
old and new addresses in a table containing both tails, which may
overlap.
\item For every well-order $I$ on a subset of $\omega$, there is
no infinite descending membership sequence of addresses supported
on finite subsets of $I$. To read an atomic relation, identify the union of the supports
with its finite order type by the increasing bijection and use
the corresponding table.
\end{enumerate}
\end{definition}

For example, if $u_{\{0,2\},m}$ has rank below $c_1$, it is equal
to $u_{\{0,3\},m}$ in the four-position table. The tail condition at $i=1$ moves position $2$ to $3$
and leaves position $0$ fixed \mbox{in this comparison}.

\Needspace{11\baselineskip}
\begin{theorem}[Decoding]\label{thm:decode}
The predicate $G_T$ is lightface $\Pi^1_2$. We call a real $b$
satisfying $G_T$ a \emph{good code}. There is a single formula
that, for every good code $b$, defines a class $Y_b\in\K_T$
from $b$.
For every first-order sentence $\psi$,
\begin{equation}\label{eq:zero}
                    Y_b\models\psi\quad\Longleftrightarrow\quad
                    b_0(\psi)=1 .
\end{equation}
Two transitive universes of $\ZF+\DC$ with the same ordinals
agree on $G_T(b)$ for every real $b$ common to them. If
$G_T(b)$ holds, both universes decode $b$ as the same class $Y_b$.
\end{theorem}

\begin{proof}
Conditions 1 and 2 are arithmetical in $b$: in particular,
we can check the axioms enumerated by each finite stage.
For condition 3, universally quantify over a real coding a
linear order on a subset of $\omega$ and a real coding a
sequence of addresses on that order. If the addresses form a descending sequence under
the membership relation given by the tables, require a real
coding a descending sequence in the linear order itself. Such a real exists precisely when
the order is ill-founded: in a nonempty subset with no least
element, start with its least natural number and repeatedly
take the numerically first predecessor in that subset.
All checks on the given codes are arithmetical. Thus $G_T$ is
lightface $\Pi^1_2$.

\smallskip\noindent\emph{Set-length orders.}
Suppose conditions 1 and 2 hold. Use any ordinal $\xi$ as
index set. Each finite list of addresses can be read in the
table on the union of their supports. Enlarging the union
preserves all answers, so equality is an equivalence relation
and the answers respect substitution. These answers give the satisfaction relation on the quotient
by table equality. Indeed,
if an extra address witnesses an existential formula, pass to the
union of the supports, infer the existential answer there, and
restrict back to the original support. Conversely an affirmative
answer already has a witness on that support. This proves the
quantifier step in the induction; the other clauses hold in a
single table on a finite order.

Assume now condition 3. If a quotient were ill-founded, pull
a nonempty subset without a minimal element back to the raw
addresses. These are well-orderable by type, length, integer
label and lexicographic order of the support. Start with the first address in the preimage. At each step
take the first address in the preimage that the tables declare
to be a member of the current address.
The union of the supports of the resulting sequence
is countable: enumerate positions by stage and place within a
support. Name each position by its first occurrence number and order
these names as the positions were ordered in $\xi$. The same
addresses, relabeled on this well-ordered subset of $\omega$,
still form a descending sequence, contrary to condition~3. Conversely,
well-foundedness for all ordinals implies condition~3 by passage
to order types. For a common $b$, conditions 1 and 2 are
absolute, and each ordinal gives the same set relation in both
universes. A ranking in one universe rules out a nonempty subset with
no minimal element even in the ambient universe, and hence
in the other universe as well. This proves absoluteness of the test.

\smallskip\noindent\emph{Collapsing the low ranks.}
For each ordinal $i$ consider the addresses whose table rank
is less than $c_i$. We need not form equivalence classes over
all ordinals. By condition~2 every such address has an equal
representative supported below $i+\omega$: move the tail
strictly after $i$ to the first available positions there.
In the set quotient for $i+\omega$ take just this low part.
This part inherits well-foundedness from the quotient. It is
closed under predecessors because a table containing both
supports and $i$ records that membership lowers rank. For two
low addresses inequivalent under table equality, the table on
their joint support supplies a distinguishing member. This
member still has low rank, so the low part is extensional. By the
Mostowski collapsing theorem \cite[Theorem~III.5.14]{Kunen},
the low part with the relation induced by table membership
has a unique transitive collapse $P_i$.

For $i<j$, send the class of each address in the low part for
$i$ to the class of the same address in the quotient for
$j+\omega$. Since $c_i<c_j$ and the tables agree on common
supports, this defines an embedding of the first low part
into the second for the membership relation. Its image is closed under
predecessors. Indeed, every predecessor of an image point still has rank
below $c_i$ and hence has a representative supported below
$i+\omega$ by condition~2. Thus the collapse for $j$, restricted to this image,
induces a collapse of the part below $c_i$. By uniqueness it
agrees with the collapse for $i$.
Every address has rank below some later~$c_i$. Thus
\[
                         Y_b=\bigcup_{i\in\Ord}P_i
\]
is a transitive class definable by one formula with parameter
$b$: membership asks for an ordinal $i$ and the indicated set
collapse containing the given object. The collapses give the
atomic answers, and the finite-support argument above for
existential formulas applies to each standard formula on this
class. Thus $Y_b$ satisfies $T$ and \eqref{eq:zero}. The $c_i$
give a strictly increasing class of actual ordinals, so
transitivity gives all ordinals. In the two universes the low
relations are the same, hence so are their transitive collapses
by uniqueness. Taking the union gives the same $Y_b$.
\end{proof}

\begin{definition}\label{def:spectrum}
The \emph{coded spectrum} is
\[
           S_T=\{t_{Y_b}:G_T(b)\},\qquad
           t_{Y_b}(e)=b_0(\varphi_e).
\]
\end{definition}
Projecting over good codes makes the coded spectrum lightface
$\Sigma^1_3$. For any fixed effective list of sentences,
the map reading their zero-table entries is continuous on
all of $2^\omega$: each output bit uses just one input bit.
If $b$ is a good code, the entries read from $b$ give the
truth values in $Y_b$. We obtain the class $Y_b$ by interpreting the
tables coded by $b$ along all the ordinals.

\subsection{A good code from a model of measurable height}\label{sec:one}
We first give the homogeneity argument in $V$. It will apply
both to the countable tables above and to the larger tables
of Section~\ref{sec:supply}.

\begin{lemma}\label{lem:hom}
Let $\kappa$ be an uncountable cardinal carrying a nonprincipal
normal $\kappa$-complete measure.
Suppose finite increasing tuples from $\kappa$ give tables by
evaluation in a transitive set model of $\ZF$ of ordinal height
$\kappa$. Interpret $c_i$ by the $i$th entry. Assume that the value of every other address depends
only on its label (here $m$ for
$u_{s,m}$) and the increasing subtuple on its support, not on
the positions of those entries in the ambient tuple.
If there are fewer than $\kappa$ possible tables at each length,
there is a measure-one set on which the table depends only on length.
The common tables satisfy the rank and tail conditions of
Definition~\ref{def:good}.
\end{lemma}

\begin{proof}
Work in $V$. The cardinal $\kappa$ is inaccessible
\cite[Theorem~2.8]{Kan}. Color each finite subset by the table
of its increasing enumeration. By regularity the union of the
color sets over all lengths has size less than $\kappa$.
The simultaneous form of Rowbottom's theorem
\cite[Theorem~6G.4 and Corollary~6G.5]{Mos} gives a measure-one
set $I$ on which the color depends only on the length.

Fix an address $v$ and a position $i$ later than every
position in its support. In a tuple from $I$, we can keep
the support entries fixed and choose the entry at $i$ above
the rank of the value of $v$, since $I$ is unbounded.
Thus $\rank(v)<c_i$ holds for one choice of the entry at $i$.
Homogeneity gives the rank bound for every such entry.

For the tail condition, compare Silver's argument for
$L_\kappa[x]$ in the proof of \cite[Theorem~8H.3(iii)(b)]{Mos}.
Fix a tuple from $I$ ending at position $i$, and let $\xi$ be
its last entry. Now let $v$ be any address, possibly with support extending
past $i$. Suppose its rank is below $\xi$ for one choice of tail. By homogeneity this holds for every
tail of the same length from $I$. If the tail is nonempty, take
$\kappa$ successive disjoint blocks of that length in $I$ above
$\xi$. The corresponding values of $v$ all lie in $V_\xi$,
which has size less than $\kappa$ by inaccessibility. Thus two
blocks give the same value. In the tuple formed by appending both blocks to
the prefix, each address retains its value under the corresponding
injection, which preserves the entries on its support and leaves
any label unchanged. The longer table therefore declares the
two addresses equal. Homogeneity at this longer length gives equality for
any two separated tails. For arbitrary tails compare each with
a third tail beyond both. For the empty tail there is nothing
to prove.
\end{proof}

\begin{proposition}\label{prop:one}
Let $P$ be a transitive set model of $T$ whose ordinal height
$\kappa$ is measurable in $V$. There is a good code $b$ such that
$Y_b$ and $P$ agree on all parameter-free first-order sentences.
For each prescribed $z\in\R^P$, we can choose such a $b$ with
$z\in Y_b$.
\end{proposition}

\begin{proof}
In $V$ well-order $P$ and use the first witnesses in this order
to interpret Skolem functions, with default value $\varnothing$.
If a real $z\in\R^P$ has been prescribed, add a constant for it.
For each arity fix one enumeration of terms, allowing dummy
variables and repetitions. Interpret $u_{s,m}$ by the $m$th
term of arity $|s|$ on the entries at positions in $s$, in
increasing order. Composing terms with a Skolem function gives
a witness in the same table. We record answers to formulas in
the original language.

At each length a table has only countably many entries,
so there are at most $2^{\aleph_0}$ tables. This is less than
$\kappa$ by \cite[Theorem~2.8]{Kan}. Take a normal measure
\cite[Lemma~6G.2]{Mos} and apply Lemma~\ref{lem:hom}. On the
resulting homogeneous set each subtuple has the common table
of its length, so increasing
injections preserve all answers. Since the measure is nonprincipal and $\kappa$-complete,
the homogeneous set has size and hence order type $\kappa$.
Embed any countable well-order into this set. Evaluation
along this embedding would turn a descending sequence in table
membership into an infinite descending $\in$-sequence of elements
of $P$, contrary to foundation in $V$.
The common tables therefore give a good code $b$. The zero
table gives the theory of $P$. If we named $z$, the address for its constant has empty support.
By the proof of Theorem~\ref{thm:decode}, this address denotes
in $Y_b$ a subset of $\omega$ with exactly the same bits as $z$. Hence $z\in Y_b$.
\end{proof}

\section{Uniform definitions and games}\label{sec:uniform}

If a good code exists, we can recover the bits of a uniformly
definable real by quantifying over good codes. In the other
direction, we use determinacy inside the candidates to define
each lightface $\Delta^1_3$ real uniformly. For each bit we construct
an integer game whose winner determines that bit.

\begin{theorem}[Uniform definitions]\label{thm:uniform}
\leavevmode
\begin{enumerate}
\item If a good code exists, every real uniformly definable in
$\K_T$ is lightface $\Delta^1_3$.
\item If each $X\in\K_T$ satisfies $\Det(\Delta^1_2)$, every
lightface $\Delta^1_3$ real is uniformly definable in $\K_T$.
For each such real, both bit values admit uniform lightface
$\Sigma^1_3$ definitions, hence also pure $\Sigma_2$ definitions.
\end{enumerate}
Under both hypotheses the two classes of reals therefore coincide.
\end{theorem}

\begin{proof}
\emph{The upper bound.}
Let $F$ define $a$ as in \eqref{eq:read}. Then for $k\in\omega$
and $i=0,1$,
\[
        a(k)=i\quad\Longleftrightarrow\quad
        \exists b\,[G_T(b)\ \land\ b_0(F(\bar k))=i].
\]
For the forward implication, any good code witnesses the
right-hand side. Conversely, by Theorem~\ref{thm:decode}, the
witnessing code $b$ decodes to a class $Y_b\in\K_T$ in which
$F(\bar k)$ has truth value $i$. By uniformity, $a(k)=i$. Both right sides are lightface $\Sigma^1_3$; no particular
code is used as a parameter.

\smallskip\noindent\emph{The game for one bit.}
Compare the case $n=1$ of \cite[Exercise~6E.8]{Mos}.
Under $\Det(\bD^1_2)$ the exercise asks for a lightface
$\Delta^1_2$ game won by the second player in which every
winning strategy for that player computes a given lightface
$\Delta^1_3$ real. Here we assign a game to each bit. Its \emph{winner}
determines the bit, and all candidates must agree on who wins. Work first in the ambient universe.
For a lightface $\Delta^1_3$ real $a$, write
\[
        a(k)=i\quad\Longleftrightarrow\quad
                     \forall u_i\ R_i(k,u_i),\qquad i=0,1,
\]
where $u_i\in\omega^\omega$ and both $R_i$ are lightface
$\Sigma^1_2$. For each $(k,u_0,u_1)$ at least one of the two
relations holds. Uniformize the relation
\[
           \{((k,u_0,u_1),i): i\in\{0,1\},\ R_i(k,u_i)\}
\]
by the lightface $\Sigma^1_2$ case of the Novikov--Kondo--Addison
theorem \cite[Theorem~4E.4]{Mos}. The uniformizing graph selects
exactly one output for each input. Its two sections $E_i(k,u_0,u_1)$
are complementary lightface $\Sigma^1_2$ predicates, with $E_i$
implying $R_i(k,u_i)$.

Player $0$ writes $u_1$ and player $1$ writes $u_0$, alternating
integers with player $0$ starting. Player $i$ wins on $E_i$.
If $a(k)=i$, player $i$ can play a fixed counterexample to
$\forall u_{1-i}\,R_{1-i}(k,u_{1-i})$. Then $R_{1-i}(k,u_{1-i})$ fails in every play consistent
with this strategy, so the uniformizing graph must select $i$. No determinacy assumption in the ambient universe
is needed to identify the winner.

\smallskip\noindent\emph{What the candidates see.}
We use Shoenfield absoluteness in the form of
\cite[Theorem~8F.10(i)]{Mos}: $\Sigma^1_2$ and $\Pi^1_2$
statements with common real parameters are absolute for the
transitive $\ZF$ models here, since they contain all ordinals,
in particular all ambient countable ordinals. Fix a candidate
$X$. For each play in $X$, apply absoluteness separately to
$E_0$ and $E_1$ with that play as parameter. Thus the two
formulas are complementary in $X$, and internal
$\Det(\Delta^1_2)$ supplies a winning strategy there.

For a fixed strategy for player $i$, the existence of a compatible
play satisfying $E_{1-i}$ is $\Sigma^1_2$: compatibility is
arithmetical and the play joins the leading existential real
quantifier. Thus legality and the absence of such a play form
a $\Pi^1_2$ condition on the strategy. By absoluteness with the strategy as parameter,
a strategy that wins in $X$ admits no such counterplay in the
ambient universe. Opposing winning strategies
would contradict each other on the play they generate. Hence
the winner in $X$ is $a(k)$.

For each $i$, existence of such a strategy is a lightface
$\Sigma^1_3$ test with input $k$ alone. The same two tests
work in every candidate, whether or not it contains the
counterexample used to identify the external winner.
Section~\ref{sec:setting} translates them into pure
$\Sigma_2$ formulas.
\end{proof}

The game argument works also in an ambient universe of
$\ZF+\DC$. The proof just given uses the uniformization theorem above.
Later, under the respective determinacy hypotheses, we also
use the basis theorem \cite[Theorem~6C.6]{Mos} and the existence
of a low-complexity winning strategy when the first player wins
\cite[Corollary~6E.2]{Mos}. For these applications, with
games on the integers, $\DC$ suffices as a choice principle;
see \cite[Section~7F]{Mos}. In particular, the comparison
games for which strategies are chosen in the proof of
\cite[Theorem~6E.1]{Mos} are indexed by integers and finite
sequences of integers.

\subsection{Parameters, finite lists and common truths}
Fix a real $z$ and consider the candidates containing $z$.
Suppose that all of them satisfy $\Det(\Delta^1_2(z))$ and at
least one of them is coded. The reals uniformly definable
with parameter $z$ are then exactly the $\Delta^1_3(z)$ reals.

In the projection argument of Theorem~\ref{thm:uniform}(1),
quantify over a good code $b$ and two integers specifying a
table of $b$ and an address in that table.
Check in that table that the address names a subset of $\omega$
and that the reading formula at this address gives the proposed
answer. Compare the membership bits at the address with $z$
one by one. These additional checks on table entries are arithmetical
in $b,z$. By transitivity
such an address names $z$. Conversely, if $z\in Y_b$, some address with finite support
names $z$. Relabel its support in increasing order to obtain
an address in a finite table. For the reverse bound use the game argument of
Theorem~\ref{thm:uniform}(2)
with $z$ as a common parameter, treating $z$ in the uniformization
as an input variable.

Suppose now that for each real $z$, some coded candidate
contains $z$ and every candidate containing $z$ satisfies
$\Det(\Delta^1_2(z))$.
A relation $A\subseteq 2^\omega\times\omega$ is lightface
$\Delta^1_3$ if and only if one parameter-free formula $F$
satisfies
\[
    (z,k)\in A\quad\Longleftrightarrow\quad X\models F(z,\bar k)
    \qquad(X\in\K_T,\ z\in\R^X,\ k\in\omega).
\]
Given such an $F$, leave $z$ free in the two projections above.
They give lightface $\Sigma^1_3$ definitions of $A$ and its
complement in the variables $(z,k)$. Conversely, starting with lightface
$\Pi^1_3$ definitions of $A$ and its complement, we form the
$\Sigma^1_2$ relation of the game argument and uniformize it
once with $z$ among the inputs. The test for the winner then
gives a single formula for all $z$.

For a single real $a$ we can relax the uniformity requirement.
Suppose a good code exists and fix a finite list of parameter-free
formulas. If in each coded candidate some formula on the list
defines $a$ on \emph{all} bits, then $a$ is lightface $\Delta^1_3$,
even if the successful formula varies with the candidate.

Choose a good code on which as many formulas as possible fail.
For each formula that fails on this code, choose one bit
where it errs. Restrict to good codes on which each of these
formulas gives the same wrong answer at its chosen bit. These finitely many table conditions
use only integer data and leave a nonempty set of good codes.
If any other formula failed on a code in this set, more
formulas would fail on that code than on the one we chose.
Thus every formula that succeeds on the chosen code defines
$a$ throughout the restricted set. By hypothesis there is at
least one such formula. Apply the projection argument of
Theorem~\ref{thm:uniform}(1) to any one of them on this set.

\begin{corollary}\label{cor:common}
Assume both hypotheses of Theorem~\ref{thm:uniform}. No real
uniformly definable in $\K_T$ can record exactly the indices of
the $\Sigma_2$ sentences true in every candidate. The same
conclusion holds if we restrict both the uniform definition and
the common truths to the coded candidates.
\end{corollary}

\begin{proof}
Fix either family and suppose a real $C$ records its common
truths and is uniformly definable there. The family contains
all coded candidates and at least one of these exists. Hence
the proof of Theorem~\ref{thm:uniform}(1) gives
$C\in\Delta^1_3$.

Effectively enumerate the pure $\Sigma_2$ formulas $\psi_n(v)$.
Let $f(n)$ index $\psi_n(\bar n)$ in our sentence list.
This substitution is effective: add variables for $0,\ldots,n$
to the existential block, check zero and each successor step by
bounded formulas, and search for the resulting sentence. Thus $\{n:f(n)\notin C\}$ is lightface
$\Delta^1_3$. By Theorem~\ref{thm:uniform}(2), some $\psi_m$
defines this real throughout the family. Consequently
\[
 f(m)\in C
 \quad\Longleftrightarrow\quad
 \text{every model in the family satisfies }\psi_m(\bar m)
 \quad\Longleftrightarrow\quad f(m)\notin C,
\]
where the last equivalence uses nonemptiness.
\end{proof}

\section{Perfect antichains through coded theories}\label{sec:perfect}

When $T$ implies $\Det(\Delta^1_2)$, we deduce from
Theorem~\ref{thm:uniform}(2) that each $t\in S_T$ computes
every lightface $\Delta^1_3$ real. If in addition $\Det(\bS^1_2)$ holds in $V$, then for each
$t\in S_T$ and each neighborhood $U$ of $t$ we construct a
perfect antichain in $U\cap S_T$ containing $t$. We first build perfect sets with a continuous
choice of codes on each, then assemble the antichain in
the space of theories.

\subsection{A projection with no low values}
Effectively enumerate the lightface $\Sigma^1_3$ sentences $(\chi_m:m\in\omega)$.
For each good code $b$ put
\[
                  a_b(m)=1\quad\Longleftrightarrow\quad
                              Y_b\models\chi_m.
\]
Translate $\chi_m$ into a parameter-free $\Sigma_2$ sentence
as in Section~\ref{sec:setting}. We can read its truth value
either from the zero table of $b$ or from $t_{Y_b}$. If $a_b\ne a_c$,
the translations of a distinguishing sentence and of its negation
show that $t_{Y_b}$ and $t_{Y_c}$ are incomparable.

\begin{lemma}\label{lem:high}
Work in $\ZF+\DC$ and suppose $T$ implies $\Det(\Delta^1_2)$.
For each good code $b$, every lightface $\Delta^1_3$ real is
recursive in $a_b$, and $a_b$ is not itself lightface $\Delta^1_3$.
Now fix finitely many bit requirements on $t_{Y_b}$ and $a_b$,
and let $b$ vary. The set of $a_b$ arising from good codes $b$
that meet these requirements is either empty or infinite.
\end{lemma}

\begin{proof}
Fix a lightface $\Delta^1_3$ real $x$. By
Theorem~\ref{thm:uniform}(2), one lightface $\Sigma^1_3$
formula reads its bits in every coded candidate. Given $k$, we substitute its numeral into this formula
and compute an index for the resulting sentence in our list. Thus $x$ is recursive in $a_b$.

For any real $p$, if $y$ is a $\Delta^1_3(p)$ real, then every real
arithmetical in $y$ is also $\Delta^1_3(p)$. To see this,
substitute the two definitions of the bits of $y$ and use
closure under finite conjunctions, disjunctions and number
quantifiers \cite[Corollary~3E.2]{Mos}. In particular, if $a_b$ were lightface $\Delta^1_3$, then
so would be its Turing jump. By the preceding paragraph the
jump would be recursive in $a_b$, contrary to the diagonal
argument for the halting problem relative to $a_b$.

The set of possible $a_b$ under the finite restrictions is
lightface $\Sigma^1_3$: we quantify over a good code and make
arithmetical tests on its table entries. If this set were
finite and nonempty, a further finite prefix would isolate a
single member. For $i=0,1$, the assertion that some member with
this prefix has value $i$ at $k$ is lightface $\Sigma^1_3$.
The isolated member would therefore be lightface $\Delta^1_3$,
contrary to the preceding paragraph.
\end{proof}

\subsection{Keeping the witnesses}
We adapt Martin's game from the hint to
\cite[Exercise~6E.5]{Mos}. In the game shown in
\cite[Diagram~6E.4]{Mos}, player I gives the next integer of
the witness after player II replies to the finite string.
Here player I gives a witness bit \emph{before} that reply. We use
the same idea of computing from a blocked position, but keep
both coordinates of the play.

\Needspace{10\baselineskip}
\begin{lemma}\label{lem:game}
Work in $\ZF+\DC+\Det(\bS^1_2)$. Fix a real $p$ and a
$\Pi^1_2(p)$ definition of a relation $R(a,b)$ on $2^\omega$.
Suppose that either
\begin{enumerate}
\item its first projection contains a real not in $\Delta^1_3(p)$, or
\item its first projection is all of $2^\omega$.
\end{enumerate}
There is a continuous map $y\mapsto(a_y,b_y)$ on $2^\omega$
such that $R(a_y,b_y)$ holds for every $y$ and $y\mapsto a_y$
is injective. One winning strategy for player I in the game below produces
both coordinates for every input $y$. In the second case the proof does
not require a bound on the complexity of winning strategies.
If the construction takes place in a transitive inner universe
containing $p$ and all ordinals, the same strategy gives such
a map on all external inputs, with $R$ interpreted by the same
formula.
\end{lemma}

\begin{proof}
In each round player I plays a nonempty finite binary string and a
witness bit. Player II appends a bit to the string. Concatenating
the enlarged strings gives $a$, and the witness bits give $b$.
Player I wins if $R(a,b)$. Encode I's moves by integers via a
recursive bijection and read II's replies modulo two.

Modify the game by letting player II open with a dummy integer.
Play then proceeds as in the original game, beginning with
player I. The payoff for player II, who now moves first, is
$\neg R(a,b)$, a $\Sigma^1_2(p)$ condition. Hence the modified
game is determined. A winning strategy
for II gives one in the original game by retaining its fixed
dummy move in the simulated history. If player I wins the modified game, simulate an opening move
of zero by II and use I's strategy after that move in the
original game. Conversely, an original winning
strategy works in the modified game by ignoring the dummy move
(and playing zero there if necessary).

Suppose player II wins the original game, and let $\tau$ be a
winning strategy. In case~1
we may take $\tau$ in $\Delta^1_3(p)$ by applying
\cite[Corollary~6E.2]{Mos} with $n=1$ to the starting player
in the modified game. Removing the dummy move preserves this
bound. Choose $(a,b)\in R$ with $a$ not recursive in $\tau$.
In case~1 use the given real and the arithmetic closure in the
proof of Lemma~\ref{lem:high}. In case~2 take the Turing jump
of $\tau$ for $a$ and use full projection.

Consider finite positions after complete rounds played against
$\tau$, including the empty position. Keep only those in which
the two outputs are initial segments of $a$ and $b$, respectively.
There is such a position at which, for every move by player I,
the reply prescribed by $\tau$ leaves at least one output
incompatible with its target. Otherwise the least available
extension at each round would produce $(a,b)$ and defeat $\tau$.
Fix this position, the next witness bit and the
first unused bit of $a$. Given any nonempty prefix of the unused
part of $a$, play it from that position with the fixed witness
bit. The reply modulo two must be the opposite of the next bit
of $a$ after that prefix. Start with the fixed one-bit prefix.
At each step query $\tau$ from the same position with the
current prefix and the fixed witness bit. Append the complement
of the reply bit to the prefix without advancing the play. The position and the two
fixed bits are finite data, so this computes $a$ from $\tau$,
a contradiction.

Now fix a winning strategy $h$ for I and let II play the
successive bits of $y$. The outputs are continuous: finitely
many rounds determine any prescribed number of bits.
At the first different reply the histories so far, including
I's current string, agree. Hence that reply separates the two
values of $a$ at the same position. The assertion
\[
                 \forall y\ R(a_h(y),b_h(y))
\]
is $\Pi^1_2(h,p)$: the outputs are recursive in $h,y$ and
the quantifier over $y$ joins the leading universal block.
Thus if $h$ was obtained in the inner universe, Shoenfield
absoluteness \cite[Theorem~8F.10(i)]{Mos} gives the assertion
in $V$ with the same $h,p$. The continuity and first-disagreement
arguments apply to all external inputs.
\end{proof}

\begin{theorem}[Local antichains]\label{thm:local}
Suppose $T$ implies $\Det(\Delta^1_2)$.
If $V\models\Det(\bS^1_2)$, then for each $t\in S_T$ and
each basic neighborhood $U$ of $t$ there is a continuous injection
\[
           f:2^\omega\longrightarrow U\cap S_T,\qquad f(0^\omega)=t,
\]
whose values are pairwise incomparable.
If $\Det(\bS^1_2)$ holds instead in a transitive inner universe
$N$ of $\ZF+\DC$ with all ordinals, the same conclusion holds
in $V$ for every $t$ with a good code $b\in N$ such that
$t=t_{Y_b}$.
\end{theorem}

\begin{proof}
Work first in the universe satisfying $\Det(\bS^1_2)$.
Take any finite requirements as in Lemma~\ref{lem:high} that
admit a good code, allowing the empty list. Let $R(a,b)$ say
that $G_T(b)$ holds, $a=a_b$ and all the requirements hold.
This relation is lightface $\Pi^1_2$ and its first projection
contains a real that is not lightface $\Delta^1_3$. By case~1
of Lemma~\ref{lem:game} with a recursive parameter, we obtain
a continuous family of pairs with distinct first coordinates.
Reading the theories from the codes is continuous, and distinct
first coordinates give incomparable theories. By compactness
the resulting map is a homeomorphism onto a perfect antichain.

Let $a_*$ be the sequence of lightface $\Sigma^1_3$ answers
determined by $t$. At step $n$ keep the finite conditions
of $U$, the first $n$ bits of $t$ and a finite
prefix of $a_*$ extending past all previously chosen disagreement
positions. The theory $t$ still meets these requirements. By
Lemma~\ref{lem:high} we can therefore obtain an answer sequence
different from $a_*$. Choose a position $\ell_n$ where the
two sequences differ, and require the new sequence's bit at
$\ell_n$. Apply the preceding construction
to obtain a block of theories. The game for this block uses only finitely many prescribed
bits of the theory and the answer sequence. Thus it needs no
real parameter for $t$. If II could win,
case~1 in the proof of Lemma~\ref{lem:game} would give II
a lightface $\Delta^1_3$ winning strategy.

Map the cylinder $0^n1\,{}^\frown 2^\omega$ onto the $n$th block
by using the remaining input bits, and send the zero sequence to
$t$. Every theory in the $n$th block agrees with $t$ on the first
$n$ bits, so the map is continuous at $0^\omega$. The answer
sequences for this block differ from $a_*$ at $\ell_n$, whereas
those for every later block agree with $a_*$ at that position.
Dependent choice suffices for the successive choices.

In the inner-universe case the prescribed code is in $N$.
Theorem~\ref{thm:decode} gives the same $t$ there, and the finite
conditions defining $U$ are available there as well. Make the
successive choices in $N$. In $V$ evaluate each resulting
strategy on \emph{all} inputs. By the last part of
Lemma~\ref{lem:game} the expanded blocks still meet the same
finite requirements. In $V$ we again map each cylinder onto the
corresponding expanded block and send $0^\omega$ to $t$.
\end{proof}

Even without a determinacy hypothesis on $V$, if $T$ implies
$\Det(\Delta^1_2)$, every $t\in S_T$ lies on a countably infinite
antichain in $S_T$ inside each basic neighborhood of $t$. Indeed, Lemma~\ref{lem:high} gives infinitely many possible
answer sequences in this neighborhood. In $V$, start with $t$
and successively choose coded theories there whose answer
sequences differ from all those already chosen.
For each pair, translate a distinguishing $\Sigma^1_3$ sentence
and its negation as in Section~\ref{sec:setting}. The resulting
two $\Sigma_2$ sentences rule out inclusion in~either~direction.

In the first case of Theorem~\ref{thm:local} one good code
in $V$ suffices to obtain a perfect antichain, and in the
second case one good code in $N$ suffices. Given such a code, we obtain in $V$ a continuous
injection from $2^\omega$ into $S_T$. Together with the inclusion
$S_T\subseteq 2^\omega$, this gives
\begin{equation}\label{eq:size}
                           |S_T|=2^{\aleph_0}.
\end{equation} When formed as a set, the full
spectrum lies between $S_T$ and $2^\omega$ and therefore has
the same cardinality. This gives no local conclusion at a
theory without a coded representative.

\subsection{Fixing the first uncountable ordinal}\label{sec:height}
For a countable ordinal $\delta$ put
\[
       S_T(\delta)=\{t_{Y_b}:G_T(b),\ \omega_1^{Y_b}=\delta\}.
\]
The restriction is on the witnessing model. We do not assume
that its first uncountable ordinal can be recovered from its
theory. To test the restriction we use a real $u$ coding a
well-order of type $\delta$. For case~1 of Lemma~\ref{lem:game}
we need a projection containing a point outside $\Delta^1_3(u)$.
Lemma~\ref{lem:high} gives only an unrelativized bound. We use fourth-level answers and choose the code $u$ for
$\delta$ after fixing the witnessing model.

Write $a_4(X)$ for the answers of $X$ to an effective enumeration
of the lightface $\Sigma^1_4$ sentences. As with $a_b$, we can
read $a_4(Y_b)$ both from the code and from the theory.

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:ordinalcode}
Assume projective determinacy in $V$. Let $X\in\K_T$ with
$X\models\Det(\bD^1_2)$. For each ordinal $\delta$ countable
in $V$ there is a real $u$ coding a well-order of type $\delta$
on a subset of $\omega$ such that $a_4(X)\notin\Delta^1_3(u)$.
\end{lemma}

\begin{proof}
We use the following consequence of the proof of
\cite[Theorem~2.1]{Kec}, under projective determinacy in $V$.
If a lightface $\Pi^1_3$ set $P$ contains a real that is
$\Delta^1_3$ relative to \emph{every} code of some countable
ordinal, then $P$ contains a lightface $\Delta^1_3$ real.
In the final equivalence in that proof, set $n=1$ and
take $P'(x,z)$ to mean $x\in P$. The predicate ignores its
second argument, so we may take $z$ recursive. For our application it suffices to obtain \emph{some}
lightface $\Delta^1_3$ member of $P$, not necessarily the
original one. For well-order codes we use Kechris's convention
\cite[Sections~1 and~2]{Kec}: the field may be any subset of
$\omega$. Coding an integer sequence by its graph preserves
its Turing degree.

We construct a lightface $\Pi^1_2$ set $K$ with no lightface
$\Delta^1_3$ member. We then find a member of $K$ recursive in
$a_4(X)$. To
define $K$, list all pairs of lightface $\Pi^1_3$ predicates on
the integers in the form
\[
       A_i(e,n)\ \longleftrightarrow\ \forall u_i\,R_i(e,n,u_i)
                  \qquad (i=0,1),
\]
where $u_i\in\omega^\omega$ and each $R_i$ is lightface
$\Sigma^1_2$. To do this, use \cite[Theorem~3F.6]{Mos} with
integer parameters, pair two indices into $e$ and separate off
the leading universal real quantifier.
At $n=e$ form the payoffs $E_i(e,u_0,u_1)$ as in the proof of
Theorem~\ref{thm:uniform}(2), uniformizing the available choices
of $i$ by \cite[Theorem~4E.4]{Mos}. Here there is no available choice when both
$R_i(e,e,u_i)$ fail. The $E_i$ are disjoint, each implies $R_i(e,e,u_i)$,
and their union is the union of those two relations.
These facts hold on all plays in $X$ by Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos} applied to each play.

\Needspace{8\baselineskip}

A member of $K$ codes a binary real $y$ and, for each $e$, one
of the following two witnesses:
\begin{enumerate}
\item a pair $(u_0,u_1)$ with both $R_i(e,e,u_i)$ false;
\item a strategy for player $1-y(e)$ with no compatible play
satisfying $E_{y(e)}$, where player $i$ writes $u_{1-i}$.
\end{enumerate}
In (1) both tests are $\Pi^1_2$. In (2) the strategy is supplied,
so we need only check legality and exclude a compatible play
satisfying the indicated $\Sigma^1_2$ predicate. Thus $K$ is
lightface $\Pi^1_2$: the index $e$ can be included in the
universal real challenge.

Work in $X$. For each $e$, if (1) is possible, use such a pair
and set $y(e)=0$. Otherwise the payoffs are complementary.
By determinacy there is a winning strategy, giving (2) when
$y(e)$ is the \emph{losing} side. Countable choice in $X$
combines the data for all $e$, so~$K^X\ne\varnothing$.

Now in $V$ take any member of $K$ and let $y$ be its binary
sequence. If $y$ were lightface $\Delta^1_3$, we could take an
index $e$ such that $A_i(e,n)$ defines $y(n)=i$ for both $i$.
At $n=e$ the predicate for $y(e)$ holds, ruling out (1).
As in Theorem~\ref{thm:uniform}(2), player $y(e)$ can force
$E_{y(e)}$ by playing a fixed counterexample to the other
predicate. Playing against the strategy in (2) gives a
contradiction as well. Since $y$ is recursive in the code,
no member of $K$ is lightface $\Delta^1_3$.

In $X$ apply the basis theorem \cite[Theorem~6C.6]{Mos} with
$n=1$, viewing $K$ as lightface $\Sigma^1_4$ by dummy
quantification. We obtain $w\in K^X$ that is lightface
$\Delta^1_4$ in $X$. Fix a lightface $\Sigma^1_4$ definition
of its bits there. In $V$, to compute a bit of $w$, substitute the corresponding
numeral into this definition and read the answer of $X$ from
$a_4(X)$. Thus $w$ is recursive in $a_4(X)$. Only $w\in K$ needs to pass to $V$, and this is absolute
by \cite[Theorem~8F.10(i)]{Mos}.

If $a_4(X)$ were $\Delta^1_3(u)$ for every code $u$ of
$\delta$, this same $w$ would be $\Delta^1_3(u)$ for each such
$u$, by the closure used in Lemma~\ref{lem:high}.
Apply the opening observation to $K$, which is in particular
lightface $\Pi^1_3$. It would have a lightface $\Delta^1_3$
member, contrary to the preceding~argument.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:height}
Suppose $V$ satisfies projective determinacy and $T$ implies
$\Det(\bD^1_2)$. For every countable $\delta$, every
$t\in S_T(\delta)$ and every basic neighborhood $U$ of $t$,
there is a perfect antichain in $U\cap S_T(\delta)$ containing $t$.
\end{corollary}

\begin{proof}
For a good code $b$, use the fixed recursive enumeration
of addresses in the zero table. Take the first address that
satisfies the definition of the first uncountable ordinal.
It exists by the witness clause, and its empty support puts
its rank below $c_0$.
By the low-rank collapse in Theorem~\ref{thm:decode}, all its
predecessors have representatives with support in $\omega$.
Enumerate these addresses by integers, retaining the first
representative of each equality class. The tests for membership
in the ordinal, equality and order are all table queries. The resulting presentation of $\omega_1^{Y_b}$ is
arithmetical in $b$. In particular, this ordinal is countable
in $V$. For any code
$u$ of $\delta$ we can now require the ordinal to equal $\delta$
by including an isomorphism with the order coded by $u$ among
the witnesses. We never require $u\in Y_b$.

Fix finitely many bit requirements on the theory and the
fourth-level answers. Suppose a good code $b$ with
$\omega_1^{Y_b}=\delta$ meets these requirements. Apply
Lemma~\ref{lem:ordinalcode} to $Y_b$ and $\delta$ to choose $u$.
Let the second coordinate of $R(a,b')$ code a pair $(c,h)$.
Require that $c$ be a good code, that $h$ be an isomorphism
from the presentation for $c$ to the order coded by $u$, and
that $a=a_4(Y_c)$. Impose the finite conditions on $t_{Y_c}$
and $a$. All tests apart from $G_T(c)$ are
arithmetical in the data, so $R$ is $\Pi^1_2(u)$.
Its first projection contains $a_4(Y_b)\notin\Delta^1_3(u)$.
Case~1 of Lemma~\ref{lem:game} gives a continuous family with
distinct fourth-level answers. By Section~\ref{sec:setting}
the resulting theories are pairwise incomparable.

We can now use the construction in the proof of
Theorem~\ref{thm:local}, with $a_4$ in place of the third-level
projection. At each step the finite requirements still met by
$t$ admit a perfect block as above. Choose a theory in that block whose fourth-level answers
differ from those of $t$. At one position of disagreement,
require the answer given by the chosen theory. These stronger conditions
are still realizable in the slice. Apply the block construction
again, choosing $u$ afresh if necessary. As before, map each cylinder onto its new block and send
$0^\omega$ to $t$. The image is a perfect antichain in
$U\cap S_T(\delta)$ containing $t$.
\end{proof}

\section{Diagrams over a prescribed rank}\label{sec:base}

To prescribe two reals at once we will control the first rank
over which a diagram fails to exist. We start with a diagram
over a chosen rank and name every element of that rank.
Using these names, we construct a model in which the chosen
rank is unchanged but admits no diagram. Once the truth values of sentences encode the two reals,
we can return to integer labels. The new code need only
preserve those truth values.

Work in a universe $N$ of $\ZF+\DC$. In this section $V_\alpha$
without a superscript means the rank computed in the universe
making the test. Take $D=N_\alpha$, $\alpha\ge\omega$.

\subsection{A single existential test}
\begin{definition}\label{def:base}
Let $E_T(D,\nu)$ assert that $\nu$ is an ordinal and that there
are a nonempty set $S$ and tables of the form used in
Definition~\ref{def:good}, now with addresses
\[
           d,\qquad \check x\ (x\in D),\qquad c_i\ (i<n),
           \qquad u_{s,a}\ (s\subseteq n,\ a\in S).
\]
The names $d$ and $\check x$ have empty support. Increasing
injections move positions, leaving the labels in $S$ fixed.
Impose conditions~1 and~2 of Definition~\ref{def:good} and the
following two~requirements.
\begin{enumerate}
\item The tables say that $d$ is a cumulative rank of height at
least $\omega$. Its members modulo equality are exactly the
distinct names $\check x$ with the actual membership relation on $D$.
\item The raw addresses with finite supports in $\nu$ admit an
ordinal ranking. It is constant on equivalent addresses and
strictly decreases from a point to a member. Relations are read on finite supports.
\end{enumerate}
Write $b$ for the sequence of tables. We call $(S,b)$ a
\emph{diagram over $D$} if it passes this test at some
uncountable $\nu$. Uncountability is not part of $E_T(D,\nu)$.
\end{definition}

\Needspace{7\baselineskip}
\begin{lemma}\label{lem:exist}
$E_T(D,\nu)$ is $\Sigma_1$ in the displayed parameters. Fix a label set $S$ and tables $b$ satisfying all the
requirements except possibly the ranking condition.
A ranking exists at some uncountable ordinal if and only if the
quotient is well-founded at every ordinal.
In particular, if two transitive universes of $\ZF+\DC$ have
all ordinals and contain $D,S,b$, they agree on whether
$(S,b)$ is a diagram over $D$.
\end{lemma}

\begin{proof}
To express $E_T(D,\nu)$, first check that $\nu$ is an ordinal. In one existential block supply
the nonempty label set $S$, the tables, an ordinal ranking
of the raw addresses on $\nu$ and an ordinal bound on the ranks. Include $\omega$ and the domains of finite strings,
supports, addresses, assignments and relabelings.
Such string domains can be
verified by bounded tests: at length zero require just the empty
string, and at the next length require all extensions by one letter
and no other strings. Finite subsets are ranges of strings.
The domain of finite strings of integers also bounds the
computation records used to check formula codes and each finite
stage of the axiom enumeration. Quantify over the supplied domains
for the compositional clauses and the comparisons of tails.
That $d$ is a rank is a table entry. To check that its members
are exhausted by the names $\check x$, range over the addresses
and over $x\in D$. Finally, check that the supplied ranking is constant on
equivalent addresses and decreases strictly from a point
to a member. All these tests~are~bounded.

Fix the labels and tables. Suppose a ranking exists at an
uncountable $\nu$. If a quotient at any ordinal is ill-founded,
pull a nonempty subset without a minimal element back to the
addresses. Use $\DC$ to obtain a descending sequence, since $S$
need not be well-orderable. The union of the finite supports
has countable order type. Use a single order embedding of this union into $\nu$ to
move all the supports, leaving the labels from $S$ fixed. Each membership comparison uses only
the order on a finite union of supports, so the moved sequence
still descends. This contradicts the supplied ranking. Conversely, suppose the quotient is well-founded at every
ordinal. For any uncountable $\nu$, rank the quotient at $\nu$
by recursion and pull the ranks back to the addresses. For fixed $D,S,b$ the
set relations at each ordinal agree between the two universes.
Their well-foundedness is absolute as in the proof of
Theorem~\ref{thm:decode}. Thus the two universes agree on whether $(S,b)$ is a diagram
over $D$, even if they use different uncountable ordinals.
\end{proof}

Write $E_T(D)$ for the assertion that a diagram over $D$
exists. By Lemma~\ref{lem:exist}, for any ordinal $\nu$ uncountable
in the universe making the test, $E_T(D)$ is equivalent to
$E_T(D,\nu)$. For the ranks of height at least $\omega$, define
\begin{align*}
 \Psi_T&:\quad \exists\alpha\ge\omega\ \exists\nu\
     [\nu\text{ is an uncountable ordinal }\land
                       \neg E_T(V_\alpha,\nu)],\\
 \mathcal E_T&:\quad \neg\Psi_T .
\end{align*}
Here and below $\alpha$ in such a test is an ordinal. Thus
$\mathcal E_T$ says that diagrams exist over all ranks from
$\omega$ on. We call the least failure height, when it exists,
the \emph{first failure}.

The sentence $\Psi_T$ asserts only that some failure occurs.
It is $\Sigma_2$. Supply $\omega,\alpha,\nu$ and the hierarchy
$(H_\xi:\xi\le\alpha)$ in the existential block. Bounded tests
check the initial and limit stages and that each member of
$H_{\xi+1}$ is a subset of $H_\xi$. For the converse inclusion
use the hierarchy test in the proof of
\cite[Lemma~2]{HW}, $(2)\Rightarrow(1)$: for an arbitrary $w$
check
\[
       \forall\xi<\alpha\;
           (w\subseteq H_\xi\ \longrightarrow\ w\in H_{\xi+1}).
\]
The quantifier over $w$ belongs to the universal block. The
same block excludes an injection of $\nu$ into $\omega$ and,
by Lemma~\ref{lem:exist}, any witness to $E_T(H_\alpha,\nu)$.

\subsection{Minimization}
\begin{proposition}\label{prop:min}
Let $D=N_\alpha$ with $\alpha\ge\omega$, and suppose
$N\models E_T(D)$. Some diagram over $D$ in $N$ yields a transitive class
$Y\subseteq N$ containing all ordinals. This class is definable
in $N$ from $D$ and the diagram, and
\[
               Y\models T,\qquad Y_\alpha=D,\qquad
               Y\models\neg E_T(D).
\]
In particular $Y\subsetneq N$.
\end{proposition}

\begin{proof}
Work in $N$. For each diagram over $D$, apply the low-rank
collapse construction in the proof of Theorem~\ref{thm:decode}.
Lemma~\ref{lem:exist} gives well-foundedness at every ordinal.
For each ordinal $i$ we take the quotient of the addresses
with support in $i+\omega$ and table rank below $c_i$.
We do not choose representatives from the label set. As in the proof of Theorem~\ref{thm:decode},
any two collapses assign the same value to an address present
in both low parts. Taking the union of the collapse images
over all ordinals $i$ gives a definable transitive class
containing all ordinals and satisfying $T$.
The designated rank $d$ is transitive in the tables. Hence every
predecessor of a name $\check x$ is represented by another name.
By induction on membership, the collapse sends each
$\check x$ to $x$ and hence sends $d$ to $D$.
The class recognizes $D$ as a rank. The height of this rank is
$D\cap\Ord=\alpha$.

For such a diagram let $h_D(S,b)$ be the ordinal denoted by $c_0$.
It can be computed as the order type of the members of $c_0$ in
the quotient indexed by $\omega$: all these values have rank below
$c_0$, so moving the tail loses none of them. Thus the two universes in
Lemma~\ref{lem:exist} compute the same value of $h_D(S,b)$
for a common diagram $(S,b)$ over $D$.

In $N$, let $\gamma$ be any value attained by $h_D$ on a
diagram over $D$. By separation on $\gamma+1$, the attained
values at most $\gamma$ form a nonempty set. Its least member
$h$ is the minimum over all diagrams, so no well-ordering of
the diagrams is needed. Choose a diagram attaining $h$ and
let $Y$ be the class it yields.

Suppose $Y\models E_T(D)$. In $Y$ let $h'$ be the minimum
over its own diagrams. For our fixed $T$, this ordinal is
uniquely definable in $Y$ from $D$. The existential clause
in the zero table with parameter $d$ therefore supplies an
empty-support address for $h'$. Only the ordinal, not a diagram
attaining it, has to be uniquely definable. The rank bound at
$c_0$ gives $h'<h$. But any
diagram in $Y$ attaining $h'$ is also a diagram in $N$ by
Lemma~\ref{lem:exist}, with the same value $h'$ by the
order-type computation above. This contradicts minimality in
$N$. Thus $Y$ and $N$ disagree about $E_T(D)$, so $Y\subsetneq N$.
\end{proof}

\subsection{Compression and reflection}
For the chains in Section~\ref{sec:chains}, we need ranks
satisfying $T$ that reflect $\Sigma_1$ statements with parameters.
For each rank we use, we also need a coded class model with
the same parameter-free theory.

\begin{definition}\label{def:reflect}
Write $G(\beta)$ in the current universe $W$ if $\beta>\omega+\omega$
is a limit ordinal and, for $K=W_\beta$,
\begin{enumerate}
\item $K\models T$ and $K\prec_{\Sigma_1}W$, allowing parameters
from $K$;
\item some real $b$ in $W$ satisfies $G_T(b)$ there, and its
zero table $b_0$ agrees with $K$ on every parameter-free
first-order sentence.
\end{enumerate}
Let $Q_T$ assert that such $\beta$ are unbounded in the ordinals.
\end{definition}

Both clauses of $G(\beta)$ are first-order. Comparison with $W$
uses only partial truth for $\Sigma_1$ formulas. The test on
\emph{all} sentences compares the bits of $b_0$ with satisfaction
in the set structure $K$. Thus $Q_T$ is a single sentence. We
use the subscript in $G_T(b)$ to distinguish the real-code test
from the rank test $G(\beta)$.

\begin{proposition}\label{prop:compress}
Let $Y$ be the class obtained from any diagram in $N$ over
$D=N_\alpha$. There is a good code $b'\in N$ whose zero table
gives the same sentence answers as the diagram.
If $\alpha>\omega+\omega$,
then $Y\models Q_T$ and the zero table of $b'$ affirms $Q_T$.
\end{proposition}

\begin{proof}
\emph{Reducing the label set.}
Work in $N$. An address in the $\ell$-position table is a \emph{prototype}
of arity $\ell$ if its support is all of $\ell$. Every address
comes from a prototype by the increasing enumeration of its
support. For instance, $u_{s,a}$ comes from $u_{|s|,a}$.
Fix $a_0\in S$. Keep $d$, $c_0$ and the prototype
$u_{\ell,a_0}$ for each $\ell<\omega$.
Enumerate these prototypes. At each stage, form all finite tuples
by relabeling the prototypes retained so far. In each of the
given tables, consider all affirmative answers to existential
formulas on these tuples. For each such answer, choose a witnessing address $v$ in
the same table. Add the prototype of $v$, using exactly the
support of $v$. There are countably
many requests, so countable choice suffices for one stage.
Use $\DC$ for $\omega$ stages, keeping an enumeration as part
of each state. Every finite tuple from the union is available
at some stage.

Enumerate the retained prototypes of each arity with repetitions.
Use the $m$th prototype of arity $|s|$ relabeled onto $s$ to
interpret $u_{s,m}$; keep the distinguished ordinals. Pull back
the answers along this relabeling. Exact supports preserve
the rank and tail conditions, and closure under witnesses
gives the existential clause. A descending sequence would
yield one in the original diagram, contrary to
Lemma~\ref{lem:exist}. Thus we have a good code $b'\in N$
with the original sentence answers. This procedure does not
require retaining a name for every member of $D$ and does not
guarantee that the new collapse preserves $D$.

\smallskip\noindent\emph{Elementary ranks before compression.}
Let $d_i$ be the value of $c_i$ in the original class $Y$.
For a nonzero limit ordinal $\mu$ put $\tau=\sup_{i<\mu}d_i$.
We claim, one formula at a time, that
\begin{equation}\label{eq:limit}
                              Y_\tau\prec Y .
\end{equation}
Addresses supported below $\mu$ give precisely $Y_\tau$.
One inclusion uses a later index below $\mu$ as rank bound.
Conversely, take an address whose value has rank below $\tau$.
Choose $i<\mu$ so that this rank is below $d_i$ and move the
tail of the support after $i$ into $(i,\mu)$. For a finite tuple of parameters so represented,
any true existential assertion has a witness in the table
on the union of their supports. This proves \eqref{eq:limit}
for each formula.

To obtain the uniform $\Sigma_1$ comparison in
Definition~\ref{def:reflect}, work in $N$ with set structures.
By the finite-support argument in the proof of
Theorem~\ref{thm:decode}, the restricted tables give the
satisfaction relation of $Y_\tau$. In particular, $Y_\tau$
satisfies $T$, and for any two such heights $\tau<\tau'$ we
have $Y_\tau\prec Y_{\tau'}$. The heights are unbounded since
the $d_i$ are strictly increasing. Thus any witness in $Y$ to a
$\Sigma_1$ formula with parameters in $Y_\tau$ lies in some
higher $Y_{\tau'}$. Bounded absoluteness and the set comparison
bring the assertion down to $Y_\tau$; the reverse direction
uses transitivity. This argument needs no full truth predicate for $Y$.

The proof of Proposition~\ref{prop:min} gives $Y_\alpha=N_\alpha$
for every diagram over $D$, before any minimization.
When $\alpha>\omega+\omega$, it follows that $\R^Y=\R^N$. Thus the code $b'$ constructed in $N$ belongs to
$Y$ and passes the test there by Theorem~\ref{thm:decode}.
Each of the ranks $Y_\tau$ constructed above agrees with
the original diagram, and hence with $b'_0$, on all
parameter-free sentences. Satisfaction for these set
structures is absolute between $N$ and $Y$. Hence each such
$\tau>\omega+\omega$ satisfies $G(\tau)$ in $Y$. Since $Y$
contains all ordinals, this gives $Y\models Q_T$ without
requiring $Y$ to contain the original diagram. The zero
table of $b'$ also affirms $Q_T$ because compression preserves
sentence answers.
\end{proof}

\section{Simultaneous realization}\label{sec:joint}

We encode two definitions from ordinal parameters in a single
ordinal $\xi$. In Lemma~\ref{lem:place} we construct a model
that recovers $\xi$ from the rank $D$ of its first failure.
In that model, $\xi$ is the order type of the ordinals
$\gamma$ in $D$ above $\omega_1^D$ for which
$V_\gamma^D\prec_{\Sigma_2}D$. We use the enumeration of finite
tuples of ordinals from Section~\ref{sec:columns}. In the tuple indexed by $\xi$, the
entries after the first encode one definition. The first entry
indexes another tuple, whose entries after the first encode
the other definition. We can vary the first entry of this
second tuple to place the first failure arbitrarily high before
compression, without changing either definition.

\subsection{Placing the first failure}
Assume for now that $N$ is a transitive universe of
$\ZF+\DC+\mathcal E_T$ with all ordinals. We do not require
$N\models T$. In $N$ let
\[
      \mathcal C=\{\alpha>\omega_1^N:N_\alpha\prec_{\Sigma_2}N\},
\]
with parameters from the rank. This class is definable by
partial truth. To see that it is unbounded, let $\mathrm{Wit}(e,p,u)$
say that the tuple $u$ witnesses the $\Sigma_1$ or $\Sigma_2$
formula with syntax code $e$ at the parameter tuple $p$, as in
Section~\ref{sec:setting}. Arbitrarily high ranks in $N$ reflect both
$\mathrm{Wit}(e,p,u)$ and $\exists u\,\mathrm{Wit}(e,p,u)$
\cite[Theorem~IV.7.4]{Kunen}. We may take a limit rank, as
in the proof of \cite[Theorem~IV.7.5]{Kunen}. The rank is closed under finite
tuples. Suppose an instance with parameters in this rank is true
in $N$. Reflection of $\exists u\,\mathrm{Wit}(e,p,u)$ gives
a tuple $u$ in the rank, and reflection of $\mathrm{Wit}(e,p,u)$
shows that this tuple is a witness in $N$.
This gives $\Sigma_1$ correctness by bounded absoluteness.
Hence the $\Pi_1$ matrices agree for all proposed witnesses in
the rank, giving $\Sigma_2$ correctness. Enumerate $\mathcal C$ in increasing order by ordinal
recursion, starting at index $0$.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:place}
Let $\alpha$ be the $\xi$th member of $\mathcal C$ and put
$D=N_\alpha$. Among the diagrams over $D$ in $N$, take any
that minimizes the value of $c_0$, as in the proof of
Proposition~\ref{prop:min}. The resulting class $Y$ has first
failure $\alpha$, and in $Y$ we have
\begin{equation}\label{eq:index}
 \operatorname{ot}\{\gamma<\alpha:
       \gamma>\omega_1^D,\ V_\gamma^D\prec_{\Sigma_2}D\}=\xi .
\end{equation}
Moreover $Y\models Q_T$.
\end{lemma}

\begin{proof}
Put $\nu=\omega_1^N\in D$. For $\omega\le\gamma<\alpha$,
the hypothesis $N\models\mathcal E_T$ supplies a diagram over
$N_\gamma$ in $N$. Thus
$E_T(N_\gamma,\nu)$ holds in $N$ and is $\Sigma_1$ by
Lemma~\ref{lem:exist}. Both $N_\gamma$ and $\nu$ belong to $D$, so $\Sigma_1$
correctness gives a witness in $D$. Since $Y_\alpha=D$, we have $Y_\gamma=N_\gamma$,
and the same witness passes the bounded tests in $Y$.
Also $\nu$ remains uncountable in $Y$ since $Y\subseteq N$.
Thus in $Y$ each such $Y_\gamma$ admits a diagram, whereas
$D$ admits none by minimization.

As in Section~\ref{sec:base}, we test countability of an
ordinal by asking whether it admits an injection into $\omega$.
By $\Sigma_1$ correctness, $D$ and $N$ agree on this test for
every ordinal at most $\nu$. Hence $\omega_1^D=\nu$. For $\nu<\gamma<\alpha$,
$N_\gamma\prec_{\Sigma_2}D$ is equivalent to
$N_\gamma\prec_{\Sigma_2}N$, since $D$ and $N$ agree on all
$\Sigma_2$ formulas with parameters from $N_\gamma$. Thus in $N$ the set in \eqref{eq:index} is $\mathcal C\cap\alpha$,
of order type $\xi$. Since $Y$ and $N$ compute the same
satisfaction relations for $D$ and the ranks below it, $Y$
obtains the same set and order type. This gives the index without claiming that
$D\prec_{\Sigma_2}Y$. Since $\alpha>\omega+\omega$,
Proposition~\ref{prop:compress} gives $Y\models Q_T$.
\end{proof}

\subsection{Two lists of questions}\label{sec:columns}
Use the following fixed enumeration of finite tuples of ordinals.
Put the empty tuple first and order nonempty tuples by maximum,
then length, then lexicographically. The tuples with maximum
at most $\zeta$, together with the empty tuple, form a
well-ordered initial segment that is a set. It contains the
singletons $\langle\gamma\rangle$ for $\gamma\le\zeta$ in that
order, so it contains the tuple of index $\zeta$ (starting at
zero). In particular, no entry exceeds the index of its tuple.

Now work in any candidate with first failure $\alpha$ and put
$D=V_\alpha$ there. We do not assume that $D$ satisfies $\ZF$.
Use the same formula for the first uncountable ordinal as in
\eqref{eq:index}. If it does not define a unique ordinal in $D$,
return two empty reals. Otherwise, interpret each $V_\gamma^D$ for $\gamma<\alpha$
as the candidate's own rank at height $\gamma$, here and in
the decoding below. Compute the order type on the left of
\eqref{eq:index}. Call this ordinal $\zeta$ and decode it as a finite
tuple. For the first column, check whether the tuple has the form
\begin{equation}\label{eq:tuple}
                  \langle t,\rho,e,\delta_0,\ldots,\delta_{m-1}\rangle .
\end{equation}
Ignore $t$ in \eqref{eq:tuple} and read the unique real
defined over $V_\rho^D$ by formula number $e$ with the indicated
ordinal parameters. Require $\rho<\alpha$, $\omega\in V_\rho^D$,
each $\delta_i<\rho$, and the appropriate syntax and uniqueness.

For the \emph{second column}, use the first entry $t$ if present,
even if the first column failed its checks.
Decode $t$ as $\langle p,\rho',e',\vec\delta'\rangle$ and apply
the same rule, ignoring $p$. If data are missing or a check fails in one column, return
the empty real for that column.

Let $L_T^0(r)$ mean that a first failure exists and the first
column returns $r$. Let $L_T(r,s)$ mean
that there is a first failure and the two computations return $r$ and $s$,
respectively.
With no failure neither relation has a value.
Define the following sentences for \mbox{$n\in\omega$ and $i=0,1$}:
\begin{align}
 \theta_{n,i}&:\quad\exists r\ [L_T^0(r)\land r(n)=i],\notag\\
 \eta_{n,i}&:\quad\exists r,s\ [L_T(r,s)\land s(n)=i].\label{eq:tests}
\end{align}
A theory reads $r$ in the first column if it affirms
$\theta_{n,r(n)}$
for every $n$, and similarly for the second column. We write
$S_T[r]$ for the set of theories in $S_T$ that read $r$ in
the~first~column.

\begin{lemma}\label{lem:syntax}
Both $L_T^0$ and $L_T$ are single-valued and have pure
$\Sigma_2$ definitions.
The two lists in \eqref{eq:tests} are effective lists of pairs
of mutually exclusive parameter-free $\Sigma_2$ sentences.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:exist}, the failure heights do not depend on
which uncountable $\nu$ we use. If any exist, the least one is
unique. Both computations there are deterministic, including
their defaults. Thus $L_T^0(r)\longleftrightarrow\exists s\,L_T(r,s)$.
In particular the second computation neither changes the first
questions nor restricts their domain. We describe the quantifier
blocks, retaining $\alpha$ as part of the existential data for
later use. Supply $\alpha$, an uncountable ordinal $\nu$, the
hierarchy through $\alpha$ as for $\Psi_T$ in
Section~\ref{sec:base}, and a set of witnesses for the earlier
tests $E_T(V_\gamma,\nu)$, $\omega\le\gamma<\alpha$.
For each earlier height require at least one witness in this set,
allowing several for the same height. Collection in $\ZF$
gives such a set by bounding the least possible ranks. No simultaneous
choice of diagrams is required.

Also supply the satisfaction tables for the set structures, with
their finite assignment domains. The compositional clauses now
use bounded quantifiers. If $D$ has no unique first uncountable
ordinal, check that the required outputs are empty. Otherwise
check the set of heights in \eqref{eq:index} in both directions
and provide its order
isomorphism with $\zeta$. To decode $\zeta$, use the finite strings from $\zeta+1$,
as in Lemma~\ref{lem:exist}. By the bound at the start of
this subsection, these include the tuple of index $\zeta$
and all its predecessors. Supply an order isomorphism from
the predecessors of the proposed tuple onto $\zeta$. For $L_T$
also check the decoding of $t$ whenever the first tuple has
a leading entry, even if the rest of that tuple is malformed.
Existence, uniqueness and the default cases are bounded checks
on the supplied data.

The universal block rules out missing subsets in the hierarchy,
an injection of $\nu$ into $\omega$, and a witness to
$E_T(D,\nu)$. These are the only remaining unbounded tests.
For fixed $n$ and $i$, introduce the numerals as in the proof
of Corollary~\ref{cor:common}. Quantify the outputs in the
existential block and test the required bit in the bounded
matrix. This gives \eqref{eq:tests} effectively. Neither
sign requires negating a $\Sigma_2$ sentence.
\end{proof}

\Needspace{14\baselineskip}
\subsection{From ordinal-definable pairs to all pairs}
\begin{theorem}[Joint realization]\label{thm:joint}
Let $N$ be transitive with all ordinals and suppose
\[
              N\models\ZF+\DC+\mathcal E_T+\Det(\bD^1_2).
\]
For every $r,s\in\R^N$ there is a good code $b\in\R^N$ whose
interpretation $M=Y_b$ in $V$ is a subclass of $N$ containing
both $r$ and $s$, and for this $M$ we have
\begin{equation}\label{eq:joint}
               M\models T+\Psi_T+Q_T,\qquad M\models L_T(r,s).
\end{equation}
If we omit $\Det(\bD^1_2)$, the conclusion still holds whenever
$r$ and $s$ are both ordinal \mbox{definable in $N$}.
\end{theorem}

\begin{proof}
First work in $N$ and suppose that $r$ and $s$ are ordinal
definable there. Fix defining formulas with indices $e,e'$ and
ordinal parameters $\vec\delta,\vec\delta'$, respectively.
By reflection \cite[Theorem~IV.7.4]{Kunen}, take ranks
$N_\rho,N_{\rho'}$ containing $\omega,r,s$ and all these
parameters, in which the respective definitions still single out
$r$ and $s$. Choose an ordinal $p$ above $\rho$, $\rho'$ and any prescribed
lower bound. Form in succession
\[
       t=\operatorname{index}\langle p,\rho',e',\vec\delta'\rangle,
 \qquad \xi=\operatorname{index}\langle t,\rho,e,\vec\delta\rangle .
\]
The $\xi$th member $\alpha$ of $\mathcal C$ satisfies
$\alpha\ge\xi\ge t\ge p$. Both definitions thus refer to ranks
strictly below the common rank $D=N_\alpha$. By
Lemma~\ref{lem:place}, the minimizing class $Y$ has first failure
$\alpha$ and recovers $\xi$ by \eqref{eq:index}. In particular,
$Y\models\Psi_T$, and the lemma also gives $Y\models Q_T$.
By the proof of Proposition~\ref{prop:min}, $Y_\alpha=D$.
Hence the two ranks used for the definitions are unchanged,
and the computations of Section~\ref{sec:columns} return
$r$ and $s$ in $Y$. Still~in~$N$, apply Proposition~\ref{prop:compress} to the
diagram that produced $Y$. The resulting good code $b$ retains the answers to
$\Psi_T$, $Q_T$ and every question in \eqref{eq:tests}.
Thus $H_T(r,s,b)$, where
\begin{equation}\label{eq:H}
\begin{split}
 H_T(r,s,b)\ \longleftrightarrow\ {}&
       G_T(b)\land b_0(\Psi_T)=b_0(Q_T)=1\\
   &{}\land\forall n\
       [b_0(\theta_{n,r(n)})=b_0(\eta_{n,s(n)})=1].
\end{split}
\end{equation}
The prescribed height matters only before compression:
\eqref{eq:H} does not require the first failure of $Y_b$ to
occur at $\alpha$.

Now in $N$ consider the set of omitted pairs
\[
                   \{r\oplus s:\neg\exists b\ H_T(r,s,b)\}.
\]
The tests added to $G_T$ in \eqref{eq:H} are arithmetical.
Since $G_T$ is lightface $\Pi^1_2$ by Theorem~\ref{thm:decode},
so is $H_T$. The omission set is therefore lightface
$\Pi^1_3$, even as a subset of Baire space: the
restriction to binary sequences is arithmetical. A dummy
existential real puts the set in lightface $\Sigma^1_4$.
If it were nonempty, $\Det(\bD^1_2)$ in $N$ would give it a
lightface $\Delta^1_4$ member by the basis theorem
\cite[Theorem~6C.6]{Mos} with $n=1$ and no real parameter.
The bit definition of this member singles out a unique subset
of the integers without real parameters. Its even and odd parts are therefore ordinal definable in $N$.
The preceding construction gives a code in $N$ for this pair,
contradicting its omission.

In either case take $b\in\R^N$ with $H_T(r,s,b)$ in $N$
for the given pair. By Theorem~\ref{thm:decode} the code
defines the same model $M=Y_b$ of $T$ in $N$ and $V$, so
$M\subseteq N$. By \eqref{eq:zero}, $M\models\Psi_T+Q_T$.
Since $M$ has a first failure, the rules of
Section~\ref{sec:columns}, including their defaults, give
$r',s'\in M$ with $M\models L_T(r',s')$.
By Lemma~\ref{lem:syntax} this pair is unique. For each $n$, \eqref{eq:H} and \eqref{eq:zero} give
$M\models\theta_{n,r(n)}\land\eta_{n,s(n)}$.
By \eqref{eq:tests}, $r'(n)=r(n)$ and $s'(n)=s(n)$. Hence $r,s\in M$ and \eqref{eq:joint} holds.
\end{proof}

Under the full hypotheses of Theorem~\ref{thm:joint}, if
$\R^N=\R^V$, each external pair is realized \emph{in full} in
some model. In contrast, a proper subset of
$2^\omega\times 2^\omega$ can have the cardinality in
\eqref{eq:size} and still realize every finite pattern. For example,
the set of pairs whose first coordinate is eventually zero has
size continuum and meets every basic open set, but omits every
pair whose first coordinate is constantly one.

\subsection{Choosing a realizing theory}\label{sec:selection}
Throughout this subsection let $T=T_*$. With no first failure,
neither $\theta_{n,0}$ nor $\theta_{n,1}$ is true for any $n$.
If the first computation returns the empty real, $\theta_{n,0}$
is true for every $n$. Looking only at $\theta_{n,1}$ gives the
zero sequence in both cases. We therefore define
\[
 S^+=\{t\in S_T:\ulcorner\Psi_T\urcorner\in t\},\qquad
 \pi(t)(n)=t(\ulcorner\theta_{n,1}\urcorner)\quad(t\in S^+),
\]
where the corner quotes denote the first index of a sentence
in the enumeration of Section~\ref{sec:setting}.
Write $\widehat\pi$ for the same coordinate map on all of $2^\omega$.
It is computable by the effectiveness of the first list.
In any candidate with theory $t\in S^+$, the sentence $\Psi_T$
guarantees a first failure. Each computation therefore returns
a real, possibly the default. By Lemma~\ref{lem:syntax}, the
answers recorded in $t$ determine both reals uniquely.

\begin{proposition}\label{prop:selection}
A single Turing procedure computes the sharp $r^\#$ of
$r=\pi(t)$ from any $t\in S^+$. In particular, $t\notin L[r]$.
For every real $z$ and every $\Sigma^1_2(z)$ subset $P$ of
$2^\omega$ contained in $S^+$,
\[
                    \pi[P]\cap\{r:z\in L[r]\}=\varnothing .
\]

Assume now the full hypotheses of Theorem~\ref{thm:joint}
and $\R^N=\R^V$. Then $\pi:S^+\to 2^\omega$ is onto and has
no Borel right inverse. Nor is there a Borel function assigning
to each pair $(r,s)$ a theory in $S_T$ reading $r,s$ in the two
columns.
\end{proposition}

\begin{proof}
Take $X=Y_b$ with $t=t_X$. Since $t\in S^+$, the first
computation in $X$ returns a real. Its bits are given by
\eqref{eq:tests}, so this real is $r=\pi(t)$ and $r\in X$.

Work in $X$. By (J) take an elementary embedding $k:V_\beta\to D$ into a
transitive set, with uncountable critical point $\delta$ and
$k(\delta)>\beta>\delta+\omega$.
The proof of Keisler's theorem \cite[Theorem~5.6]{Kan}
applies to this rank embedding. The bound on $\beta$ puts
every subset of $\delta$ in the domain of $k$, as well as
every sequence of such subsets indexed by an ordinal below
$\delta$. Thus the relative complements and intersections
in that proof belong to the domain, and $k$ fixes the
indices of the sequences. Since $\delta\in k(\delta)$, we
obtain, without using choice in $X$, a nonprincipal
$\delta$-complete ultrafilter on $\delta$:
\[
                 \{A\subseteq\delta:\delta\in k(A)\}.
\]

As in \cite[Section~8H]{Mos}, $x^\#$ is the characteristic
function of the set of G\"odel numbers of formulas in the
remarkable character for $x$. In $X$, Silver's result
\cite[Corollary~8H.4]{Mos} gives a remarkable character for $r$,
and \cite[Theorem~8H.5]{Mos} gives its uniqueness. By Solovay's theorem
\cite[Theorem~8H.6]{Mos}, the relation $\operatorname{Sharp}(x,y)$
asserting that $x^\#$ exists and $y=x^\#$ is lightface
$\Pi^1_2$, and $x^\#\notin L[x]$ whenever it exists.
Let $y$ be the real that $X$ computes as $r^\#$. Apply
Shoenfield absoluteness \cite[Theorem~8F.10(i)]{Mos} to
$\operatorname{Sharp}(r,y)$ with $r$ and $y$ fixed. Thus in~$V$ we have $y=r^\#$.

For the $n$th bit ask whether
\[
       \exists x,y\ [L_T^0(x)\land\operatorname{Sharp}(x,y)
                                      \land y(n)=1].
\]
Combine Lemma~\ref{lem:syntax} with the translation of
Section~\ref{sec:setting}. For the formula $\operatorname{Sharp}(x,y)$
include a set $R$ of reals among the existential witnesses and
use the universal block to check that $R$ contains every real. With $\bar n$ inserted this gives a
parameter-free $\Sigma_2$ sentence effectively in $n$. Its answer
in $t$ is $r^\#(n)$. Since $L[r]$ is closed under Turing
reducibility and $r^\#\notin L[r]$, we have $t\notin L[r]$.

\Needspace{6\baselineskip}
Now suppose $z\in L[r]$ and $r\in\pi[P]$. Fix a
$\Sigma^1_2$ formula $\varphi(t,z)$ defining $P$. The assertion
\[
                 \exists t\ [\varphi(t,z)\land\widehat\pi(t)=r]
\]
is $\Sigma^1_2(z,r)$: it makes no test for membership in $S^+$.
The inner model $L[r]$ contains both parameters, so the
assertion holds there by Shoenfield absoluteness
\cite[Theorem~8F.10(i)]{Mos}. Fix a witness
$t$ there and apply absoluteness again, now with $t$ as an
additional parameter. In $V$ we obtain $t\in P\subseteq S^+$ and
$\pi(t)=\widehat\pi(t)=r$. The first part of the proof now gives
$t\notin L[r]$, contradicting our choice of $t$.

Under the additional hypotheses,
Theorem~\ref{thm:joint} applied to $(r,0^\omega)$ gives
surjectivity. Suppose $g$ is a Borel right inverse. View $g$
as a map from $2^\omega$ to $2^\omega$. Its graph is Borel,
hence analytic (see the proof of \cite[Theorem~1G.1]{Mos}).
Its range $P\subseteq S^+$ is therefore analytic by projection
\cite[Theorem~1E.2]{Mos}. By \cite[Theorem~3E.4]{Mos}, $P$ is $\Sigma^1_1(z)$ for some
real $z$ (code the integer sequence parameter by its graph).
In particular $P$ is $\Sigma^1_2(z)$.
Since $z\in L[z]$, we have $z\notin\pi[P]$, whereas
$\pi(g(z))=z$. A Borel choice for pairs would give just such
a right inverse by fixing the second real at $0^\omega$.
\end{proof}

Under the same hypotheses, no Borel function chooses witnessing
codes for all first coordinates, nor does one choose them for
all pairs. Composing either function with the continuous
zero-table projection of Definition~\ref{def:spectrum}
would give a Borel choice of theories, contrary to
Proposition~\ref{prop:selection}.

Under the surjectivity hypotheses of Proposition~\ref{prop:selection},
however, we can choose both codes and theories continuously on
some perfect set of first coordinates. We first check the
determinacy hypothesis of Lemma~\ref{lem:game}. In $N$, use
$\mathcal E_{T_*}$ at
$D=N_{\omega+\omega}$. Proposition~\ref{prop:min} gives
$Y\subseteq N$ with $Y\models T_*$ and $Y_{\omega+\omega}=D$.
Thus $Y$ and $N$ have the same reals. The~two~models agree on projective payoffs with real parameters,
and on plays and strategies for integer games. Since $Y\models\ADR$, the reduction in
Section~\ref{sec:setting} gives a winning strategy in $Y$
for each such projective game on the integers. It still wins
in $N$, which has no additional plays.
In particular $N\models\Det(\bS^1_2)$.

By the proof of Theorem~\ref{thm:joint}, the $\Pi^1_2$ relation
$H_T(r,0^\omega,b)$ has full first projection in $N$. Apply
case~2 of Lemma~\ref{lem:game} there. In $V$ we obtain a continuous
map $y\mapsto(r_y,b_y)$ on $2^\omega$ with $H_T(r_y,0^\omega,b_y)$
and with $y\mapsto r_y$ injective. By compactness the latter
map is a homeomorphism onto a perfect set. On that set the
choice $r_y\mapsto b_y$ is continuous. Reading the zero table
gives a continuous section $r_y\mapsto t_{Y_{b_y}}$, since
\eqref{eq:H} ensures that $t_{Y_{b_y}}\in S^+$ and
$\pi(t_{Y_{b_y}})=r_y$.

\section{Chains in a fixed fiber and the inclusion order}\label{sec:chains}

We return to a general $T$. First we realize well-orders in
a single fiber. In Section~\ref{sec:order} we show, without the
realization hypotheses, that every chain in the full spectrum
is a countable well-order.

Fix the real $r$ to be read in the first column. For the second column take the real $x\oplus z$,
where $x$ codes a well-order $<_x$ on a nonempty subset $D_x$ of
$\omega$. The even bits specify the order of the chain. Consider two chains whose theories read $x\oplus z$ and
$x\oplus z'$, respectively, in the second column. If these
reals differ at an odd position $n$, one chain consists of
theories affirming $\eta_{n,0}$ and the other of theories
affirming $\eta_{n,1}$. Since the two sentences are
mutually exclusive by Lemma~\ref{lem:syntax}, every theory on
one chain is incomparable with every theory on the other. Write $\lambda=\operatorname{ot}(D_x,<_x)$ and
let $k_i$ be the element in position $i<\lambda$.

\Needspace{14\baselineskip}
\begin{theorem}[Fixed fiber]\label{thm:chain}
Assume the full hypotheses of Theorem~\ref{thm:joint}. Fix
$r,x\in\R^N$ as above. For each $z\in\R^N$ there is a chain of
type $\lambda$ in $S_T[r]$, strictly increasing under inclusion,
in which every theory reads $x\oplus z$ in the second column.

If in addition $N\models\Det(\bS^1_2)$, there is in $V$ a
continuous injection
\[
          y\longmapsto(t^y_k:k\in D_x)
              \quad\text{from }2^\omega\text{ into }(S_T[r])^{D_x}
\]
in the product topology. Each tuple is strictly increasing along
$<_x$, and $t^y_k$ and $t^{y'}_l$ are incomparable whenever
$y\ne y'$, for all $k,l\in D_x$.
\end{theorem}

\subsection{The ranks in a single model}
To prove Theorem~\ref{thm:chain}, fix $z\in\R^N$ and take
$M$ from \eqref{eq:joint} for the pair $(r,x\oplus z)$. Splitting the
second real in $M$ gives $x,z\in M$. The order $(D_x,<_x)$ is
well-founded in $M$, and its isomorphism in $M$ with an ordinal
is still an isomorphism in $V$. Thus $M$ computes $\lambda$
correctly. Let $\alpha$ be the first failure in $M$. Inside $M$,
for $i<\lambda$ let $\beta_i$ be the least $\beta>\alpha+\omega$
satisfying $G(\beta)$ and exceeding all $\beta_l$ with $l<i$.
Put $K_i=M_{\beta_i}$.
Since $M\models Q_T$, the ordinals satisfying $G$ are unbounded.
Ordinal recursion therefore defines the sequence of heights
without choosing a code for each height. We have $K_i\models T$ and
$K_i\prec_{\Sigma_1}M$.

Since $\beta_i>\omega+\omega$, $K_i$ has all the reals of $M$.
The two models therefore recognize the same real codes for
well-orders and compute the same order types. In particular
$\omega_1^M=\omega_1^{K_i}\in K_i$. For $\omega\le\gamma\le\alpha$
we also have $M_\gamma\in K_i$. By Lemma~\ref{lem:exist} the
test $E_T(M_\gamma,\omega_1^M)$ is $\Sigma_1$, so $K_i$ and
$M$ agree on it. Consequently $\alpha$ is also the first
failure in $K_i$. The rules of Section~\ref{sec:columns}
use the same $M_\alpha$ and lower ranks in both models,
with the same satisfaction relations. When the rules call
for the order type in \eqref{eq:index}, both models compute
the same ordinal. Each decoding then uses the same initial
segment of the tuple order. Thus each computation gives the same real in $K_i$ as in
$M$, even when the~default~applies.

The two models also agree on $G(\gamma)$ for $\gamma<\beta_i$.
It suffices to consider limit ordinals $\gamma>\omega+\omega$.
Both models use the same set structure $M_\gamma$ and its
satisfaction relation. They also quantify over the same reals
in testing $G_T(b)$ and comparing the zero table with that
structure. For the remaining comparison, $K_i$ and $M$ agree on all
$\Sigma_1$ formulas with parameters from $M_\gamma$. Hence
\[
       M_\gamma\prec_{\Sigma_1}K_i
       \quad\Longleftrightarrow\quad M_\gamma\prec_{\Sigma_1}M .
\] Since each $\beta_l$ was chosen least at its stage,
the qualifying heights above $\alpha+\omega$ in $K_i$ are
exactly the $\beta_l$ for $l<i$.

For $i<j$ we have $K_i\prec_{\Sigma_1}K_j$ since both ranks
are $\Sigma_1$-correct in $M$. Suppose $K_i$ satisfies
$\exists\vec u\,\forall\vec v\,\delta(\vec u,\vec v)$ with
$\delta$ bounded. Fix witnesses $\vec u$ in $K_i$. A
counterexample in $K_j$ would make
$\exists\vec v\,\neg\delta(\vec u,\vec v)$ true already in
$K_i$. Thus the entire parameter-free $\Sigma_2$ theory of
$K_i$ is included in that of $K_j$. For strict inclusion we ask whether there is a strictly
increasing sequence of qualifying heights above $\alpha+\omega$
of length $i+1$. We will express
this by a $\Sigma_2$ sentence true in $K_j$ and false in $K_i$.

\subsection{Counting through an endpoint}
As in Section~\ref{sec:height}, a well-order code records its
field, even for a one-point order. We write $<_x$ for the
strict part. We will use $k=k_i$ to count through position $i$.
For each $k\in\omega$ let $\sigma_k$ say the following:
\begin{quote}
There is a first failure $\alpha$, and the two computations
at $\alpha$ return a pair of reals.
The even bits of the second real code a well-order whose
domain contains $k$. There is a strictly increasing map from
its initial segment up to and including $k$ into the ordinals
$\beta>\alpha+\omega$ satisfying $G(\beta)$.
\end{quote}
Only the numeral for $k$ is inserted. The sentence decodes $x$; it takes no real parameter.

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:position}
The sentences $\sigma_k$ have parameter-free $\Sigma_2$ forms
effective in $k$. For all $i,j<\lambda$,
\begin{equation}\label{eq:pos}
                     K_j\models\sigma_{k_i}\quad
                           \Longleftrightarrow\quad i<j .
\end{equation}
\end{lemma}

\begin{proof}
In the existential block include the first-failure and decoding
data from the proof of Lemma~\ref{lem:syntax}, an isomorphism of the decoded order
with an ordinal and the proposed increasing map. Include the sequence $(\alpha+n:n<\omega)$ and its
supremum $\alpha+\omega$.
Since the source segment ends at $k$, it suffices to supply
the hierarchy through the image of $k$, as in
Section~\ref{sec:base}. Require each image ordinal to be a
limit above $\alpha+\omega$. Supply a satisfaction table for each image rank and use
it to check every axiom in the enumeration of $T$.
For the second clause of Definition~\ref{def:reflect}, compare
sentence answers using these tables. By Theorem~\ref{thm:decode}
the test $G_T(b)$ is projective. As in Section~\ref{sec:setting}, bound the number quantifiers
by $\omega$ and the real quantifiers by a set $R$ of reals,
requiring in the universal block that $R$ contain every real.
For each image rank the existential quantifier over codes
is now bounded by $R$. We need no sequence of chosen codes.

For $\Sigma_1$ correctness, rule out the following counterexample.
For some tuple of parameters in an image rank, that rank denies
an existential formula with bounded matrix although a witness
exists in the model evaluating $\sigma_k$. Given such a witness, take a transitive set containing it
and the parameter tuple. By bounded absoluteness, the matrix
holds in this set, as recorded in its satisfaction table. Quantify universally over the formula number and all these data.
With these data and the image rank's satisfaction table
supplied earlier, the test for a counterexample is bounded. Conversely, a witness in the image rank remains a witness in
the evaluating model by transitivity and bounded absoluteness. Hence one universal block suffices, including the
hierarchy checks.

By agreement on $G$ below $\beta_j$ and the minimality of
each chosen height, the qualifying heights in $K_j$ above
$\alpha+\omega$ are exactly the $\beta_l$ for $l<j$. Thus
the target, viewed from outside $K_j$, has order type $j$.
The segment through $k_i$ has type $i+1$, so an embedding
requires $i+1\le j$. Conversely, if $i<j$, then $\beta_i\in K_j$.
In $K_j$ form the set of qualifying heights above $\alpha+\omega$
up to and including $\beta_i$. Both this set and the source
segment have order type $i+1$ in $K_j$, since their order types
are absolute. Their order isomorphism in $K_j$ supplies the
required map. This proves \eqref{eq:pos}.
\end{proof}

For example, if $\lambda=\omega+1$, then $K_\omega$ affirms
$\sigma_{k_n}$ for every finite $n$ but denies $\sigma_{k_\omega}$.
Without the endpoint, the segment before $k_i$ would already
fit in $K_i$, even for limit $i$. Indeed, this segment has type
$i$ in $K_i$. Consider the qualifying heights above $\alpha+\omega$ in
$K_i$. For each $l<i$, $\beta_l$ is the unique such height
whose predecessors among these heights have order type $l$. Replacement in $K_i$ thus gives the map
$k_l\mapsto\beta_l$ for $l<i$.

\subsection{Returning to full height}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:chain}]
For the fixed $z\in\R^N$, take the parameter-free $\Sigma_2$
theories of the structures $K_i$ in order of increasing $i$. Each belongs to $S_T$: by
$G(\beta_i)$ in $M$ there is a good code in $M$ whose zero
table agrees with $K_i$ on all sentences. By
Theorem~\ref{thm:decode} the same code in $V$ gives a candidate
with these answers. No choice of a sequence of codes is needed
to define the chain.

By \eqref{eq:tests} all these theories read $r$ in the first
column and $x\oplus z$ in the second.
This does not require a coded representative to have its first
failure at the original height $\alpha$. For $i<j$ we proved
inclusion, and \eqref{eq:pos} makes it strict:
$\sigma_{k_i}$ holds in $K_j$ but not in $K_i$. If $z$ and $z'$ differ at $n$, the separation argument at the
start of this section applies at position~$2n+1$.

For the perfect family let a real $B$ code an array
$(b_k:k\in D_x)$ by $b_k(n)=B(\langle k,n\rangle)$,
using a fixed recursive pairing function. With $r,x$ fixed, let $R(z,B)$ require the following:
\begin{enumerate}
\item each $b_k$ passes $G_T$ and its zero table affirms $\Psi_T$
and the bits for $r,x\oplus z$;
\item the table of $b_l$ affirms $\sigma_k$ exactly when $k<_x l$,
for $k,l\in D_x$;
\item for $k<_x l$, every $\varphi_e$ affirmed by the table of
$b_k$ is affirmed by that of $b_l$.
\end{enumerate}
All tests except $G_T$ are arithmetical, and a universal
real in the test for $G_T$ can also specify the coordinate $k$.
Thus $R$ is $\Pi^1_2(r,x)$.

To see that $R$ has full first projection in $N$, fix any
$z\in\R^N$. The proof of Theorem~\ref{thm:joint} gives in $N$ a
code for $M$ realizing $(r,x\oplus z)$. Work in $N$ with
this interpretation and form the ranks $K_i$ as above.
For each $i<\lambda$ there is a good code in $M$ agreeing with
$K_i$ on all sentences. By Theorem~\ref{thm:decode} it is also
a good code in $N$. Since $D_x\subseteq\omega$, countable choice in $N$ gives an
array $(b_k:k\in D_x)$ in which $b_{k_i}$ is such a code
for $K_i$ whenever $i<\lambda$. The resulting
array satisfies (1)--(3). This proves full projection without
choosing arrays simultaneously for all $z$.

Now apply case~2 of Lemma~\ref{lem:game} in $N$, using
$\Det(\bS^1_2)$. In $V$ we obtain a continuous map
$y\mapsto(z_y,B_y)$ with $R(z_y,B_y)$ and with $y\mapsto z_y$
injective. To recover the chain from $B_y$, we use only $R(z_y,B_y)$.
The array need not be one of the witnesses in $N$ used to
prove full projection. For each
$k\in D_x$, condition (1) gives a good code in $V$ at position
$k$ of $B_y$. By \eqref{eq:zero}, its zero table gives a
theory $t^y_k\in S_T$ that reads $r$ in the first column and
$x\oplus z_y$ in the second.
For $k<_x l$,
(3) gives $t^y_k\subseteq t^y_l$, and by (2) only the latter
of these two theories affirms $\sigma_k$.
For $y\ne y'$ take $n$ with $z_y(n)\ne z_{y'}(n)$.
Condition (1) gives opposite answers on the two chains
to the pair $\eta_{2n+1,0},\eta_{2n+1,1}$. Hence $t^y_k$ and $t^{y'}_l$ are
incomparable for every $k,l\in D_x$.
Since $D_x$ is nonempty, this also proves injectivity of the
map to tuples. For each $k$, the zero-table projection of
Definition~\ref{def:spectrum} makes $y\mapsto t^y_k$ continuous.
Thus the tuple map is continuous in the product topology and
has perfect image by compactness.
\end{proof}

\Needspace{7\baselineskip}
\begin{corollary}\label{cor:cut}
Assume the hypotheses for the perfect family in
Theorem~\ref{thm:chain} and fix $r\in\R^N$. Let
\[
  A=\{t\in S_T[r]:\exists b\,
              [G_T(b)\land t=t_{Y_b}\land b_0(Q_T)=1]\}.
\]
Thus membership in $A$ requires at least one code for $t$
whose full zero table affirms $Q_T$.
Both $A$ and $S_T[r]\setminus A$ contain a perfect antichain
of theories.
\end{corollary}

\begin{proof}
For $A$, fix $r$ and let $s$ vary. The relation $H_T(r,s,b)$
is $\Pi^1_2(r)$ in $(s,b)$ and has full first projection in
$N$ by the proof of Theorem~\ref{thm:joint}. Apply
case~2 of Lemma~\ref{lem:game} in $N$. Its conclusion for
external inputs gives in $V$ a continuous map
$y\mapsto(s_y,b_y)$ on $2^\omega$ with $H_T(r,s_y,b_y)$
and $y\mapsto s_y$ injective. Reading the zero tables gives
a continuous map to $A$: the table of $b_y$ affirms $Q_T$
by \eqref{eq:H}.
If $s_y$ and $s_{y'}$ differ at $n$, the mutually exclusive
sentences $\eta_{n,0}$ and $\eta_{n,1}$ separate the two
theories in both directions. Thus the image is a perfect antichain.

For $S_T[r]\setminus A$ use chains of length one. Let $\rho$ assert that there is a first failure
$\alpha$ and that $G(\beta)$ holds for some $\beta>\alpha+\omega$.
The proof of Lemma~\ref{lem:position} gives a parameter-free
$\Sigma_2$ form for $\rho$: keep the first-failure data and
the test for one qualifying height, omitting the well-order
and the increasing map.
Every $t\in A$ affirms $\rho$. Indeed, take a representative
of $t$ satisfying $Q_T$. Since $t\in S_T[r]$, this model
satisfies $\theta_{0,r(0)}$ and hence has a first failure.
By $Q_T$ it has arbitrarily large qualifying heights.

Fix a code $x$ in $N$ for a one-point order. For each $z\in\R^N$, the rank $K_0$ constructed above denies
$\rho$: it has the same first failure $\alpha$ as $M$ and sees
no qualifying height above $\alpha+\omega$. In $R(z,B)$ also require the zero table of the sole code
in $B$ to deny~$\rho$. This extra test is arithmetical. For each $z\in\R^N$, a
one-entry array obtained from $K_0$ as in the proof of
Theorem~\ref{thm:chain} passes it, so the strengthened relation
still has full first projection in $N$. Apply case~2 of Lemma~\ref{lem:game}
in $N$ to the strengthened relation, which is still
$\Pi^1_2(r,x)$. As in the proof of Theorem~\ref{thm:chain}, the distinct
$z$-values give a perfect antichain in $V$. For every input
in $(2^\omega)^V$, the output theory denies $\rho$. Since every theory in $A$ affirms $\rho$, no good code for
the output theory can affirm $Q_T$.
\end{proof}

\subsection{Least witness ranks and the tree order}\label{sec:order}
Consider the parameter-free $\Sigma_2$ theories of arbitrary
transitive models of $\ZF$. Under inclusion, every chain of
these theories is a countable well-order.
We prove this by comparing least witness ranks, without using
the two columns or any hypothesis on $N$.

For any transitive model $X$ of $\ZF$ use the enumeration of
Section~\ref{sec:setting} to form $t_X$. Uniformly in $i$,
rewrite $\varphi_i$ in the form
\[
       \widehat\varphi_i=\exists u\,\forall v\,D_i(u,v)
\]
with $D_i$ bounded. Code each finite block by
one variable, using nested ordered pairs, the entry itself for
a singleton, and the empty set for an empty block. The matrix $D_i$ requires $u$ to code a tuple of the length
of the existential block. It also requires that if $v$ codes
a tuple of the length of the universal block, then the
original matrix holds of the decoded entries. For fixed lengths the coding tests and the
extraction of entries are bounded, since the components of a
Kuratowski pair occur in its members. Thus for each original
index $i$ we have $i\in t_X$ if and only if
$X\models\widehat\varphi_i$. We keep this index $i$ when
assigning a rank to the rewritten sentence.

For $i\in t_X$ let
\[
       r_X(i)=\min\{\rank(u):u\in X,\ X\models\forall v\,D_i(u,v)\}.
\]
The ranks refer to this fixed rewriting and need not be invariant
under logical equivalence. In comparisons we put $r_X(j)=\infty$
for $j\notin t_X$ on the right only, as in the comparisons of
norms in \cite[Section~4B]{Mos}.

\begin{lemma}[Comparing witnesses]\label{lem:compare}
For $\triangleleft$ equal to $<$ or $\le$, there are
parameter-free $\Sigma_2$ sentences $C_{\triangleleft}(i,j)$,
effective in $i,j$, such that for every transitive model $X$ of $\ZF$,
\[
 X\models C_{\triangleleft}(i,j)
 \quad\Longleftrightarrow\quad
 i\in t_X\ \text{ and }\ r_X(i)\mathrel{\triangleleft} r_X(j).
\]
\end{lemma}

\begin{proof}
Work in $X$. Supply a witness $u$ for $\widehat\varphi_i$,
an ordinal $\alpha$ and the hierarchy $H_\xi=V_\xi$ through
$\alpha+1$, with $u\in H_{\alpha+1}\setminus H_\alpha$.
We need not assert that $u$ has least possible rank. To exclude
competing witnesses, supply one more set $B$ and require
\[
  \forall w\in A\ \exists z\in B\ \neg D_j(w,z),
  \qquad
  A=\begin{cases}
     H_{\alpha+1} & \text{for strict comparison},\\
     H_\alpha     & \text{for weak comparison}.
    \end{cases}
\]
This test is bounded. Check the hierarchy as for $\Psi_T$ in
Section~\ref{sec:base}. Among the hierarchy checks, only the requirement that
$H_{\xi+1}$ omit no subset of $H_\xi$ for $\xi\le\alpha$
needs an unbounded universal quantifier. It joins
$\forall v\,D_i(u,v)$ in the final universal block. All the
supplied data are existentially quantified, and $i,j$ only
determine which bounded formulas to insert.

These conditions force $i\in t_X$ and $r_X(i)\le\alpha$.
They exclude witnesses to $\widehat\varphi_j$ of rank at most
$\alpha$ in the strict case, and of rank below $\alpha$ in the
weak case. This gives the desired comparison, including when
$j\notin t_X$ by our convention on the right-hand side.

Conversely, suppose $i\in t_X$ and the comparison holds.
Take $u$ of least possible rank $\alpha$. For each $w\in A$
there is a counterexample $z$ to $\forall v\,D_j(w,v)$,
also when $j\notin t_X$. Collection in $\ZF$ gives a single
$B$ containing a counterexample for each $w$, without choosing
a function on $A$. In the weak case with $\alpha=0$ we can
take $B=\varnothing$ since $A=\varnothing$.
\end{proof}

Order the indices in $t_X$ by increasing $r_X$, allowing ties.
Let $h_X$ be the order type after identifying tied indices.
As in Section~\ref{sec:setting}, we treat each definable
class separately and use the metatheoretic convention there
when taking the full spectrum as a set.

\begin{proposition}[The inclusion order]\label{prop:order}
Let $S$ be any set of theories $t_X$ of transitive models of
$\ZF$, ordered by inclusion. The order type $h_X$ depends only
on $t_X$. Writing it as $h(t_X)$, we have
\[
                   h(t_X)=h_X<\omega_1^X .
\]
If $t_X\subsetneq t_Y$, then $t_X$ is a proper initial segment
of $t_Y$ in the order of least witness ranks in $Y$, with no
ties split, and $h(t_X)<h(t_Y)$.

Thus $S$ is a tree: the strict predecessors of each point are
well-ordered by inclusion. Every chain is well-ordered and at most countable, even
without an upper bound in $S$.

Let $\delta$ be an ordinal. If each point of a chain has a
witnessing model $X$ with $\omega_1^X\le\delta$, then the order
type of the chain is at most $\delta$. If, in addition, the chain has a greatest element,
its order type is strictly less than $\delta$.
\end{proposition}

\begin{proof}
Suppose $t_X\subseteq t_Y$. If $i,j\in t_X$ and
$r_X(i)<r_X(j)$, Lemma~\ref{lem:compare} puts the index of
$C_{<}(i,j)$ in $t_X$ and hence in $t_Y$. The same lemma
in $Y$ gives $r_Y(i)<r_Y(j)$. A tie persists by transferring
the two weak comparisons. Thus $X$ and $Y$ induce the same order, including ties, on
the old indices, even if they assign different ranks to them. In particular, equal theories
give the same $h_X$, so we can write $h(t_X)$.

In fact, from $t_X$ alone we can read the comparisons and take
the least integer in each rank class. The resulting well-order
on a subset of $\omega$ has type $h(t_X)$. This construction
also works in $X$: partial truth as in Section~\ref{sec:setting}
gives $t_X$ there, and the comparison sentences are effective.
In $X$ the representatives are well-ordered by their least
witness ranks. The isomorphism with an ordinal computed in $X$
remains an isomorphism in $V$. Hence $h(t_X)<\omega_1^X$.

For $i\in t_X$ and $j\in t_Y\setminus t_X$, the sentence
$C_{<}(i,j)$ is already true in $X$ because $j$ has no witness
there. Since $C_{<}(i,j)$ itself belongs to the fragment, its index
lies in $t_X\subseteq t_Y$. By Lemma~\ref{lem:compare} every old index
therefore precedes every new one in $Y$.
If the inclusion is strict, take a new $j$ of least rank in
$Y$. Then
\[
                     t_X=\{i:Y\models C_{<}(i,j)\}.
\]
Every old index passes this test. No new index passes it, by minimality. An index outside $t_Y$
also fails the test, since Lemma~\ref{lem:compare} requires
truth on the left. Thus the segment consists of whole rank classes and
its quotient has order type $h(t_X)$, strictly below $h(t_Y)$.
We do not assert that every initial segment is realized.

Two predecessors of the same theory are comparable, since
they are initial segments of the same order. On any chain,
even one with no upper bound in $S$, the function $h$ embeds
the chain into the ordinals. It is defined from the theories
alone, so we need not choose witnessing models along the
chain. Thus every chain is well-ordered, in particular the
strict predecessors of each point.

To see that a chain is at most countable, assign to each
nonfinal point the least integer added at its immediate
successor. That integer belongs to every later theory, so it
cannot be assigned again. Only a greatest point can remain
unassigned.

Under the stated bound on the witnessing models, $h$ embeds the
chain into $\delta$. If the chain has a greatest point, take a
witness $X$ for it with $\omega_1^X\le\delta$. The order type
of the chain is then at most $h(t_X)+1<\omega_1^X\le\delta$,
since $\omega_1^X$ is a limit ordinal.
\end{proof}

For countable $\delta$, the set $S_T(\delta)$ of
Section~\ref{sec:height} therefore contains no chain of type
$\delta+1$. In the next result we fix the real read in the first
column and allow the first uncountable ordinal to vary.

\begin{corollary}[Order types in a fixed fiber]\label{cor:types}
Assume the full hypotheses of Theorem~\ref{thm:joint} and
$\omega_1^N=\omega_1^V$. For each $r\in\R^N$, the order types
of nonempty chains in $S_T[r]$ are exactly the ordinals
$\lambda$ with $0<\lambda<\omega_1^V$.

Under the hypotheses of Theorem~\ref{main:d}, the same
classification holds in every fiber $S_{T_*}[r]$ with
$r\in 2^\omega$.
\end{corollary}

\begin{proof}
Proposition~\ref{prop:order} makes every nonempty chain in
either fiber a countable well-order. For the converse in the first case, let
$0<\lambda<\omega_1^V=\omega_1^N$. In $N$ take a code for a
well-order of type $\lambda$. This code
has the same order type in $V$. For $r\in\R^N$ and $z=0^\omega$
the first part of Theorem~\ref{thm:chain} gives the required
chain. In the second case Theorem~\ref{main:d}, derived from
Theorem~\ref{thm:chain} in Section~\ref{sec:application}, gives
a perfect family of chains of type $\lambda$ for every
$r\in 2^\omega$ and every $0<\lambda<\omega_1^V$.
\end{proof}

\section{Realizing the hypotheses}\label{sec:application}

For the upper bound in Theorem~\ref{thm:uniform}(1) one good
code suffices. For joint realization, Theorem~\ref{thm:joint} assumes
$N\models\mathcal E_T$: for every $\alpha\ge\omega$ there
is a diagram in $N$ over $N_\alpha$. We give a criterion for this supply of
diagrams before treating $T_*$.

\subsection{From small hulls to diagrams}\label{sec:supply}
We use the following form of the weak L\"owenheim--Skolem property
\cite[Definition~1.1(1)]{Usuba}. In $N$, an uncountable cardinal
$\lambda$ is \emph{weakly LS} if for $\gamma<\lambda\le\beta$
and $p\in N_\beta$ there is a $K\prec N_\beta$ with $p\in K$,
$N_\gamma\subseteq K$, and transitive collapse in $N_\lambda$.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:supply}
Suppose $N$ is a definable transitive inner model of $\ZF$ with
all ordinals. Assume:
\begin{enumerate}
\item $N$ is closed under countable sequences in $V$;
\item there are unboundedly many ordinals that are weakly LS cardinals in $N$;
\item for unboundedly many cardinals $\kappa$ measurable in $V$,
we have $N_\kappa\models T$.
\end{enumerate}
Then $N\models\DC+\mathcal E_T$ and $\R^N=\R^V$.
\end{theorem}

\begin{proof}
Every real is in $N$ by countable closure. Given in $N$ a
serial relation on a nonempty set, take a sequence in $V$
following the relation. Countable closure puts it in $N$,
giving $\DC$ there. Fix any $\alpha\ge\omega$. Choose a
weakly LS $\lambda>\alpha+\omega$ in $N$, then a measurable
$\kappa>\lambda$ as in the third hypothesis. Put
\[
                D=N_\alpha,\qquad S=N_\lambda,\qquad M=N_\kappa.
\]
In $V$, proceeding by induction on $|a|$ for finite
$a\subseteq\kappa$, we construct sets $H_a\in N$ with
\begin{equation}\label{eq:small}
 \begin{gathered}
 H_a\prec M,\qquad \operatorname{coll}(H_a)\in N_\lambda,\\
 D\cup\{D\}\cup a\cup\bigcup_{c\subsetneq a}H_c\ \subseteq\ H_a ,
 \end{gathered}
\end{equation}
where $\operatorname{coll}$ denotes the transitive collapse.
For a fixed size we choose the $H_a$ simultaneously in $V$,
among subsets of $M$. Only the individual hulls must be in $N$.

To choose $H_a$, work in $N$. Since $D$ and the finitely many collapses
$\operatorname{coll}(H_c)$ for $c\subsetneq a$ belong to
$N_\lambda$, take $\gamma<\lambda$ with all of them in $N_\gamma$.
Choose a limit $\beta\ge\lambda$ large enough that $N_\beta$
contains a tuple listing $M$, its satisfaction relation, the
entries of $a$ and the inverse collapse maps for the $H_c$
with $c\subsetneq a$.
The weak LS property gives $K\prec N_\beta$ containing the
tuple, with $N_\gamma\subseteq K$ and
$\operatorname{coll}(K)\in N_\lambda$. Each entry of the tuple
belongs to $K$ by elementarity. Put $H_a=K\cap M$.
For $c\subsetneq a$, the domain $\operatorname{coll}(H_c)$
of the inverse collapse map is a subset of $N_\gamma$,
so each of its elements lies in $K$. Evaluating that map in $K$ gives $H_c\subseteq K$,
hence $H_c\subseteq K\cap M=H_a$.
If an existential formula with parameters in $H_a$ holds in
$M$, then $N_\beta$ sees from the satisfaction relation of $M$
that some element of $M$ witnesses it.
By elementarity there is such a witness in $K\cap M$.
Thus $H_a\prec M$. Since $M$ is transitive and $M\in K$, the collapse of $K$
sends $M$ to $\operatorname{coll}(K\cap M)=\operatorname{coll}(H_a)$.
This value belongs to $\operatorname{coll}(K)$ and hence to
$N_\lambda$.
This proves \eqref{eq:small}, also for $a=\varnothing$.

For each $a$ the inverse collapse maps
$\operatorname{coll}(H_a)\subseteq S$ onto $H_a$.
Extend it to $e_a:S\to H_a$ by giving it the value
$\varnothing\in D\subseteq H_a$ off its domain. Each $e_a$ belongs
to $N$, though the family is formed in $V$. For $a=\{\xi_0<\cdots<\xi_{n-1}\}$ evaluate the
addresses of Definition~\ref{def:base} in $M$ by
\[
      d=D,\quad \check x=x,\quad c_i=\xi_i,\quad
      u_{s,t}=e_{\{\xi_j:j\in s\}}(t).
\]
The full-support addresses exhaust $H_a$, and all other
addresses have values there by \eqref{eq:small}. Thus every
affirmative existential answer has a witness in the same
table. We have $D=M_\alpha$, and its members are named
exactly by the $\check x$ modulo equality. Each table belongs
to $N$ since it uses only finitely many internal maps and set
satisfaction.

In $V$, as in the proof of Proposition~\ref{prop:one},
$\kappa$ is inaccessible and we may take a normal measure on
$\kappa$. Since $S\subseteq V_\lambda$, there are fewer than
$\kappa$ questions at each length and hence, by the strong
limit property, fewer than $\kappa$ possible tables.
The value of each $u_{s,t}$ depends only on $t$ and the
subtuple on $s$, and the names $d$ and $\check x$ are constant.
Thus Lemma~\ref{lem:hom}, applied in $V$ to $M$ with these
labels, gives a measure-one set on which the tables depend
only on length and satisfy the rank and tail conditions. Each common table is one of the
tables in $N$, so countable closure puts the entire sequence
in $N$. The fixed subtuple maps give the required agreement
under relabeling.

We still need an ordinal ranking of the addresses in $N$. Interpret the
addresses on $\nu=\omega_1^N<\kappa$ using
the first $\nu$ entries of the homogeneous set. This external
evaluation embeds the quotient into $(M,\in)$, proving that
it is well-founded. The tables and the address set are in $N$,
so $N$ forms the same quotient. Every nonempty $A\in N$ that is a subset of this quotient
has a minimal element. In $N$ we can therefore rank the quotient
and pull the ranks back to the addresses. Thus $N\models E_T(D,\nu)$,
without requiring the measure or the homogeneous set to belong
to $N$. Since $\alpha$ was arbitrary, $N\models\mathcal E_T$.
\end{proof}

\subsection{The canonical model inputs}\label{sec:inputs}
For the rest of this section and for the comparison of canonical
models in Appendix~\ref{app:comparison}, we assume $\ZFC$ with a proper class of supercompact cardinals.
We also assume the following results of the Berkeley Inner Model
Theory Group in the version dated December 26, 2026 \cite{BIMT},
including their use in the transitive targets in Appendix~\ref{app:comparison}. They concern
a particular inner model, not arbitrary candidates for $T_*$.

\begin{description}
\item[Construction]
Let $N$ be the definable transitive inner model of $\ZF$
from \cite[Definitions~2.1--2.2]{BIMT}. By
\cite[Theorem~2.7]{BIMT}, the canonical subsets of each
ordinal $\eta$ are exactly its subsets in $N$. Thus we can
write the construction as
\begin{equation}\label{eq:source}
     C_\eta^N=\Pow(\eta)\cap N,\qquad
     N=\bigcup_{\eta\in\Ord}L(C_\eta^N)[F_\eta^V],
\end{equation}
where $F_\eta^V$ is the external club filter on countable subsets
of $C_\eta^N$. Write $\mathcal N=(N,\vec F^V\cap N)$ for the
expansion with the predicate on pairs $(\eta,A)$.

\item[Invariance]
Fix a supercompact $\kappa$ and a $V$-generic filter $G$ for
the countable stationary tower $\mathbb Q_{<\kappa}$. Let
$j:V\to M$ be the associated generic ultrapower embedding.
The restriction $j\restriction\Ord$ is independent of $G$
\cite[Theorem~2.3(1)]{BIMT}.
A set of ordinals $S\in V$ is canonical if and only if
$j(S)$ is independent of the choice of $G$
\cite[Theorem~2.3(2)]{BIMT}. Moreover, $\mathcal N^M=\mathcal N^{V[G]}$
\cite[Theorem~2.3(3)]{BIMT}. We~also~have
\[
        \mathcal N^{V[G]}=\mathcal N^{V[H]}
\]
for some $V$-generic $H\subseteq\operatorname{Col}(\omega,{<}\kappa)$
available in a further forcing extension of $V[G]$
\cite[Theorem~2.3(4)]{BIMT}.
Superscripts denote recomputation. This is not an assertion that
the ground model construction is unchanged by forcing.

\item[Closure and determinacy]
By \cite[Proposition~2.4]{BIMT}, $N$ is closed under external
countable sequences, and for every nonempty $B\in N$ there is
in $N$ a surjection from some $C_\eta^N$ onto $B$. For every $Y\in N$, the club filter on $[Y]^{\le\omega}$
restricts to a normal fine ultrafilter in $N$ \cite[Theorem~2.8]{BIMT}.
By \cite[Corollary~2.11]{BIMT}, $N\models\ADR$.

\item[Ultrafilters and restrictions]
By \cite[Proposition~3.1]{BIMT}, an ultrafilter $U$ on the
Boolean algebra $C_\eta^N$
belongs to $N$ if $\bigcap_n X_n\ne\varnothing$ for every
sequence $(X_n:n<\omega)$ in $V$ of members of $U$.
By \cite[Proposition~3.2]{BIMT}, the set $B_\eta^N$ of
internally countably complete ultrafilters on $\eta$ has a
well-order uniformly definable in the expanded structure
$(\mathcal N,\eta)$.

For an elementary embedding $i:V\to P$
with critical point above a supercompact $\kappa$ and $P$ closed
under sequences of length $<\kappa$, we use
$i\restriction C_\eta^N\in N$ for every $\eta$, the first
conclusion of \cite[Theorem~3.3]{BIMT}. No transfer theorem about
cardinals above an extendible is assumed.
\end{description}

We now check the ultrafilter hypotheses of
Theorem~\ref{thm:class} in $N$.
Fix $Y\in N$ and put $I_Y=[Y]^{\le\omega}$. Any nonempty
sample in $V$ has an enumeration in $N$ by countable closure,
and the empty sample belongs to both models. Thus $N$ and $V$
compute the same $I_Y$. For nonempty $Y$, the restriction of the club filter is
\[
     \mu_Y=\{A\in N:A\subseteq I_Y\text{ and }A
                \text{ contains a club trace in }V\}.
\]
For $Y=\varnothing$ we take $\mu_Y$ to be the principal ultrafilter
at the empty sample. A club trace is $C\cap I_Y$ for a club $C$ in $\Pow(Y)$.

For nonempty $Y$, a set $A\subseteq I_Y$ contains a club trace
in $V$ exactly when it contains all samples closed under
some fixed countable family of finitary operations on $Y$,
possibly including constants. Indeed, closure under a single
function on finite subsets, as in \cite[Definition~2.1.1]{Lar},
can be expressed by one operation for each arity. Conversely,
suppose $A$ contains every sample closed under such a family.
Regard $Y$ with these operations as a structure in a countable
language. If $I_Y\setminus A$ were stationary in $\Pow(Y)$, it
would contain the domain of an elementary substructure by the
characterization of stationarity in \cite[Section~2.1]{Lar}. That sample would
belong to $A$, a contradiction. For finite nonempty $Y$ one
can simply name all its elements.

For $Y=\varnothing$, countable completeness follows from
principality. For nonempty $Y$, fix in $N$ a sequence
$(A_n:n<\omega)$ of members of $\mu_Y$. In $V$ choose a
witnessing family of operations for each $A_n$. The union of
these families is countable and witnesses that $\bigcap_n A_n$
contains a club trace. Since the intersection belongs to $N$,
this proves that $\mu_Y$ is countably complete~in~$N$.

Let $(A_y:y\in Y)\in N$ be a family of members of $\mu_Y$.
Its diagonal intersection $E$ belongs to $N$ by separation.
If $E\notin\mu_Y$, then $Y$ is nonempty and $I_Y\setminus E$
is stationary in $\Pow(Y)$ in $V$. In $V$ choose for every
$s\in I_Y\setminus E$ a $y_s\in s$ with $s\notin A_{y_s}$.
By normality \cite[Lemma~2.1.4]{Lar}, some fixed $y$ works
on a stationary subfamily. This is impossible since $A_y$
contains a club trace. Thus $E\in\mu_Y$, giving the family
condition in (F) without making the choices in $N$.

To prove (R), fix $A\in N$ with $A\subseteq C_\lambda^N$.
By \eqref{eq:source} there is an $\eta$ such that, for
$Y=C_\eta^N$, we have $A\in L(Y)[F_\eta^V]$. The predicates
$F_\eta^V$ and $\mu_Y$ agree on every object of $N$, both
being false on objects that are not sets of samples.
Starting from the transitive closure of $\{Y\}$, the external
construction and the one in $N$ with predicate $\mu_Y$ give
the same set levels: satisfaction over the common structure
is absolute at successors, and limits are unions. If both constructions
start instead at the transitive set $Y$, use just the identity
map at the base in the proof of Theorem~\ref{thm:class}.
At the first successor stage the formula $x=x$ defines $Y$
as a subset of the base and gives the constant map for $Y$.

Thus $A$ belongs to $L(Y)[\mu_Y]$ as computed in $N$.
As in the proof of Theorem~\ref{thm:supply}, countable closure
alone gives $\DC$ in $N$. Also, $\ADR$ implies $\AD$ by
Section~\ref{sec:setting}.
The ultrafilters just considered supply the hypotheses of
Theorem~\ref{thm:class} in $N$, with $\mu_Y$ for the predicate
and $\mu_{C_\xi^N}$ available for every ordinal $\xi$.
The theorem gives a Boolean representation of $A$ on
$C_\lambda^N$, as required.

\subsection{The ranks that supply the diagrams}
We have verified \textup{(R)} and \textup{(F)} in $N$.
Appendix~\ref{app:comparison} supplies two further ingredients:
rank embeddings in $N$ for \textup{(J)}, and weakly LS cardinals
in $N$ for Theorem~\ref{thm:supply}.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:instance}
Under the assumptions of Section~\ref{sec:inputs}, fix two
supercompact cardinals $\kappa_0<\kappa_1$ in $V$. For every
supercompact cardinal $\kappa>\kappa_1$ in $V$,
\[
      N_\kappa\prec_{\Sigma_2}N,\qquad N_\kappa\models T_* .
\]
Moreover $N\models T_*+\mathcal E_{T_*}$ and $\R^N=\R^V$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:short}, in $V$ we have $J(\kappa)$ and also
$J(\delta)$ for unboundedly many cardinals $\delta$ in
$(\kappa_1,\kappa)$.
Apply Proposition~\ref{prop:inside} to each of these points,
using the same smaller pair $\kappa_0,\kappa_1$. Thus $J$ holds
at all these points in $N$. Varying $\kappa$ gives (J) in $N$,
completing the verification of $N\models T_*$. For the fixed
$\kappa$, apply Lemma~\ref{lem:correct} in $N$ to $J(\kappa)$.
This gives $M=N_\kappa\prec_{\Sigma_2}N$.

We next check $M\models T_*$. Since $J(\kappa)$ holds in $V$,
$\kappa$ is measurable and hence inaccessible there, as explained
just before Lemma~\ref{lem:short}. By inaccessibility, each
member of $M\subseteq V_\kappa$ has size less than $\kappa$
in $V$.
In $N$ use satisfaction for the set structure $M$ to form the
subsets and images required by separation and replacement in
$M$. Each image has size less than $\kappa$ in $V$, so external
regularity bounds the ranks of its elements below $\kappa$.
The image therefore belongs to $M$. The remaining $\ZF$ axioms
follow from transitivity and the rank construction. By countable closure, every external countable sequence of
elements of $M$ belongs to $N$. By regularity of $\kappa$
in $V$, each such sequence has rank below $\kappa$. This gives
$\DC$ in $M$. For a game on the reals with payoff in $M$, take a winning
strategy in $N$ by $\ADR$. All reals and plays in $N$, as
well as this strategy, have rank below $\kappa$ and hence
belong to $M$. The strategy therefore wins in $M$ as well,
giving $M\models\ADR$.

For $\eta<\kappa$ the sets $C_\eta$ and $B_\eta$ are the
same in $M$ and $N$. In $N$, all subsets of $\eta$, candidate
ultrafilters on $\eta$ and sequences testing their countable
completeness have rank below $\eta+\omega\cdot3<\kappa$.
The same bound covers the sample space on $C_\eta$, measures
on it, countable sequences of large sets and $C_\eta$-indexed
families used for diagonal intersections. Hence (F) holds in
$M$.

For (R), fix $\eta<\kappa$ and $A\in M$ with $A\subseteq C_\eta$.
The definition puts no rank bound on a graph representing
$A$ in $N$.
With $\eta,C_\eta,B_\eta,A$ as parameters, existence of a
representation of $A$ is $\Sigma_1$. Supply the ordinal-indexed
graph, its labels, an ordinal ranking decreasing along child
edges and a table evaluating every node at every input in
$C_\eta$. Recursion and replacement in $N$ give this table.
All checks on domains, operations and root values are bounded.
Since the four parameters belong to $M$ and have the intended
meaning there, $M\prec_{\Sigma_2}N$ reflects this existence statement
to $M$.

Finally, fix any of the indicated $J$-points $\delta<\kappa$.
It is still an uncountable cardinal in $M$. For each
$\beta$ with $\delta+\omega<\beta<\kappa$, we have
$M_\beta=N_\beta\in M$. With parameters $N_\beta,\delta,\beta$,
existence of an embedding as in (J) is $\Sigma_1$ by the proof
of Lemma~\ref{lem:correct}. For each such $\beta$, this statement holds in $N$ by
$J(\delta)$ and hence in $M$ by elementarity. As these $\delta$ are unbounded in $\kappa$,
this proves (J) in $M$.

By Proposition~\ref{prop:approx}, applied with $\kappa_0$ and
arbitrarily large supercompact cardinals, $N$ has unboundedly
many weakly LS cardinals. For every supercompact $\kappa>\kappa_1$
in $V$ we have shown that $\kappa$ is measurable in $V$ and
$N_\kappa\models T_*$. Such $\kappa$ are unbounded. Together with countable closure, these
facts give all the hypotheses of Theorem~\ref{thm:supply}.
Hence $N\models\mathcal E_{T_*}$ and $\R^N=\R^V$.
\end{proof}

\begin{proof}[Proof of Theorems A--D]
Take a set model $N_\kappa$ of $T_*$ from
Theorem~\ref{thm:instance}. Its height is measurable in $V$,
so Proposition~\ref{prop:one} gives a good code. This suffices
for the upper bound in Theorem~\ref{thm:uniform}(1). Conversely,
each candidate for $T_*$ satisfies $\ADR$ and hence
$\Det(\Delta^1_2)$ internally. Theorem~\ref{thm:uniform}(2)
gives both bit definitions, completing the proof of A.

Since $N\models\ADR$ and $\R^N=\R^V$, the same argument as
at the end of Section~\ref{sec:selection} gives projective
determinacy in $V$: the two universes agree on projective
payoffs with real parameters and on strategies and plays for
integer games. In particular $V\models\Det(\bS^1_2)$.
The ambient case of Theorem~\ref{thm:local} therefore gives C
at every coded point
and, since the coded spectrum is nonempty, also gives the
cardinality assertion of B by \eqref{eq:size}.

For joint realization in B use the two fixed lists in
\eqref{eq:tests}. In the same $N$ we have both
$\mathcal E_{T_*}$ and $\Det(\bD^1_2)$, the latter by $\ADR$.
Every external pair of reals belongs to $N$. Hence
Theorem~\ref{thm:joint} gives a single coded candidate reading
both reals in their respective columns.

Finally, fix $r\in 2^\omega$ and $0<\lambda<\omega_1^V$.
Choose a real $x$ coding a well-order of type $\lambda$.
Both $r$ and $x$ belong to $N$, which also satisfies
$\Det(\bS^1_2)$ by $\ADR$. The second part of
Theorem~\ref{thm:chain} gives in $V$ the required perfect family of chains
in $S_{T_*}[r]$, proving~D.
\end{proof}

\section{Scope and further questions}\label{sec:scope}

Does every theory in the full spectrum have a coded representative?
One code must preserve all the parameter-free $\Sigma_2$ answers
of a given candidate at once. Our first sufficient condition
concerns reflection in $V$, not in the inner model $N$ of the
preceding section.

\begin{proposition}\label{prop:full}
Suppose that for each finite $l$ there are arbitrarily large
measurable cardinals $\theta$ with $V_\theta\prec_{\Sigma_l}V$.
Let $T$ be $\ZF+\DC$ together with finitely many further sentences,
as in the case of $T_*$. Then $\mathfrak S(T)=S_T$ in the sense
of Section~\ref{sec:setting}.

More generally, fix an effective fragment $\Gamma$ of bounded
finite complexity with a uniform partial truth predicate.
For every $X\in\K_T$ there is a good code $b$ such that $X$
and $Y_b$ agree on all parameter-free sentences of $\Gamma$.
\end{proposition}

\begin{proof}
Write $X=\{a:\psi(a,p)\}$ in $V$. Consider $\psi$ and
the relativizations to this definition of $\DC$, the finitely
many additional axioms and one partial truth formula for
$\Gamma$ with a free sentence index. Choose $l$ large enough
for this finite list and then take $\theta$ as in the hypothesis
with $p\in V_\theta$. We need not have $p\in X$.
Correctness for $\psi$ gives, by transitivity~of~$X$,
\[
        M=\{a\in V_\theta:V_\theta\models\psi(a,p)\}
         =X\cap V_\theta=V_\theta^X.
\]
This set belongs to $X$. It satisfies $\ZF$ by the rank argument
in the proof of Theorem~\ref{thm:instance}: separation and
replacement use satisfaction for $M$ in $X$, and external
inaccessibility bounds the ranks in each replacement image.
Correctness for the relativized axioms gives $\DC$ and the
additional sentences in $M$. Correctness for the relativized
truth formula now gives agreement of $M$ and $X$ on $\Gamma$:
the same $\theta$ works for every integer substituted for the
free index.

The ordinal height of $M$ is $\theta$, measurable in $V$.
Proposition~\ref{prop:one} gives one good code preserving the
whole parameter-free first-order theory of $M$. Taking $\Gamma$
to be the $\Sigma_2$ fragment gives the forward inclusion, and
Theorem~\ref{thm:decode} gives the reverse.
\end{proof}

Under the hypotheses of Proposition~\ref{prop:full}, the
lightface $\Sigma^1_3$ definition of $S_T$ following
Definition~\ref{def:spectrum} also defines the full spectrum. For this equality we require agreement
with $X$ on the parameter-free $\Sigma_2$ sentences, not
identity of the models.

For $\ZF+\DC+\AD$ we can dispense with the correctness
requirement on the measurable cardinals if membership in the
candidate is $\Sigma_1$-definable in $V$ from a set parameter.
No such definition of nonmembership is needed.

\begin{proposition}[Externally $\Sigma_1$-definable candidates]\label{prop:domain}
Suppose there are arbitrarily large measurable cardinals in $V$.
Let $T_{\mathrm D}=\ZF+\DC+\AD$, where $\AD$ denotes determinacy
for games on the integers. Suppose $X\in\K_{T_{\mathrm D}}$ and
the predicate $x\in X$ is $\Sigma_1$-definable in $V$ from a set
parameter. Then there is a real $b$ such that
$G_{T_{\mathrm D}}(b)$ and $t_{Y_b}=t_X$.
\end{proposition}

\begin{proof}
Fix $a$ and a bounded formula $\theta$ such that in $V$
we have $x\in X$ if and only if $\exists w\,\theta(x,w,a)$.
For any inaccessible $\kappa$ of $V$ above $\rank(a)$, consider
$X_\kappa=X\cap V_\kappa$. It has height $\kappa$
and satisfies $\ZF$ by the rank argument in the proof of
Theorem~\ref{thm:instance}. For a serial relation on a nonempty
set in $X_\kappa$, use $\DC$ in $X$: the resulting sequence
has rank below $\kappa$ since its range lies in the given set.
Payoffs, plays and strategies in $X$ for integer games all have
rank below $\kappa$ and therefore belong to $X_\kappa$. Thus $X_\kappa\models T_{\mathrm D}$.

We first show $t_{X_\kappa}\subseteq t_X$. Use the normal
forms $\exists u\,\forall v\,D_i(u,v)$ of
Section~\ref{sec:order}. If $u\in X_\kappa$ and
$X\models\exists v\,\neg D_i(u,v)$, then by bounded absoluteness
and the definition of $X$ we have
\[
 V\models\exists v\,\exists w\,
          \bigl(\theta(v,w,a)\land\neg D_i(u,v)\bigr).
\]
Since $\kappa$ is inaccessible, $V_\kappa=H_\kappa$.
By L\'evy's theorem \cite[Section~22]{Kan},
$H_\kappa\prec_{\Sigma_1}V$.
Since $u,a\in V_\kappa$, take such $v,w$ in $V_\kappa$.
Bounded absoluteness gives $\theta(v,w,a)$ in $V$, so
$v\in X$ and hence $v\in X_\kappa$. We need not have $w\in X$.
Also $X_\kappa\models\neg D_i(u,v)$. Thus every
witness in $X_\kappa$ works in $X$.

For the reverse inclusion we choose a single height that works
for all $i\in t_X$. Use the fixed definition of $X$
and partial truth (Section~\ref{sec:setting}) to collect in
$V$ the ranks $r_X(i)$ for $i\in t_X$ by replacement.
Choose one measurable $\kappa$ above all these ranks and
$\rank(a)$. For each $i\in t_X$ a witness of least rank lies in
$X_\kappa$ and still works there by bounded absoluteness.
Hence $t_{X_\kappa}=t_X$. By Proposition~\ref{prop:one} there
is a good code $b$ with $Y_b\equiv X_\kappa$, so $t_{Y_b}=t_X$.
\end{proof}

For $T_*$, Proposition~\ref{prop:full} uses extra reflection
in $V$. The argument of Proposition~\ref{prop:domain} requires
a $\Sigma_1$ definition of membership in $X$ and would also
require the chosen rank of $X$ to satisfy all of $T_*$,
including $\ADR$ and (R), (F), (J). Theorem~\ref{thm:instance}
verifies the latter requirement at arbitrarily large measurable
heights for the particular model $N$, not for arbitrary candidates.

Under the assumptions
of Section~\ref{sec:inputs} alone, does every theory in the full
spectrum of $T_*$ have a coded representative? If $t$ is a theory
in that spectrum with no such representative, does every basic
neighborhood of $t$ contain a perfect antichain in the full
spectrum passing~through~$t$?

The chains compare parameter-free $\Sigma_2$ theories by
inclusion, not the underlying models. No dense linear order
with at least two points embeds in a fiber or even in the full
spectrum. By Proposition~\ref{prop:order} its image would be
well-ordered, with no point between the first two. At a limit
position in the chains of Theorem~\ref{thm:chain} we do not
require the theory to be the union of all preceding theories.

How far can we weaken the hypotheses that supply diagrams over
all ranks and still obtain joint realization?
Proposition~\ref{prop:one} needs only one transitive set model
of $T$ of measurable height to produce a good code with the
same sentence answers. We can even require its interpretation
to contain a prescribed real from that model. The proposition
does not guarantee that the theory reads this real in either
column or that a prescribed uncountable rank is preserved.

\Needspace{15\baselineskip}

\appendix
\section{Boolean representations under determinacy}\label{app:class}

We work in $\ZF+\DC+\AD$ and write $I_Y=[Y]^{\le\omega}$.
In the Boolean expressions of Section~\ref{sec:star} we allow
finitely many variables $x_i\in C_{\eta_i}$, where the ordinals
$\eta_i$ may differ.
Each graph has a specified well-order of its nodes, independent
of the well-founded~child~relation.

\begin{theorem}\label{thm:class}
Suppose that for every ordinal $\xi$ there is a fine countably
complete ultrafilter on $I_{C_\xi}$. Let $Y=C_\eta$, and let
$F$ be a fine countably complete ultrafilter on $I_Y$ closed under
diagonal intersections of $Y$-indexed families of its members.
If $A\subseteq C_\lambda$ belongs to $L(Y)[F]$, then $A$ has
a Boolean representation as in \textup{(R)}.
Here $F$ is a predicate in the construction.
\end{theorem}

Fix the hypotheses of Theorem~\ref{thm:class}. To construct
representations along the hierarchy we need two elimination steps.
To quantify over an ordinal powerset we refine conditions in a
Boolean algebra on a countable sample of assignments to all
the variables, including the one we eliminate. To interpret the filter
predicate we study comeager subsets of $\sigma^\omega$ for
nonempty countable samples $\sigma\subseteq Y$.

\subsection{Category and averaging}
Let $E$ be a nonempty countable discrete alphabet. Every
subset of $E^\omega$ has the property of Baire
\cite[Theorem~7D.2]{Mos}. Also, every well-orderable family
of subsets of a countable set is countable: fix an injection
of that set into $\omega$ and apply \cite[Theorem~7D.4]{Mos}
to the resulting set of reals.
Here countable includes~finite.

In each cylinder of $E^\omega$, a well-ordered union of
meager sets is meager by \cite[Theorem~2.16]{Jackson},
applied to the cylinder as a Polish space. To see this, suppose otherwise
and take the shortest initial segment with nonmeager union $A$.
Choose a nonempty open set $U$ in the cylinder on which $A$ is
comeager. For $x\in A\cap U$, let $i(x)$ be the first index
covering $x$. The union through index $i(x)$ is meager by
minimality and the meagerness of the set at $i(x)$. Hence the relation
\[
   R=\{(x,y)\in (A\cap U)^2:i(x)<i(y)\}
\]
has a comeager section in $U$ at each $x\in A\cap U$.
Since $A$ is comeager in $U$ and $R$ has the property of Baire
in $U^2$, the Kuratowski--Ulam theorem
\cite[Theorem~2.13]{Jackson} implies that for comeagerly many
$y\in U$ the set $\{x:(x,y)\in R\}$ is comeager in $U$.
But for $y\in A\cap U$ this set lies in the meager union
before index $i(y)$.

\Needspace{7\baselineskip}
\begin{lemma}[Averaging]\label{lem:average}
Let $\mu$ be a countably complete ultrafilter on $Z$. Given a
family $(T_z:z\in Z)$ of expressions in the same variables,
each with a specified well-order of its nodes, there is an
expression $T$ such that
for every $\vec x$,
\[
             T(\vec x)\quad\Longleftrightarrow\quad
             \{z\in Z:T_z(\vec x)\}\in\mu.
\]
\end{lemma}

\begin{proof}
Take functions selecting a node at each $z$, modulo equality
$\mu$-almost everywhere. The roots give a default function,
whose class is the new root. Compare nodes by their given
well-orders almost everywhere and define the child relation
in the same way. These relations are independent of the
representatives. The ultrafilter makes the first a linear
order. Both relations are well-founded: otherwise $\DC$ gives
a descending sequence for
one of the two relations. Choose representatives by countable
choice. By countable completeness there is a single component
in which every comparison holds, giving a descending sequence there.

Fix a quotient node $[v_z]$. The nodes $v_z$ have only finitely
many possible types, counting the two truth constants separately.
Exactly one type occurs $\mu$-almost everywhere. If it is an
ultrafilter test, the variable number is also constant almost
everywhere. For a leaf testing a variable in $C_\eta$,
let $J$ be the large set on which the type and variable agree.
For $z\in J$, write $U_z$ for the ultrafilter labeling $v_z$.
Use the label
\[
          U^*=\{a\subseteq\eta:\{z\in J:a\in U_z\}\in\mu\}.
\]
This is an ultrafilter since the $U_z$ and $\mu$ are.
For countably many members of $U^*$, intersect their large
sets of indices using countable completeness of $\mu$. At
each remaining index use countable completeness of $U_z$.
The label is unchanged by a change of representative.

For a fixed input, we prove by induction that $[v_z]$ is true
exactly when $v_z$ is true for almost all $z$. For truth
constants this follows from the choice of type, and for
ultrafilter tests from the definition of $U^*$. A complement has a unique
quotient child, obtained from the unique children almost
everywhere, with the root as default. Negation commutes with
the almost-everywhere test since $\mu$ is an ultrafilter.
At a disjunction
use all quotient children. If almost every component has a
successful child, take the first such child in its specified
order and use the root elsewhere. By induction its class is
a successful child. Conversely, any successful quotient child
witnesses success on a large set of components. For an empty
disjunction both sides are false. Evaluating at the new root proves the
claim. The quotient well-order lets us number the nodes by
ordinals without choosing representatives simultaneously.
\end{proof}

\subsection{Eliminating a powerset variable}
\begin{lemma}\label{lem:project}
Let $T(\vec x,y)$ be an expression, with $y$ ranging over
$C_\tau$. There is an expression in $\vec x$ for
$\exists y\in C_\tau\,T(\vec x,y)$. The construction is uniform
given a fine countably complete ultrafilter on $I_X$, where $X$
is the product of all the variable domains, including $C_\tau$.
\end{lemma}

\begin{proof}
Fix a nonempty sample $\sigma\in I_X$. Two kinds of tests generate
a Boolean algebra $\mathbb B\subseteq\Pow(\sigma)$, namely
\[
 b_{i,\xi}=\{a\in\sigma:\xi\in a_i\},\qquad
 b_v=\{a\in\sigma:T_v(a)\},
\]
where $\xi$ ranges over the underlying ordinal of coordinate $i$ and $T_v$
is the subexpression at node $v$. Include both constants.
Well-order the generator list by taking coordinate tests in
lexicographic order of $(i,\xi)$ and then node tests in the
given node order. Order finite Boolean terms first by length
and then lexicographically. Taking first occurrences
well-orders $\mathbb B$. Coding subsets of $\sigma$ by reals, we now obtain
the countability of $\mathbb B$ from
\cite[Theorem~7D.4]{Mos}.

Order $P=\mathbb B\setminus\{\varnothing\}$ by inclusion, smaller
being stronger. Impose the following dense requirements:
decide each $b\in\mathbb B$ by lying inside it or its complement;
at each disjunction $v$ lie outside $b_v$ or inside $b_w$ for
some child $w$. For the first requirement intersect the current
condition $p$ with a side it meets. For the second, if
$p\cap b_v$ is empty there is nothing to do. Otherwise choose
$a\in p\cap b_v$ and a child $w$ true at $a$; then $p\cap b_w$
is a nonempty refinement. Each requirement determines a dense set of conditions in $P$,
namely those satisfying it. Order the collection $\mathcal D$
of distinct dense sets so obtained by first occurrence. Since $P$ is countable and
$\mathcal D\subseteq\Pow(P)$, a second application of the
same theorem shows that $\mathcal D$ is countable.

Let $H$ be a directed filter, closed towards weaker conditions,
meeting all these requirements. Put
$a_i^H=\{\xi:b_{i,\xi}\in H\}$. Then
\begin{equation}\label{eq:sample}
                       b_v\in H\quad\Longleftrightarrow\quad
                                      T_v(a^H).
\end{equation}
We prove \eqref{eq:sample} by induction on the child relation.
For a leaf $a_i\in U$, the map $\xi\mapsto b_{i,\xi}$ takes
values in the countable algebra $\mathbb B$. By countable
completeness exactly one fiber, say the fiber at $b$,
belongs to $U$. Each sample point
either contains the entire fiber in coordinate $i$ or misses it,
according as it belongs to $b$ or not. Thus $b_v=b$. Likewise,
$a_i^H$ contains the entire fiber if $b\in H$ and misses it
otherwise.
For every $b\in\mathbb B$, decision and directedness put
exactly one of $b$ and its complement in $H$. This handles
constants and negation. At a disjunction, if $b_v\in H$,
the requirement at $v$ cannot be met outside $b_v$. Thus
there is a condition in $H$ below some $b_w$ for a child $w$,
so $b_w\in H$. Conversely $b_w\subseteq b_v$, so membership
of $b_w$ in $H$ implies that of $b_v$. This proves
\eqref{eq:sample} even though $a^H$ need not lie in $\sigma$.

We next express the existence of an appropriate filter without
making a choice of enumerations as $\sigma$ varies. The retained coordinates are those of $\vec x$.
For $p\in P$, the initial test
$L_0(p)$ requires $p\subseteq b_{\rm root}$ and checks compatibility
with $\vec x$ one bit at a time. For each retained coordinate $i$
and position $\xi$ it requires
\[
 \begin{cases}
   p\cap b_{i,\xi}\ne\varnothing &\text{if }\xi\in x_i,\\
   p\setminus b_{i,\xi}\ne\varnothing &\text{if }\xi\notin x_i .
 \end{cases}
\]
These are expressions using constants and principal ultrafilters.
Let $\nu$ be the least ordinal that does not inject into $P$.
Define the remaining expressions through stage $\nu$ by
\begin{align*}
 L_{\gamma+1}(p)&=L_\gamma(p)\land
    \bigwedge_{D\in\mathcal D}\ \bigvee_{\substack{q\in D\\q\subseteq p}}
                                  L_\gamma(q),\\
 L_\lambda(p)&=\bigwedge_{\gamma<\lambda}L_\gamma(p)
                         \quad(\lambda\text{ a nonzero limit}).
\end{align*}
Express conjunction by complementation and disjunction.
These expressions have specified node orders, using the
well-orders of $P,\mathcal D$ and the stages. For fixed inputs,
once two consecutive sets of surviving conditions agree,
all later stages agree. This happens by $\nu$: otherwise,
taking the first condition removed at every successor step
would inject $\nu$ into $P$. Put
$J_\sigma=\bigvee_{p\in P}L_\nu(p)$ and use false for the
empty sample.

Suppose $a\in\sigma$ satisfies $T$ and has the prescribed
retained coordinates. Every condition below $b_{\rm root}$
containing $a$ satisfies $L_0$. To decide a set intersect
with the side containing $a$. If a disjunction $v$ is true at $a$, intersect
the condition with $b_w$ for a child $w$ true at $a$;
otherwise intersect it with the complement of $b_v$. These refinements retain $a$,
so induction keeps every such condition alive. In particular
$b_{\rm root}$ survives and $J_\sigma$ holds.

Conversely, suppose $J_\sigma$ holds. At stabilization, for each surviving condition $p$ and each
$D\in\mathcal D$, some surviving $q\in D$ satisfies $q\subseteq p$. Only now, for this one sample, enumerate
$\mathcal D$, repeating terms if necessary. Start with a
surviving condition, take the first surviving refinement in
each successive dense set and let $H$ be the upward closure
of the resulting sequence. The initial condition lies below
$b_{\rm root}$. Every decision of a retained bit must agree
with the prescribed bit: the opposite decision would violate
$L_0$ at that refinement. Thus $a^H$ has the required retained
coordinates and \eqref{eq:sample} supplies a genuine witness
for the last variable.

A fixed successful tuple belongs to almost every sample by
fineness. Conversely success of even one $J_\sigma$ is sufficient.
Average $J_\sigma$ by Lemma~\ref{lem:average}. All the expressions
being averaged were defined before choosing any enumeration.
\end{proof}

A single auxiliary ultrafilter suffices for the domains
used below. Take an ordinal $\xi$ with disjoint tagged copies
of $\lambda$, $\eta$ and $\eta\cdot\omega$, countably many
of each. We use subsets of $\eta\cdot\omega$ to code
sequences in $Y^\omega$. Fix one fine countably
complete ultrafilter on $I_{C_\xi}$. For each required finite
product $X$, reading a separate column for each factor gives
a surjection $f:C_\xi\to X$. Push the fixed ultrafilter forward
under
$\sigma\mapsto f[\sigma]$ to $I_X$. Inverse images preserve
countable intersections, and for each $x\in X$ the samples
containing any one preimage of $x$ map to samples containing
$x$. Thus the resulting ultrafilter is countably complete
and fine, as required by Lemma~\ref{lem:project}.

\Needspace{9\baselineskip}
\subsection{Eliminating the sample predicate}
Code $s\in Y^\omega$ by one subset of the ordinal sum of $\omega$
copies of $\eta$. Given an expression $T(\vec x,s)$, we construct
an expression in $\vec x$ alone for the following condition:
\begin{equation}\label{eq:category}
 \text{for $F$-almost all nonempty $\sigma$, }\quad
       \{s\in\sigma^\omega:T(\vec x,s)\}
                         \text{ is comeager in }\sigma^\omega .
\end{equation}
Here $\sigma$ ranges over $I_Y$. By fineness, $F$ concentrates
on samples containing the letter $\varnothing\in Y$, so we can
work with nonempty samples throughout. For each $m<\omega$ and
each relation $R$ on $I_Y\times Y^m$ we have
\begin{equation}\label{eq:exchange}
 (\forall^F\sigma)(\exists q\in\sigma^m)\ R(\sigma,q)
 \quad\Longleftrightarrow\quad
 (\exists q\in Y^m)(\forall^F\sigma)\ R(\sigma,q),
\end{equation}
where $\forall^F$ means on an $F$-large set. For the reverse
implication, fineness puts the finitely many entries of a
fixed witness $q$ in almost every sample. Conversely, if the
right side fails, then for each $q\in Y^m$ the set
$A_q=\{\sigma:\neg R(\sigma,q)\}$ is large. For shorter
prefixes $p$, in decreasing order of length, put
\[
 A_p=\{\sigma:\forall y\in\sigma\
                    (\sigma\in A_{p^\frown\langle y\rangle})\}.
\]
Each step is a diagonal intersection indexed by $Y$. Thus
$A_\varnothing$ is large, and on it no tuple in $\sigma^m$
works. This also covers $m=0$. Taking complements gives the
dual exchange. Countable completeness lets us move quantifiers
over lengths past $\forall^F$ as well.

We now use $J_\sigma(v,p)$ for a cylinder test. For fixed
$\sigma$ and $\vec x$, it means that
$T_v$ holds on a comeager subset of the cylinder with prefix $p$.
For strings in the sample, writing $q\succeq p$~for~extension,
\begin{align*}
 J_\sigma(\neg v,p)&\ \longleftrightarrow\
             \neg\exists q\succeq p\ J_\sigma(v,q),\\
 J_\sigma\Bigl(\bigvee_{w\in I}w,p\Bigr)&\
 \longleftrightarrow\
      \forall q\succeq p\ \exists r\succeq q\
                       \exists w\in I\ J_\sigma(w,r).
\end{align*}
Every event in $\sigma^\omega$ has the property of Baire
\cite[Theorem~7D.2]{Mos}. Hence it is nonmeager in a cylinder
if and only if it is comeager in some subcylinder. This gives
the first equivalence. For the second, if the right side fails,
there is a subcylinder in which the truth set of each child is
meager. The well-ordered union of these sets is meager there by
\cite[Theorem~2.16]{Jackson}, so the disjunction cannot be
comeager in the original cylinder. Conversely, suppose the right side holds. The union
of all subcylinders in which some child has a comeager truth
set is dense and open in the original cylinder.
The complement of this union is nowhere dense in the original
cylinder. Each cylinder used to form the union has a meager
failure set for the disjunction. Since there are only countably
many such cylinders, the entire failure set is meager.
For an empty disjunction both sides are false.

As in the proof of Lemma~\ref{lem:average}, take the quotient
of node functions modulo $F$. We use the same graph $T$ for
each $\sigma\in I_Y$, but the chosen node can vary with $\sigma$. For each quotient node
$v=[v_\sigma]$ construct simultaneously for all $k$ expressions
$B_{v,k}(\vec x,p)$ with $k$ additional variables
$p=(p_i:i<k)\in Y^k$, representing
\[
          (\forall^F\sigma)\ [p\in\sigma^k\land J_\sigma(v_\sigma,p)].
\]
Recursion is on the well-founded quotient child relation.
For fixed $p$, fineness gives $p\in\sigma^k$ almost everywhere.

For fixed $\vec x$, truth constants and tests on the
coordinates of $\vec x$ are constant on each cylinder.
Use the labels from the proof of Lemma~\ref{lem:average}
for these nodes. For a leaf reading $s$, let $U^*$
be the averaged label from that lemma. Such a leaf is
impossible if $\eta=0$. Write $\iota_n$ for the inclusion
of $\eta$ as column $n$ of the ordinal sum. By countable
completeness there is a unique $n$ with $\iota_n[\eta]\in U^*$.
By definition this column belongs to the component label for
almost all samples. If $n<k$, the prefix fixes the leaf value
in each such component. Thus we test $p_n$ with the ultrafilter
$\{a\subseteq\eta:\iota_n[a]\in U^*\}$. If $n\ge k$, use the
constant false. Almost every sample contains the letter
$\varnothing$, so the cylinder has a nonempty open subset
on which $s_n=\varnothing$ and the leaf fails. Its truth set
is therefore not comeager in the cylinder.

If $v$ is a complement with unique child $w$, negate the
disjunction over lengths $m\ge k$
of the assertions that some $q\in Y^m$ extends $p$ and satisfies
the child's $B_{w,m}$. For a~disjunction,~use
\[
 \bigwedge_{m\ge k}\ \forall q\in Y^m\
 \left(q\succeq p\ \longrightarrow\
  \bigvee_{\ell\ge m}\ \exists r\in Y^\ell\
    \left(r\succeq q\land\bigvee_{w\text{ child of }v} B_{w,\ell}(\vec x,r)
    \right)\right).
\]
Indeed, move the quantifiers past $\forall^F$ in the order
$m,q,\ell,r$. Use countable completeness for the lengths,
the dual of \eqref{eq:exchange} for $q$, and
\eqref{eq:exchange} itself for $r$. The choice of $\ell,r$
can depend on $q$.
With the strings fixed, suppose that almost every component
has some successful child. In each such component take its
first successful child and use the root elsewhere. The class
$w$ of this function is a quotient child satisfying
$B_{w,\ell}(\vec x,r)$. Conversely, any representative of
a successful quotient child is both a child and successful
on a common large set. The child is allowed to vary with
the sample.

Compare prefixes bit by bit using principal ultrafilters.
Eliminate the finite blocks by Lemma~\ref{lem:project} and
its dual, using the single auxiliary ultrafilter described
after that lemma. Changing a representative on a small set
changes no type, label or child relation, so the construction
depends only on the quotient nodes. Tagged well-ordered sums
give the node orders of the resulting expressions. At the
root with empty prefix we obtain \eqref{eq:category}.

\subsection{The relative constructible hierarchy}
\begin{proof}[Proof of Theorem~\ref{thm:class}]
Start the hierarchy at $\operatorname{tc}(\{Y\})$, take definable
subsets with parameters and predicate $F$ at successors, and unions
at limits. Fix a set stage containing $A$. In each application of
Lemma~\ref{lem:project} we use a pushforward of the single
auxiliary ultrafilter described there. The products have
factors $C_\lambda$, $C_\eta$ or $C_{\eta\cdot\omega}$. At each level $M_\gamma$ construct a
well-ordered family of maps whose ranges cover the level:
\[
                        d_j:Y^{n_j}\longrightarrow M_\gamma,
                        \qquad n_j<\omega.
\]
For each finite list of these maps we construct expressions
on their arguments. At each stage we treat equality and
membership first, then the predicate $F$, then all formulas
over the level. Whenever the matrix has already been expressed,
an existential quantifier over the level is a disjunction over
$j$, with the $n_j$ arguments projected out by
Lemma~\ref{lem:project}. Thus the index $j$, however large,
is not a powerset variable.

At the base use a constant for $Y$ and the identity for its
members. Since $Y=\Pow(\eta)$ is transitive, this suffices.
Equality of its members is bitwise, and $x\in y$ is the disjunction
of $x=\xi\land\xi\in y$ over $\xi<\eta$. These tests use
principal ultrafilters for individual bits. Every identity
value is a member of $Y$; by foundation $Y$ neither equals
nor belongs to any~such~value.

At a successor retain the old maps and append maps indexed
by a formula and a finite list of old maps. Order the new
indices by formula number, list length and then the
lexicographic order of the list. Concatenate the arguments
of the listed maps.
The new map returns the subset of the old level defined by the
formula with the values of the listed maps as parameters. Membership
of an old point in such a subset is given by the old formula
expression. All values, old and new, are subsets of the old level.
Test equality by agreement on all old points, then test $a\in b$
by asking for an old point in $b$ equal to $a$. The levels are
transitive and increasing: each old element is itself definable
as a subset with that element as parameter.

At a limit take the ordered sum of the map families tagged by
stage. For any finite nonempty list use the largest tag as the
common earlier stage. The maps with smaller tags have been
retained there, so we can use the equality and membership tests
from that stage. We do not carry over the truth of arbitrary
formulas about the earlier level.

It remains to describe the predicate step at each level, after
the atomic membership and equality tests are available. For a
level point $v$ write $\operatorname{ran}(s)=v$ as
\[
 \bigwedge_{n<\omega}s_n\in v\quad\land\quad
  \forall w\in M_\gamma\
        \left(w\in v\ \longrightarrow\ \bigvee_{n<\omega} w=s_n\right).
\]
Represent $s_n$ by the identity map on $Y$. In a test of
this argument replace the label $U$ by its pushforward
$\{b\subseteq\eta\cdot\omega:\iota_n^{-1}[b]\in U\}$,
since the inverse image of the code of $s$ is $s_n$. To test $F(a)$ for a level
point $a$, first require each $v\in a$ to be empty or to
admit such an enumeration. This tests $a\subseteq I_Y$
by projection over the sequence variable, using only the
atomic tests already constructed. Now apply \eqref{eq:category} to
\[
            \exists v\in M_\gamma\
                       (v\in a\land\operatorname{ran}(s)=v).
\]
For each nonempty countable sample $\sigma$, the sequences
enumerating all of $\sigma$ form a comeager subset of $\sigma^\omega$,
since the sequences containing any given letter of $\sigma$ form
a dense open set. For such an enumeration, the only possible
witness is $v=\sigma$. If the sample is absent from the level, transitivity also
excludes it from $a$. Empty samples are negligible. For each nonempty sample $\sigma$,
the event in $\sigma^\omega$ is comeager if $\sigma\in a$ and
meager otherwise. Together with $a\subseteq I_Y$,
condition~\eqref{eq:category} therefore says exactly that $a\in F$.
Only now do we form the expressions for arbitrary formulas over
this level by syntax recursion.

Finally the input $x\subseteq\lambda$ need not occur in the
chosen level. For each $\xi<\lambda$, construct a test for $v=\xi$ on level
points $v$ by recursion on $\xi$. Require every member of $v$
to equal some ordinal below $\xi$, and every ordinal below $\xi$
to belong to $v$. Then test $v=x$ by
\[
 \left(\forall w\in v\ \bigvee_{\xi<\lambda}
        (w=\xi\land\xi\in x)\right)
 \land
 \bigwedge_{\xi<\lambda}
        \left(\xi\notin x\ \lor\ \exists w\in v\ (w=\xi)\right).
\]
For $\lambda=0$ this just tests that $v$ is empty. By
transitivity, $x\in A$ exactly when some $v$ in the level
belongs to $A$ and passes the test. Fix a map and an argument
tuple giving $A$. Substitute the truth values of all leaves
testing those arguments. Numbering the nodes by the specified
well-order gives an expression in $x$ alone, as required.
\end{proof}

\Needspace{9\baselineskip}
\section{Comparing recomputed models}\label{app:comparison}

We first record some facts about rank embeddings in $\ZF$ and
$\ZFC$. For the comparison of canonical models we assume the
hypotheses of Section~\ref{sec:inputs}. In Proposition~\ref{prop:approx} we use the closure of an embedding's target under long
sequences to obtain small elementary substructures and an
approximation property for $N$. Under a weaker closure hypothesis
on the target of an embedding, Theorem~\ref{thm:inclusion}
uses approximation to show that the model recomputed there
is contained in $N$. Proposition~\ref{prop:inside} then uses
this inclusion to transfer~$J$~to~$N$.

Throughout, $i:V\to P$ denotes an elementary embedding definable
from a set parameter, with transitive target. When comparing
canonical models, write $W=N^P$ for the construction performed
in $P$. Applying elementarity to the definition of the rank
segment gives $i(N_\beta)=W_{i(\beta)}$, not a priori
$N_{i(\beta)}$. We write $i[N_\beta]$ for the pointwise image.

\Needspace{11\baselineskip}
\subsection{Rank embeddings and short closure}
For the first assertion of the next lemma, compare the proof
of \cite[Proposition~22.3]{Kan} for a supercompact cardinal.
We will use only embeddings of rank segments and will not
assume choice.
\begin{lemma}\label{lem:correct}
In $\ZF$, $J(\delta)$ implies $V_\delta\prec_{\Sigma_2}V$ with
parameters. For an uncountable cardinal $\delta$, failure of the
embedding requirement in $J(\delta)$ is expressible by a
$\Sigma_2$ formula with parameter $\delta$.
\end{lemma}

\begin{proof}
Take a witness $k:V_\beta\to D$ to $J(\delta)$ at a limit
$\beta>\delta+\omega$. For each $x\in V_\beta$ the rank
recursion on the transitive closure of $\{x\}$ belongs to
$V_\beta$, since its rank exceeds that of $x$ by at most
a finite amount. Existence of these recursions transfers
to $D$, where they still compute actual ranks by transitivity.
Thus $k(V_\delta)=D\cap V_{k(\delta)}$.
To see that $k$ fixes $V_\delta$ pointwise, suppose
$\rank(x)=\xi<\delta$ and $k$ fixes $V_\xi$.
Then $\rank(k(x))=k(\xi)=\xi$. Every possible member of $x$
or $k(x)$ is in $V_\xi$ and is fixed, so elementarity gives
$k(x)=x$.

If $\exists u\,\forall v\,\psi(u,v,a)$ holds in $V$ with
bounded $\psi$ and $a\in V_\delta$, fix a witness $u$ and
take a limit $\beta>\delta+\omega$ with $u\in V_\beta$.
Use the embedding $k$ for this $\beta$. Since $V_\beta\subseteq D$ and
$\beta<k(\delta)$, the witness lies in $k(V_\delta)$ and
the universal condition still holds there. Elementarity
reflects the assertion to $V_\delta$, since $k(a)=a$.
This includes $\Sigma_1$ reflection. Conversely, a witness
in $V_\delta$ cannot fail in $V$: the existence of a
counterexample with that witness as parameter would reflect
to $V_\delta$.

With the source $V_\beta$ given as a set parameter along
with $\delta,\beta$, existence of $D,k$ is $\Sigma_1$.
Supply the satisfaction relations for the two structures.
Check their compositional clauses on the formula and finite
assignment domains supplied as in the proof of
Lemma~\ref{lem:exist}. The checks
that $D$ is transitive, $V_\beta\subseteq D$ and $k$ is an
elementary map from $V_\beta$ to $D$ with $\crit(k)=\delta$
and $k(\delta)>\beta$ are then bounded.
To express failure, supply $\beta>\delta+\omega$, the
calculation of $\delta+\omega$ and the hierarchy through
$\beta$. As in Section~\ref{sec:base}, a single universal
block rules out both a missing subset in the hierarchy and
a witness to the embedding requirement at $\beta$.
\end{proof}

Now work in $\ZFC$. For a supercompact $\kappa$, the ultrapower
construction in the proof of \cite[Theorem~22.7]{Kan} gives, for
each $\Lambda\ge\kappa$, an elementary embedding $j:V\to H$
with critical point $\kappa$, $j(\kappa)>\Lambda$
and $H$ closed under $\Lambda$-sequences in $V$.
Given $\beta>\kappa+\omega$, take $\Lambda$ larger than
both $\beta$ and $|V_\beta|$. By \cite[Proposition~22.4(a) and~(b)]{Kan},
closure under $\Lambda$-sequences puts every subset of $H$
of size at most $|\Lambda|$ in $H$. Thus $V_\beta\subseteq H$
by induction on rank: if $x\in V_\beta$ and $x\subseteq H$,
then $|x|\le |V_\beta|$ and so $x\in H$.
The restriction of $j$ to $V_\beta$ maps it elementarily into
$j(V_\beta)=V_{j(\beta)}^H$, which contains $V_\beta$ since
$j(\beta)>j(\kappa)>\beta$. This proves $J(\kappa)$.
For the full embedding $j$, the normal measure derived at
$\kappa$ consists of the $A\subseteq\kappa$ with $\kappa\in j(A)$~\mbox{\cite[Lemma~1.1.12]{Lar}}. More generally, every $J$-point
$\delta$ is measurable: the argument in the proof of
Proposition~\ref{prop:selection} extracts a nonprincipal
$\delta$-complete ultrafilter from a single rank embedding
as in (J). In $\ZFC$ it follows that $\delta$ is inaccessible
\cite[Theorem~2.8]{Kan}.

\begin{lemma}\label{lem:short}
In $\ZFC$, if $J(\delta)$ and $\Lambda>\delta$ is regular,
there is an $i:V\to P$ with
\[
 \crit(i)=\delta,\qquad i(\delta)\ge\Lambda,\qquad
 V_\Lambda\subseteq P,\qquad {}^{<\delta}P\subseteq P .
\]
Every supercompact $\kappa$ is Woodin, satisfies $J(\kappa)$,
and is a limit of cardinals $\delta$ satisfying $J(\delta)$
in $V$.
\end{lemma}

\begin{proof}
We adapt the derived extender construction of
\cite[Section~1.4]{Lar}. Our supports are finite tuples
from the transitive set $V_\Lambda$; compare the use of
transitive sets in \cite[Section~26]{Kan}. The initial
embedding has a rank segment as its source, and we do not
assume that this segment satisfies $\ZFC$. To construct $i$ with the four displayed properties,
it suffices to start with an elementary embedding
\[
 k:V_{\delta+\omega\cdot2}\longrightarrow D,\qquad
 V_\Lambda\subseteq D,\quad k(\delta)\ge\Lambda,\quad
 \crit(k)=\delta
\]
with $D$ transitive and $\delta$ inaccessible. To obtain such
a map, restrict a $J$-witness with limit source height above
both $\Lambda$ and $\delta+\omega\cdot2$ to the displayed
source. Its target is the image of that source as a set,
which contains $V_\Lambda$ by the rank calculation in the
proof of Lemma~\ref{lem:correct}. From now on we use only
the displayed requirements and the stated assumptions on
$D,\delta,\Lambda$. In particular the same rank calculation
gives $V_\Lambda\subseteq k(V_\delta)$.

For $a\in(V_\Lambda)^n$ take
\[
             E_a=\{A\subseteq(V_\delta)^n:a\in k(A)\}.
\]
These are $\delta$-complete ultrafilters: the sequences needed
for shorter intersections are in the source and their indices
are fixed. If $b$ is obtained from $a$ by projecting, repeating
or permuting coordinates, the same operation pushes $E_a$ to
$E_b$, by elementarity.

A representative is a pair $(a,f)$ with $a\in(V_\Lambda)^n$
and $f:(V_\delta)^n\to V$ an arbitrary set function. To compare finitely many, concatenate
their supports and pull the functions back by the corresponding
projections. Test equality and membership on a large set for
the resulting ultrafilter. The comparison sets are subsets of
finite powers of $V_\delta$ and thus belong to the source of
$k$, even when the functions do not. Coherence makes these
tests independent of extra or repeated coordinates.

On each fixed support a formula holds in the ultrapower of $V$
exactly when it holds pointwise on a large set
\cite[Theorem~3.2.5]{Mar}. Thus, when we extend a tuple,
coherence makes the induced map between the two ultrapowers
elementary. The same formula test holds in the full quotient
by induction on formulas. At the existential step, a witness
on the parameter support works in the quotient. Conversely,
given a witness on another support, apply the induction
hypothesis on the concatenated tuple. The existential statement
then holds on the original support by elementarity.

We use Scott's trick \cite[Section~3.2]{Mar} to code each
class by the set of all pairs of least rank representing it.
Membership on the quotient is set-like. We adapt the argument
of \cite[Lemma~3.2.9]{Mar}: any predecessor
of $(a,f)$ can be represented on a combined support with values
in $\bigcup\operatorname{ran}(f)\cup\{\varnothing\}$ by changing
exceptional values. Both the supports and the modified functions
then range over sets.

Suppose $(a_m,f_m)$ represent a descending sequence. Regularity
of $\Lambda$ gives $s=\langle a_m:m<\omega\rangle\in V_\Lambda$.
On $V_\delta$ let $p_m$ extract the $m$th tuple of the
appropriate length, using a default tuple on invalid inputs.
Then $k(p_m)(s)=a_m$. More precisely, on the combined support
$\langle s\rangle^\frown a_m$ the set of inputs
$\langle u\rangle^\frown v$ with $p_m(u)=v$ has measure one.
Thus $(a_m,f_m)$ represents the same element as
$(\langle s\rangle,f_m\circ p_m)$, identifying one-tuples
with their entries. This uses no $k(f_m)$. Intersecting the
countably many comparison sets in $E_{\langle s\rangle}$ gives
an actual descending membership sequence, a contradiction.

The quotient is extensional by the ultrapower induction.
It is also set-like and well-founded. Applying the class
collapse lemma \cite[Lemma~3.2.8]{Mar}, we obtain
the transitive class $P$ and, by
constant functions, the elementary embedding $i$, both definable
from the set of indexed ultrafilters.

For $f$ taking values in $V_\delta$ the collapsed value satisfies
\begin{equation}\label{eq:evaluate}
                   [a,f]=k(f)(a)\quad\text{if }k(f)(a)\in V_\Lambda .
\end{equation}
Indeed, each such $f:(V_\delta)^n\to V_\delta$ belongs to the
source of $k$. For these representatives the membership test
on concatenated supports is exactly membership between their
evaluations under $k$. Every predecessor of $[a,f]$ has such
a representative by the range restriction above. Conversely,
for $x\in k(f)(a)\in V_\Lambda$, the identity function on
$V_\delta$ at the single coordinate $x$ has evaluation $x$.
Thus the predecessor evaluations exhaust $k(f)(a)$, and
induction on its rank proves \eqref{eq:evaluate}. The identity
representatives in $i(V_\delta)$ now give
$V_\Lambda\subseteq i(V_\delta)$,
so $i(\delta)\ge\Lambda$. Each representative function
with range in some $\xi<\delta$ is constant on a large set
by $\delta$-completeness.
Induction on $\xi$ thus gives $i(\xi)=\xi$ below $\delta$, so
$\crit(i)=\delta$.

For an arbitrary representative $(a,f)$ we have
$i(f)(a)=[a,f]$. Indeed, for $a$ of length $n$, the coordinate projections on
$(V_\delta)^n$ represent the entries of $a$ by \eqref{eq:evaluate}.
Evaluation of the
constant representative of $f$ at this tuple gives $[a,f]$.
Here we apply $i$, not $k$, to $f$.

For closure we adapt the proof of \cite[Lemma~1.5.3]{Lar}.
Given a sequence of length
$\nu<\delta$ in $V$ of elements of $P$, choose representatives
$(a_\xi,f_\xi)$ in $V$. The support sequence belongs to
$V_\Lambda$ by regularity of $\Lambda$, hence to $P$. Also
$i(\langle f_\xi:\xi<\nu\rangle)$ has entries $i(f_\xi)$
since $i$ fixes the indices and $\nu$. Evaluating these
functions at the corresponding supports in $P$ gives the
original sequence.

Now let $\kappa$ be supercompact. We proved $J(\kappa)$ in $V$
just before this lemma. To find $J$-points below $\kappa$,
choose a supercompact
ultrapower $j:V\to H$ with closure longer than
$|V_{\kappa+\omega\cdot2}|$. As above, $V_{\kappa+\omega\cdot2}\subseteq H$. Since $j(x)\in H$
for every $x$, we have $(x,j(x))\in H$ for each $x$ in this
rank segment. The whole
graph of the restriction belongs to $H$ by the same small
subset property \cite[Proposition~22.4(a) and~(b)]{Kan},
since it has the size of the source. Thus $H$ sees the same
source rank and sees that $\kappa$
is inaccessible. It also sees that $j(\kappa)$ is supercompact,
hence regular. In $H$ the restriction is elementary into
$V_{j(\kappa)+\omega\cdot2}^H$ and meets the short embedding
hypotheses for $\delta=\kappa$ and $\Lambda=j(\kappa)$.

Work in $H$. The construction just given, with no assumption
of $J(\kappa)$ in $H$, produces an embedding with critical
point $\kappa$ that sends $\kappa$ to at least $j(\kappa)$
and whose target contains $V_{j(\kappa)}^H$. Its restrictions
supply witnesses at all $\kappa+\omega<\beta<j(\kappa)$.
By \cite[Proposition~22.3]{Kan},
$V_{j(\kappa)}^H\prec_{\Sigma_2}H$. For each such $\beta$,
existence of a witness with source $V_\beta^H$ is $\Sigma_1$
by the proof of Lemma~\ref{lem:correct}, so there is a witness
in $V_{j(\kappa)}^H$. Hence that rank satisfies $J(\kappa)$.
If $J(\kappa)$ failed in $H$, the $\Sigma_2$ failure formula
of the same lemma would reflect to that rank, a contradiction.

Back in $V$, put $A=\{\delta<\kappa:J(\delta)\}$. We have
$\kappa\in j(A)$, so $A$ belongs to the normal measure derived
from $j$ and is unbounded in $\kappa$.

Finally, let $f:\kappa\to\kappa$. Since $\kappa$ is
$2^\kappa$-supercompact, there is a uniform normal ultrafilter
on $\kappa$ concentrating on the superstrong cardinals
\cite[Theorem~6.2.6]{Mar}. By \cite[Lemma~3.1.5]{Mar}, it
contains the diagonal intersection of the tails
$(f(\xi),\kappa)$ for $\xi<\kappa$. Thus some superstrong
$\gamma<\kappa$ satisfies $f[\gamma]\subseteq\gamma$.
By \cite[Theorem~6.2.4]{Mar} take an extender embedding
$i:V\to P$ with critical point $\gamma$ and
$V_{i(\gamma)}\subseteq P$. Since $i(f)[i(\gamma)]\subseteq
i(\gamma)$ and $\gamma<i(\gamma)$, we~have~$i(f)(\gamma)<i(\gamma)$. Thus $V_{i(f)(\gamma)}\subseteq P$.
As $\kappa$ is inaccessible, this proves that it is Woodin
by~\cite[Definition~1.5.1]{Lar}.
\end{proof}

\subsection{Comparison at a smaller supercompact}\label{sec:tower}
Fix a supercompact $\kappa$. Suppose that $\rho=\crit(i)$
is inaccessible, $\kappa<\rho$, and ${}^\kappa P\subseteq P$ in $V$.
Ranks are absolute to $P$, and $i$ fixes the ordinals below
$\rho$. The rank induction in the proof of Lemma~\ref{lem:correct}
therefore shows that $i$ fixes $V_\rho$ pointwise.
Since $i(\kappa)=\kappa$,
elementarity gives that $\kappa$ is supercompact in $P$.
Write $C_\xi^X=\Pow(\xi)\cap X$.

\begin{lemma}\label{lem:tower}
For every ordinal $\xi$,
\begin{equation}\label{eq:agree}
               C_\xi^W=P\cap C_\xi^N,\qquad i\restriction C_\xi^N\in N .
\end{equation}
For the countable stationary tower at $\kappa$, let
$j:V\to M$ and $j_0:P\to M_0$ be the tower maps obtained from
the same $V$-generic $G$. For every ordinal $\xi$,
\[
           j(\xi)=j_0(\xi), \qquad
           j(C_\xi^W)=j_0(C_\xi^W).
\]
The last equality compares the images of the whole set $C_\xi^W$.
\end{lemma}

\begin{proof}
For the restriction in \eqref{eq:agree} apply the first assertion
of \cite[Theorem~3.3]{BIMT}. Our closure implies the required
closure under sequences shorter than $\kappa$. We do not use
its second assertion, which would require
$V_{i(\xi)+\omega}\subseteq P$. In the proof of their second assertion, the
authors use the agreement of the two tower embeddings on $P$.
We verify the instances we need without this extra rank
assumption.

For the remaining assertions use the countable stationary tower
$\mathbb Q_{<\kappa}$ of \cite[Definition~2.7.1]{Lar}.
The cardinal $\kappa$ is supercompact in both $V$ and $P$,
hence Woodin in both by Lemma~\ref{lem:short}. Thus both
generic ultrapowers are well-founded
\cite[Theorem~2.7.7]{Lar}. The two grounds agree below $\rho$,
so the tower and its dense subsets are the same. In particular
the same $V$-generic $G$ serves for both.

For a nonempty support $X\in V_\kappa$, representatives are
functions on the set of countable subsets of $X$. To compare them, pass to a common support,
pulling a function on samples of $X$ back by
$Z\mapsto Z\cap X$. For the projection identity see
\cite[Fact~2.2.4]{Lar} for the full tower and
\cite[Section~2.7]{Lar} for the countable tower.
Replace the common support $U$ by $U\cup\omega$. We may then
restrict to infinite samples, since the samples containing every
natural number form a club. For functions belonging to both models,
$V$ and $P$ compute the same comparison sets. The common generic
$G$ therefore gives the same answers to the comparisons.

The sample domains have size less than $\kappa$ in $P$.
Enumerating a domain in $P$ and using closure under
$\kappa$-sequences in $V$ shows that every function in $V$
on this domain with values in $P$ belongs to $P$. For $\xi>0$,
every predecessor of $j(\xi)$ has a representative with
values in $\xi$: replace exceptional values by $0$. The same
holds for $j_0(\xi)$. The two predecessor orders therefore have
a common presentation by $\xi$-valued representatives, with
the same comparisons. Their collapses agree. The case $\xi=0$ is immediate.

A common function with values in $\Pow(\xi)$ likewise has
the same collapsed value in both ultrapowers, since membership
is tested by all the ordinal representatives just compared.
In particular $j(S)=j_0(S)$ for $S\subseteq\xi$ in $P$.
Now $C_\xi^W\in P$ and contains $\varnothing$. Every element
of either image of $C_\xi^W$ can be represented by a function
with values in $C_\xi^W$, using $\varnothing$ as the default.
All these functions are common by closure. This proves
$j(C_\xi^W)=j_0(C_\xi^W)$.

Finally fix $S\subseteq\xi$ in $P$. The bound
$j(\xi)=j_0(\xi)$ is independent of the generic by
\cite[Theorem~2.3(1)]{BIMT} in the two grounds. In $P$ we can express
membership in $j_0(S)$ in the forcing language using the set
of $\xi$-valued representatives, their comparisons and the
constant representative of $S$. If two $P$-generics give
different images of $S$, fix an ordinal below $j_0(\xi)$
where the images differ. By the forcing theorem
\cite[Theorem~14.6]{Jech}, one condition forces this ordinal
to belong to $j_0(S)$ and another forces it not to belong. Take $V$-generics
through them separately. By the comparison
above their images of $S$ also differ over $V$. Conversely,
two $V$-generics giving different images are themselves
$P$-generic and give different images over $P$. By
\cite[Theorems~2.3(2) and~2.7]{BIMT} in the two grounds,
$S\in C_\xi^W$ if and only if $S\in C_\xi^N$. This gives
the first equality of \eqref{eq:agree}.
\end{proof}

\begin{lemma}[Recovering a source]\label{lem:source}
If $u\in L(C_\xi^N)[F_\xi^V]$ and $V_{\xi+\omega\cdot3}\subseteq P$,
then $u\in W$.
\end{lemma}

\begin{proof}
Each member of $C_\xi^N$ lies in $V_{\xi+\omega\cdot3}$,
so \eqref{eq:agree} gives $C_\xi^W=C_\xi^N$. On this common
base, samples and their enumerations, families of samples,
finitary closure operations and countable sequences of these
operations all lie in the same rank. Thus the description in
Section~\ref{sec:inputs} gives the same club predicate in $V$
and $P$. The relative constructible hierarchies agree stage
by stage by absoluteness of satisfaction over set levels.
By \eqref{eq:source} in $P$, this puts $u$ in $W$. We need
no bound on the stage at which $u$ appears.
\end{proof}
\Needspace{11\baselineskip}
\subsection{Long closure: small hulls and approximation}
\begin{proposition}\label{prop:approx}
Let $\kappa<\delta$ be supercompact in $V$. Then $\delta$ is
weakly L\"owenheim--Skolem in $N$ in the sense of
Section~\ref{sec:supply}.

Moreover, for $B\in N$ and $A\subseteq B$ in $V$,
\begin{equation}\label{eq:approx}
 \bigl[\forall d\in\Pow^N(B)\;
       (|d|^V<\delta\ \longrightarrow\ A\cap d\in N)\bigr]
       \quad\Longrightarrow\quad A\in N .
\end{equation}
\end{proposition}

In \eqref{eq:approx} we measure the size of a test set $d\in N$
by its cardinality in $V$. Compare the rank norm and the
approximation property in \cite[Section~3.1, Definition~3.4]{BIMT}.

\begin{proof}
Fix $\beta\ge\delta$, large enough that $B\in N_\beta$ when
proving \eqref{eq:approx}. In $N$ take $\eta>0$ and
$f:C_\eta^N\twoheadrightarrow N_\beta$ by
\cite[Proposition~2.4]{BIMT}. Put $C=C_\eta^N$. We need in
$N$ the position map $p:B_\eta^N\to\Ord$ for the well-order of
\cite[Proposition~3.2]{BIMT}. Although the order is defined in
the expanded structure, for this fixed $\eta$ its comparison
uses just $\mu_C$ from Section~\ref{sec:inputs}. Indeed, for
$U\in B_\eta^N$ and $\sigma\in I_C$ put
\[
 d_U(\sigma)=\min\{\xi<\eta:\forall X\in U\cap\sigma\
                                      (\xi\in X)\}.
\]
This exists by countable completeness and $\eta>0$. The proof of \cite[Proposition~3.2]{BIMT} compares $U$ and $U'$
by testing whether
$\{\sigma\in I_C:d_U(\sigma)<d_{U'}(\sigma)\}\in\mu_C$.
Thus separation in $N$ gives the order, and taking order types
of predecessor sets gives $p\in N$. By \eqref{eq:source}, choose
a source $L(C_\xi^N)[F_\xi^V]$ for each of $N_\beta,f,C,p$.

Use the supercompact ultrapower construction that gave
$J(\kappa)$ before Lemma~\ref{lem:short}. This time take
$i:V\to P$ with critical point $\delta$, $i(\delta)>\Lambda$
and closure under $\Lambda$-sequences, where
$\Lambda$ exceeds $\beta$, $|N_\beta|$, $|C_\eta^N|$, and
$|V_{\xi+\omega\cdot3}|$ for $\xi=\eta$ and every chosen source
index. By closure $P$ contains each of the indicated ranks,
so Lemma~\ref{lem:source} puts the four specified sets in $W$,
and \eqref{eq:agree} gives $C=C_\eta^W$. Let $b=i\restriction C$.
By Lemma~\ref{lem:tower}, $b\in N$, and the size bound and
closure give $b\in P$. We still need $b\in W$. The intersection formula
in \eqref{eq:agree} applies to sets of ordinals, whereas here
we have a function on a family of sets of ordinals.

We use the ultrafilter coding from the proof of
\cite[Theorem~3.3]{BIMT}. In $W$ we will decode using the
original position map $p$ from $N$. For $\zeta<i(\eta)$ let
$U_\zeta=\{X\in C:\zeta\in b(X)\}$.
Since $i$ preserves the Boolean operations, $U_\zeta$ is an
ultrafilter on $C$.
Every external countable family of its members has nonempty
intersection. Indeed, for a sequence
$(X_n:n<\omega)$ of members the image sequence has entries
$i(X_n)$, each containing $\zeta$. Elementarity gives a point
of $\bigcap_n X_n$. By
\cite[Proposition~3.1]{BIMT} the ultrafilter $U_\zeta$ belongs~to~$N$. For a sequence in $N$ of its members, the intersection
must itself belong to $U_\zeta$. Otherwise adding its complement
to the sequence contradicts the nonempty intersection property.
Hence $U_\zeta\in B_\eta^N$ and we can put $e(\zeta)=p(U_\zeta)$.

Both $P$ and $N$ contain $b,C,p$, so they compute the same
function $e$. Code its graph by a set of ordinals using the
tuple enumeration of Section~\ref{sec:columns}. The code is
common to $P$ and $N$, hence belongs to $W$ by \eqref{eq:agree}.
In $W$, recover each $U_\zeta$ by inverting $p$ at $e(\zeta)$.
Then recover $b$ from
\[
                \zeta\in b(X)\iff X\in p^{-1}(e(\zeta))
                \qquad(X\in C,\ \zeta<i(\eta)).
\]
This gives $b\in W$ without closure at $i(\eta)$.
As in the proof of \cite[Theorem~3.7]{BIMT}, we use a
surjection to recover images of sets in a rank segment.
There $\delta$ is extendible; here the coding above supplies
$b$. Since $f\in N$ we have $i(f)\in W$, and surjectivity gives
\begin{equation}\label{eq:hull}
           h=i\restriction N_\beta
             =\{(f(X),i(f)(b(X))):X\in C\}\in W .
\end{equation}

The cardinal $\delta$ remains uncountable in $N$.
Fix $\gamma<\delta$ and $a\in N_\beta$. By \eqref{eq:hull},
$h[N_\beta]$ belongs to $W$. As a restriction of $i$, the map
$h$ is elementary from $N_\beta$ to $i(N_\beta)=W_{i(\beta)}$,
and $W$ sees this by absoluteness of set satisfaction.
Thus the range is an elementary substructure containing $i(a)$.
It includes $W_{i(\gamma)}=i(N_\gamma)=N_\gamma$ pointwise,
since $i$ fixes $V_\delta$ pointwise. Its collapse is $N_\beta$,
which belongs to $W_{i(\delta)}$ since $N_\beta\in W$ and
$\beta<i(\delta)$. Reflecting the existence of such a hull
by $i$ gives the required hull in $N$. This proves the weak LS
assertion without using the classification of subsets of $C$.

\smallskip\noindent\emph{Returning subsets of the chosen rank.}
Every countable sequence in $V$ of elements of $W$ belongs
to $P$ by closure. Within $P$, the model $W$ is closed under
countable sequences by \cite[Proposition~2.4]{BIMT}.
Thus each label in $B_\eta^W$ is countably
complete on $C$ even for sequences in $V$. By the capture
argument above it belongs to $B_\eta^N$.

Let $a\in W$ be a subset of $C$. To verify that
Theorem~\ref{thm:class} applies to $a$ in $W$, repeat the argument
of Section~\ref{sec:inputs} in $P$. In $W$, take the resulting
Boolean representation of $a$ and replace each ultrafilter label
by its index under $p$. Code the nodes, edges, types, root, indices and a
decreasing ordinal ranking by a set of ordinals. This set
belongs to $N$ by \eqref{eq:agree}. In $N$ decode the labels
using the same $p$. Since the input set $C$ is common,
induction on the ranking gives the same root value at each
input, so $a\in N$.

Now let $d\in W$ be a subset of $N_\beta$. Its inverse
image under $f$ belongs to $W$ and is a subset of $C$, hence
belongs to $N$. Taking its image under the same surjection
$f$ in $N$ recovers $d$. Thus
\begin{equation}\label{eq:local}
                     \Pow(N_\beta)\cap W\subseteq N .
\end{equation}

We adapt the image argument in the proof of
\cite[Theorem~3.6]{BIMT}. We do not assume that $N$ is a weak
extender model for the supercompactness of $\delta$. The local
inclusion \eqref{eq:local} suffices for the last step.

Assume the premise of \eqref{eq:approx}. Since
$B\in N_\beta\in W$, we can form $s=h[B]=i[B]\subseteq i(B)$
in $W$. In $V$ it has an enumeration of length at most
$\Lambda$, which belongs to $P$ by closure. Thus
$|s|^P<i(\delta)$. Apply $i$ to the \emph{premise} and take
$d=s$ in $P$, where the canonical model is $W$. This gives
$i(A)\cap s=i[A]\in W$ without assuming $i(A)\in W$.
The inverse image of $i[A]$ under $h$ gives $A\in W$.
Since $A\subseteq B\subseteq N_\beta$, \eqref{eq:local}
gives $A\in N$. We did not~assume~$W\subseteq N$.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Short closure: inclusion of the recomputed model}
\begin{theorem}\label{thm:inclusion}
Fix supercompact cardinals $\kappa<\delta$ in $V$.
Let $i:V\to P$ be an elementary embedding definable from a set
parameter, with transitive target and inaccessible critical
point $\rho>\delta$. If $ {}^{<\delta}P\subseteq P$ in $V$,
then $W=N^P\subseteq N$.
\end{theorem}

\begin{proof}
Since $i$ fixes $N_\delta$, we have $W_\delta=N_\delta$.
Also $ {}^\kappa P\subseteq P$, so Lemma~\ref{lem:tower} applies.
Its pointwise equality $C_\eta^W=P\cap C_\eta^N$ does not
by itself put $C_\eta^W$ in $N$: we cannot use the class $P$
as a separation parameter there. We first recover the effect
of this intersection on small families.

\smallskip\noindent\emph{A relation determined by two collapse names.}
Fix $m:\eta\to\theta$ in $N$, possibly outside $P$. We record
which sets in $C_\theta^W$ have preimages in $W$ and which pairs
of points of $\theta$ no such set separates. Put
\begin{align*}
 Z_m&=\{L\in C_\theta^W:m^{-1}[L]\in C_\eta^W\},\\
 r\,E_m\,s&\quad\Longleftrightarrow\quad
          \forall L\in Z_m\ (r\in L\longleftrightarrow s\in L)
                        \qquad(r,s<\theta).
\end{align*}
We claim $E_m\in N$ for arbitrary $\theta$. Code sets of
ordinal pairs by the tuple indices of Section~\ref{sec:columns}.
Use $G,j,j_0$ as in Lemma~\ref{lem:tower}.
By \cite[Theorem~2.3(1)--(2)]{BIMT},
$\bar\eta=j(\eta)$, $\bar\theta=j(\theta)$ and $n=j(m)$ are
independent of $G$: for $m$ apply the criterion to its ordinal
code in $N$ and use \cite[Theorem~2.7]{BIMT}. In particular
$n\in V$. Indeed, the graph of $n$ is a subset of the fixed
product $\bar\eta\times\bar\theta$, and opposite decisions
about any pair would give different generic values.
Conditions deciding a given pair are dense. By the forcing
theorem and this density \cite[Theorems~14.6 and~14.7(i)(c)]{Jech},
a pair belongs to the graph of $n$ exactly when some tower
condition forces $j(m)$ to contain that pair. Separation in $V$
therefore gives $n$.

We adapt the homogeneity argument in the proof of
\cite[Theorem~3.3]{BIMT}. Here we need only two names in $P$,
even though $m$ need not belong to $P$. Write
$\mathbb L=\operatorname{Col}(\omega,{<}\kappa)$, using the
finite conditions of \cite[Section~10]{Kan}.
In $P$, use the maximum principle
\cite[Theorem~14.7(iii)]{Jech} to fix $\mathbb L$-names
$\dot B_{\bar\eta}$ and $\dot B_{\bar\theta}$ such that
in every collapse extension $P[H]$,
\[
 (\dot B_\nu)_H=\{S\subseteq\nu:S\in N^{P[H]}\}
 \qquad(\nu=\bar\eta,\bar\theta).
\]
For each $G$, in a further extension of $V[G]$ there is a
collapse generic $H$ such that
\begin{equation}\label{eq:names}
              j(C_\xi^W)=(\dot B_{j(\xi)})_H
                             \quad(\xi=\eta,\theta).
\end{equation}
Indeed, apply \cite[Theorem~2.3(3)--(4)]{BIMT} in $P$.
By elementarity, $j_0(C_\xi^W)$ is the ordinal powerset at
$j_0(\xi)$ in the canonical model recomputed in $M_0$.
The cited theorem identifies it with the corresponding set
in $N^{P[H]}$, for the same $H$ at both ordinals.

Let $\mathcal D$ be the set of dense subsets of $\mathbb L$
in $P$. By the forcing theorem \cite[Theorem~14.6]{Jech},
in $P[G]$ we can choose a forcing, a name for $H$ and a
condition forcing both equalities in \eqref{eq:names} with
$j_0$ in place of $j$, as well as the assertion that $H$ is a
filter meeting every member of $\mathcal D$. Force through
this condition over
$V[G]$, which contains $P[G]$ by
\cite[Theorem~14.5(iv)]{Jech}. The new generic $K$ is also
generic over $P[G]$, since every dense set there remains dense.
In passing from $P[G][K]$ to $V[G][K]$,
the old names retain their values: the recursion in
\cite[Equation~(14.32)]{Jech} uses the original map into
the Boolean completion and the same filter. Thus the two
set equalities hold, and $H$ still meets every member of
$\mathcal D$. Lemma~\ref{lem:tower} lets us replace $j_0$ by $j$
in these equalities. All dense subsets of $\mathbb L$ in $V$
lie below $\rho$ and belong to $P$, so $H$ is also
$V$-generic. We have not transferred an equality of proper
classes~upwards.

Now work in $V$. By \cite[Theorem~14.7(iii)]{Jech} fix one
$\mathbb L$-name for the relation obtained from the definition
of $E_m$ by replacing $m$ with $n$ and $C_\eta^W,C_\theta^W$
with the values of $\dot B_{\bar\eta},\dot B_{\bar\theta}$,
respectively.
The operation uses only bounded tests on the given sets:
membership of a preimage in the first family is tested by
comparison with its members on every coordinate below
$\bar\eta$. Hence the value at the $H$ in \eqref{eq:names}
is $j(E_m)$. The name itself is independent of $G$; we never
need $m$ or $n$ in $P$. Every automorphism of $\mathbb L$ in $V$ belongs to $P$. Let $F$ be any $V$-generic filter on
$\mathbb L$ and $\pi$ any such automorphism. Both $F$ and
$\pi F$ are generic over $P$ and recover one another using
$\pi$ and $\pi^{-1}$. Hence $P[F]=P[\pi F]$ by
\cite[Theorem~14.5(iv)]{Jech}.
Thus $\dot B_{\bar\eta}$ and $\dot B_{\bar\theta}$ have the same
respective values at $F$ and $\pi F$, since these values are
defined from ordinals in the common extension of $P$. Since $n$ is fixed in $V$, the
relation name also has the same value at $F$ and $\pi F$.

The collapse is weakly homogeneous
\cite[Proposition~10.19(b)]{Kan}. If conditions $p,q$
made opposite decisions about one pair, choose $\pi$ with
$\pi p$ compatible with $q$. Take $F$ through a common
extension of $\pi p$ and $q$. The filters $\pi^{-1}F$ and
$F$ would then give different relations, contrary to the
invariance just proved. Thus the relation name has a single
value. By \eqref{eq:names}, $j(E_m)$ is independent of $G$.
Applying \cite[Theorems~2.3(2) and~2.7]{BIMT} to the ordinal code
proves the claim.

\smallskip\noindent\emph{Recovering $Z_m$ for a small target ordinal.}
If $\theta<\delta$, then
\begin{equation}\label{eq:Z}
    Z_m=\{L\in C_\theta^N:L\text{ is a union of }E_m\text{-classes}\}
              \in N .
\end{equation}
One inclusion follows from the definition and $C_\theta^N=C_\theta^W$.
For the other, choose in $V$, for each inequivalent pair $r,s$,
a separating $L_{rs}\in Z_m$ containing $r$ but not $s$; take
complements if necessary. The table of \emph{preimages}
$m^{-1}[L_{rs}]$ belongs to $P$: each entry is in $W$,
the index set lies in $V_\delta$ and its size is less than
$\delta$, so short closure applies.

For each $r<\theta$ we have
\[
       \{\alpha<\eta:m(\alpha)\,E_m\,r\}
       =\bigcap_{\substack{s<\theta\\\neg(r\,E_m\,s)}}m^{-1}[L_{rs}],
\]
with empty intersection interpreted as $\eta$. For a union
$L$ as on the right of \eqref{eq:Z}, we have $L\in P$.
Taking the union of these intersections over $r\in L$ puts
$m^{-1}[L]$ in $P$ without using $m$ in $P$. Since $m,L\in N$, we also have
$m^{-1}[L]\in N$. Thus $m^{-1}[L]\in W$ by \eqref{eq:agree}.

\smallskip\noindent\emph{Small families of subsets of an ordinal.}
Let $d\subseteq C_\eta^N$ have size below $\delta$ in $V$.
List in increasing order all least differences
$\min(X\mathbin{\triangle}Y)$ for distinct $X,Y\in d$, obtaining
$e:\tau\to\eta$. Write $r_X=e^{-1}[X]$ and $D=\{r_X:X\in d\}$;
these codes separate the points. List by first occurrence the
distinct columns $\{r_X:X\in d,\ \alpha\in X\}$ for $\alpha<\eta$
as $(G_j:j<\theta)$. Let $m(\alpha)$ be the column number and
$L_r=\{j:r\in G_j\}$. Thus $X=m^{-1}[L_{r_X}]$. All operations
are absolute in transitive universes containing the data.
There are at most $|d|^2$ distinguishing positions, so
$\tau<\delta$. Each column is a subset of $D\subseteq\Pow(\tau)$.
By inaccessibility $|\theta|\le 2^{2^{|\tau|}}<\delta$.
Thus $\theta<\delta$ and $D,\vec G\in V_\delta$; no such
bound is needed for $m$.
Singletons require no distinguishing positions. For the empty
family the intersection below is empty, and the family belongs
to both models.

If $d\in N$, the coding is performed in $N$, so $m\in N$
and every $L_r$ for $r\in D$ lies in $C_\theta^N=C_\theta^W$.
Thus \eqref{eq:Z} gives
\[
        d'=d\cap C_\eta^W
           =\{m^{-1}[L_r]:r\in D,\ L_r\in Z_m\}\in N .
\]
For any $b\subseteq C_\eta^W$ with $|b|^V<\delta$ we also have
\[
                              b\in N\quad\Longleftrightarrow\quad b\in W .
\]
Indeed if $b\in N$, short closure gives $b\in P$ since all its
members are there. Recompute the coding just described for $b$.
The ordinal code of $m_b$ lies in $P\cap N$ and hence in $W$
by \eqref{eq:agree}; the low data $D_b,\vec G_b$ transfer by
$W_\delta=N_\delta$. Reconstruct $b$ in $W$. In the reverse
direction transfer the ordinal code from $W$ to $N$ by
\eqref{eq:agree} and use the same low data.

\smallskip\noindent\emph{One application of approximation.}
Let $A\in W$ with $A\subseteq C_\eta^W\subseteq C_\eta^N$.
Use $B=C_\eta^N$ in \eqref{eq:approx}. For a test set $d\in N$
with $d\subseteq B$ and $|d|^V<\delta$, we have just shown
that $d'=d\cap C_\eta^W\in N$. The small-family equivalence
gives $d'\in W$. Thus $A\cap d=A\cap d'\in W$, and the reverse
implication puts this small intersection in $N$.
Proposition~\ref{prop:approx} gives $A\in N$. In particular
$C_\eta^W$ itself belongs to $N$.

Finally fix $x\in W$. Apply \cite[Proposition~2.4]{BIMT} in $P$
to obtain in $W$ a surjection from some $C_\eta^W$ onto
$\operatorname{tc}(\{x\})$. Code equality and membership
of the values by two subsets of $C_{\eta+\eta}^W$, using two
columns. By the preceding paragraph at $\eta$ and $\eta+\eta$,
the domain and both codes belong to $N$. In $N$ decode the
relations and take the quotient by equality of values. Its
membership relation is well-founded and extensional since
externally the quotient is isomorphic to the given transitive
set. In $N$ take the transitive collapse of the quotient
\cite[Theorem~III.5.14]{Kunen}. By uniqueness in $V$ this
collapse is $\operatorname{tc}(\{x\})$,
and transitivity gives $x\in N$.
\end{proof}

\Needspace{11\baselineskip}
\subsection{Internal embeddings}
\begin{proposition}\label{prop:inside}
Let $\kappa<\delta$ be supercompact in $V$. For every cardinal
$\rho>\delta$ satisfying $J(\rho)$ in $V$, we have
$N\models J(\rho)$.
\end{proposition}

\begin{proof}
Fix $\beta>\rho+\omega$. By \eqref{eq:source} there is
an ordinal $\xi$ such that $N_\beta\in L(C_\xi^N)[F_\xi^V]$.
Choose a regular $\Lambda>\max(\xi,\beta)+\omega\cdot3$ and
apply Lemma~\ref{lem:short} at $\rho$ with this $\Lambda$ to obtain
$i:V\to P$. Put $W=N^P$.
The critical point $\rho$ is inaccessible in $V$ by the
argument for $J$-points preceding Lemma~\ref{lem:short}. Closure
under sequences of length less than $\rho$ suffices for
Theorem~\ref{thm:inclusion}, since $\delta<\rho$. Thus
$W\subseteq N$. Also $V_{\xi+\omega\cdot3}\subseteq P$, so
Lemma~\ref{lem:source} gives $N_\beta\in W$. By transitivity every member of $N_\beta$ belongs to $W$.
Each has rank below $\beta<\Lambda\le i(\rho)<i(\beta)$, so
$N_\beta\subseteq W_{i(\beta)}$.

In $N$ take $f:C_\eta^N\twoheadrightarrow N_\beta$ by
\cite[Proposition~2.4]{BIMT}.
Lemma~\ref{lem:tower} gives $b=i\restriction C_\eta^N\in N$
with no bound on $\eta$. Since $i(f)$ and $i(N_\beta)$
belong to $W\subseteq N$, evaluating the right-hand side of
\eqref{eq:hull} in $N$ gives $k=i\restriction N_\beta\in N$. The transitive target
$D=i(N_\beta)=W_{i(\beta)}$ also belongs to $N$.
By absoluteness of set satisfaction, $N$ sees that $k$ is
elementary, with critical point $\rho$ and $k(\rho)\ge\Lambda>\beta$.
As $\rho$ remains an uncountable cardinal in $N$ and $\beta$
was arbitrary, this proves $N\models J(\rho)$.
\end{proof}

\Needspace{25\baselineskip}
\section*{AI disclosure}
This work was developed with the assistance of GPT-6.3 Astra.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}